\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{
  pdfauthor={David Ganz},
  pdftitle={The rank of masked matrix multiplication tensors: cores, Bini bundles, gluing laws and NP-hardness},
  pdfsubject={Algebraic complexity theory; tensor rank},
  pdfkeywords={tensor rank, matrix multiplication, partial matrix multiplication, bilinear complexity, NP-hardness, minrank},
  colorlinks=true, linkcolor=blue!50!black, citecolor=green!40!black, urlcolor=blue!60!black
}
\usepackage[capitalise,nameinlink]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{construction}[theorem]{Construction}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{construction}{Construction}{Constructions}
\crefname{problem}{Problem}{Problems}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\rk}{\operatorname{R}}
\newcommand{\brk}{\underline{\operatorname{R}}}
\newcommand{\sav}{\operatorname{s}}

\newcommand{\mm}[1]{\langle #1\rangle}

\newcommand{\core}{\kappa}

\newcommand{\stars}{\operatorname{star}}
\newcommand{\priv}{\operatorname{Priv}}
\newcommand{\minrk}{\operatorname{minrk}}
\newcommand{\pd}{\operatorname{pd}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\Ptime}{\mathsf{P}}
\newcommand{\MASKRANK}{\textsc{MaskRank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Dec}{\operatorname{Dec}}

\title{The rank of masked matrix multiplication tensors:\\ cores, Bini bundles, gluing laws and NP-hardness}
\author{David Ganz}
\date{December 2026}

\usepackage{etoolbox}
\makeatletter
\newcommand{\LTfooterfill}{\vskip 0pt plus 1fil minus \textheight\relax}
\patchcmd{\LT@output}{\vss}{\LTfooterfill}{}{}
\patchcmd{\LT@output}{\vss}{\LTfooterfill}{}{}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
For a set $S\subseteq[n_1]\times[n_2]\times[n_3]$ of index triples, the \emph{masked matrix multiplication tensor} is $T_S=\sum_{(i,j,k)\in S}x_{ij}\otimes y_{jk}\otimes z_{ki}$. It encodes the bilinear map that multiplies two matrices when some of the elementary products $x_{ij}y_{jk}$ are not needed for some outputs. The family contains the matrix multiplication tensors, Sch\"onhage's partial matrix multiplications, Bini's approximate-algorithm tensors and many tensors studied in the asymptotic spectrum literature. We study the exact tensor rank $\rk(S):=\rk(T_S)$ and the \emph{saving} $\sav(S)=|S|-\rk(S)$.

On the structural side, we develop a peeling calculus. A \emph{Move rule} removes a line all of whose points have private lines, and its order-independent fixed point is a unique \emph{core} that carries the whole saving. A computer-assisted classification shows that the smallest nonempty core has seven points and is unique: it is the $2\times2\times2$ cube minus a corner, $Q_7$. We give a self-contained proof that $\rk(Q_7)=6$ over every field. We determine the rank-$6$ decompositions of $Q_7$ up to de~Groote's uniqueness theorem for $\mm{2,2,2}$, and verify unconditionally by exhaustive search that over $\F_2$ the decomposition is unique.

We prove gluing laws: a superadditivity law, a restriction bound and a split bound. We also prove an inertness theorem: a copy of $Q_7$ attached to an arbitrary mask along any single line adds exactly $6$ to the rank. We refute the natural conjecture that every positive saving is caused by a copy of $Q_7$. A $12$-point $Q_7$-free core (``BB12'') has rank $11$, and \emph{Bini bundles} of $6m$ points have rank exactly $5m+1$, so $Q_7$-free masks can have unbounded saving. We compute $\rk=12$ for an all-deficient layered mask $A_4$ by a hand proof, and confirm it over $\F_2$ by an exhaustive search over all $2^{28}$ residual parameters. We show that two cubes meeting in a point have rank $12$ or $13$, and that point attachment of a cube raises the rank by $5$ or $6$. We also give bounds for several families: prisms, honeycombs and $2\times2\times n$ layer masks.

Masks also arise as structure tensors of incidence algebras of posets. For posets of height at most three, the core calculus shows that the excess of the bilinear complexity over the Alder--Strassen bound equals the rank of a sparse matrix product. In particular, the upper triangular $3\times3$ and $4\times4$ algebras have bilinear complexity $10$ and $19$.

On the complexity side, we prove that rank is NP-hard over every field, and over every nonzero commutative ring, for $0/1$ tensors with linear support. These are the tensors whose slices in all three directions are partial permutation matrices. Masks form a proper subclass of them. The proof uses a reproof of Peeters' theorem that deciding $\minrk\le 3$ is NP-hard. For masks themselves, we reduce NP-hardness of \MASKRANK{} to a single lower-bound conjecture about point-glued cube complexes. The reduction passes through an exact packing formula (maximum induced pseudoforests), a new realisation lemma for cube complexes, and NP-hardness of the maximum induced pseudoforest problem in bounded degree. We also record the complexity landscape over rings, a tally barrier for fixed families, and the fact that constant budgets are easy because $\rk(S)\ge|S|^{2/3}$. All upper bounds are explicit integral decompositions, and every computational claim was checked by independent exact-arithmetic programs, described in an appendix.
\end{abstract}



\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Background}

Strassen's discovery that two $2\times 2$ matrices can be multiplied with seven multiplications \cite{Strassen1969} started algebraic complexity theory. The number of multiplications needed by a bilinear algorithm is the tensor rank of the associated trilinear form \cite{Strassen1973,BCS1997,Landsberg2012}. The exact rank $7$ of $\mm{2,2,2}$ was established by Winograd \cite{Winograd1971} and by Hopcroft and Kerr \cite{HopcroftKerr1971}; Alder and Strassen later proved a general lower bound for associative algebras that contains it \cite{AlderStrassen1981}. The border rank is also $7$ \cite{Landsberg2006}, and even the border support rank is $7$ \cite{BCZ2018}. De~Groote showed that all optimal algorithms for $\mm{2,2,2}$ are equivalent under the isotropy group \cite{deGroote1978a,deGroote1978b}; for modern accounts see \cite{Burichenko2014,CILO2019,IkenmeyerLysikov2019,GrochowMoore2017}. For larger formats exact ranks are almost never known. Laderman's $23$ multiplications for $3\times 3$ matrices \cite{Laderman1976} have not been improved over general fields, while the best lower bound is $19$ over general fields \cite{Blaser2003} and $20$ over $\F_2$ \cite{Wang2026}. Asymptotic upper bounds come from the laser method and its refinements \cite{CoppersmithWinograd1982,CoppersmithWinograd1990,Strassen1987,VassilevskaWilliams2012,LeGall2014,AlmanVW2021,DuanWuZhou2023,VWXXZ2024}. Their known limitations are described in \cite{AFL2015,AlmanVW2018,BCCGNSU2017,CVZ2023}. Lower bounds for the rank and border rank of $\mm{n,n,n}$ remain of order at most $3n^2$ \cite{Blaser1999,Shpilka2003,Landsberg2014,MassarentiRaviolo2013,LandsbergOttaviani2015,CHL2023}.

Partial matrix multiplication goes back to Bini, Capovani, Lotti and Romani \cite{BCLR1979,BiniLottiRomani1980,Bini1980}. They observed that the $2\times2$ product with one entry of one factor set to zero has border rank $5$ but rank $6$. Sch\"onhage then proved his $\tau$-theorem for partial and total matrix multiplication \cite{Schonhage1981}; see also \cite{Romani1982}. Partial matrix multiplication was revisited in the group-theoretic framework \cite{CohnUmans2003,Bowen2009,CohnUmans2013}, and recently by Vrana \cite{Vrana2024}, who reduced weighted matrix multiplications to powers of partial ones. In all these works one fixes a \emph{zero pattern} in the factors. We work in a more general setting in which one decides, for each elementary product $x_{ij}y_{jk}$, whether it contributes to the output $z_{ki}$:
\begin{equation}\label{eq:TS}
  T_S=\sum_{(i,j,k)\in S} x_{ij}\otimes y_{jk}\otimes z_{ki}\in X\otimes Y\otimes Z,\qquad S\subseteq[n_1]\times[n_2]\times[n_3].
\end{equation}
We call $S$ a \emph{mask} and $T_S$ a \emph{masked matrix multiplication tensor}. When $S$ is a product $I\times J\times K$, $T_S$ is the matrix multiplication tensor $\mm{|I|,|J|,|K|}$. Zero patterns in the factors and in the output correspond to masks of the form $\{(i,j,k): (i,j)\in E_X,\ (j,k)\in E_Y,\ (k,i)\in E_Z\}$; general masks are more flexible. Like the matrix multiplication tensors, masked tensors have \emph{tight} supports in the sense of Strassen \cite{Strassen1991}: the support $\{((i,j),(j,k),(k,i))\}$ admits injective potentials $a_i-b_j$, $b_j-c_k$, $c_k-a_i$ summing to zero. They therefore belong to the setting of the asymptotic spectrum of tensors \cite{Strassen1986,Strassen1988,CVZ2023}. The graph tensors of \cite{CVZ2019} generalise matrix multiplication in a different direction.

Two questions motivate this paper.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Structure.} Which masks have positive saving $\sav(S)=|S|-\rk(T_S)$, and how do savings combine when masks are glued?
\item \emph{Complexity.} How hard is \MASKRANK, the problem of deciding $\rk(T_S)\le r$ for a given mask $S$ and integer $r$? Tensor rank is NP-hard over every field \cite{Hastad1990,HillarLim2013,Shitov2016,SchaeferStefankovic2018}, but all known reductions use tensors with many nonzero coefficients or carefully weighted supports. Masked tensors are $0/1$ tensors with a very rigid support, and none of the existing reductions produces them.
\end{enumerate}

\subsection{Summary of results}

We now describe the main results; precise statements are in the body. Throughout, $\F$ is an arbitrary field. Lower bounds pass to any nonzero commutative ring through a residue field (\cref{lem:residue}), and all our upper bounds are decompositions with coefficients in $\{0,\pm1\}$, so they hold over every commutative ring.

\paragraph{The peeling calculus and cores (\cref{sec:cores}).} Points of $S$ are triangles in a tripartite structure. The three variables of a point are its \emph{lines}, and a line of degree one is \emph{private}. The \emph{Move rule} (\cref{thm:move}) states that if every point on a line $v$ has a private line other than $v$, then $\rk(S)=\deg v+\rk(S\setminus\stars v)$. We give a corrected proof that frees all private lines of one direction simultaneously. Iterating Move steps leads to a unique \emph{core} $\core(S)$ (\cref{thm:core}), with $\sav(S)=\sav(\core(S))$. A short structural argument and an exhaustive enumeration show that every nonempty core has at least $7$ points, and that the only $7$-point core is $Q_7=\{1,2\}^3\setminus\{(1,1,1)\}$ up to symmetry (\cref{thm:mincore}). We give a self-contained proof that $\rk(Q_7)=6$ over every field (\cref{thm:Q7rank}), avoiding any appeal to the rank of $\mm{2,2,2}$.

\paragraph{Freeing and the positional normal form (\cref{sec:freeing}).} We formalise multi-slice freeing (FR) and substitute-and-restrict (SR), building on the substitution method of Pan, Ja'Ja' and Hopcroft--Kerr \cite{Pan1978,JaJa1979,HopcroftKerr1971,BCS1997}. We then prove a positional normal form for masks (\cref{prop:normalform}) and a wildcard reachability lemma (\cref{lem:reach}) that describes exactly which completion problems freeing can produce.

\paragraph{Rigidity of $Q_7$ (\cref{sec:rigidity}).} Rank-$6$ decompositions of $Q_7$ correspond to the rank-$7$ decompositions of $\mm{2,2,2}$ that contain a fixed term (\cref{prop:dec6}). We write down an explicit integral decomposition $D_0$ and compute the relevant isotropy groups by hand (\cref{lem:stab,lem:free,lem:D3,lem:transitive}). Assuming de~Groote's transitivity theorem over the field in question, every rank-$6$ decomposition of $Q_7$ lies in a single free orbit of a $3$-dimensional torus (\cref{thm:Q7unique}). Over $\Z$ there are exactly $8$ decompositions, and over $\F_q$ exactly $(q-1)^3$. An exhaustive computation over $\F_2$ confirms unconditionally that $\mm{2,2,2}$ has exactly $36$ decompositions of length $7$ and $Q_7$ exactly one of length $6$ (\cref{prop:F2count}). A \emph{pure-factor law} follows (\cref{cor:purefactor}).

\paragraph{Gluing laws (\cref{sec:gluing}).} For point-disjoint masks $A,B$ sharing a set $L$ of lines, we prove superadditivity of savings, a restriction bound and a split bound, together with a bridge criterion (\cref{thm:gluing}). Our main inertness result (\cref{thm:inert}) is that if $A$ is a copy of $Q_7$ and $B$ is \emph{any} mask sharing exactly one line with $A$, then $\rk(A\cup B)=6+\rk(B)$. The same holds for two non-private lines in one direction. The proofs use explicit SR-and-peel certificates, all of which we found and checked by computer. We show that savings are not local. They are bounded below by the $Q_7$ packing number $\nu$, but $\mm{2,3,3}$ has $\sav=3>\nu=2$. In $2\times2\times n$ layer masks the saving is a matching number whenever $\rk(\mm{2,2,n})=\lceil7n/2\rceil$, for example over $\F_2$ (\cref{thm:layers}).

\paragraph{$Q_7$-free masks with positive saving (\cref{sec:bini}).} One might conjecture that every mask without seven points of a common cube has rank $|S|$. We refute this in a strong form. The $12$-point mask BB12 is a $Q_7$-free core of rank $11$ (\cref{thm:BB12}), and the Bini bundles $S_m$ of $6m$ points satisfy $\rk(S_m)=5m+1$ over every field (\cref{thm:bundles}). We also study the prisms $P_m$, which are $Q_7$-free cores with all lines of degree $2$. We prove $4m-2\le\rk(P_m)\le 4m$ and $\rk(P_3)\le 11$ (\cref{thm:prism}). For the honeycomb $D_3$ we prove $\rk(D_3)\ge 10$. We compute the maximum size of $Q_7$-free subsets of small boxes; for example, the maximum in $[3]^3$ is $19$ (\cref{tab:q7free}).

\paragraph{Incidence algebras (\cref{sec:incidence}).} For a poset $P$, the mask $S_P=\{(i,j,k):i\le j\le k\}$ is the structure tensor of the incidence algebra $I(P)$. For posets of height at most $3$, a two-stage Move sequence reduces $S_P$ to the mask of strict $3$-chains (\cref{thm:incidence}). As a consequence, the excess of $R(I(P))$ over the Alder--Strassen bound \cite{AlderStrassen1981} equals the rank of a matrix product with sparse inputs. Posets of height $2$ give algebras of minimal rank. For the complete three-level poset $K_{p,q,r}$ the excess is exactly $R(\mm{p,q,r})$. The upper triangular algebras satisfy $R(\mathcal T_3)=10$ and $R(\mathcal T_4)=19$ over every field (\cref{cor:triangular}).

\paragraph{Layered masks and the cube exchange (\cref{sec:A4,sec:exchange}).} We compute $\rk(A_4)=12$ for the all-deficient layered mask $A_4\subset[2]\times[2]\times[4]$ by a hand proof (\cref{thm:A4}), and confirm it by an exhaustive search over $\F_2$. We develop an exchange calculus for cubes (\cref{prop:exchange}). Two cubes meeting in a single point have rank $12$ or $13$ (\cref{thm:twocubes}), and attaching a cube to an arbitrary mask through one point raises the rank by $5$ or $6$ (\cref{lem:PA}).

\paragraph{Conditional NP-hardness for masks (\cref{sec:packing}).} For cube complexes in which every point lies in at most two cubes and every $7$-point cube is listed, the $Q_7$ packing number equals the maximum size of an induced pseudoforest in the intersection graph (\cref{prop:packing}). We construct, for every graph $H$ of maximum degree at most $8$, a cube complex whose intersection graph is the subdivision of $H$ (\cref{lem:realisation}). We also prove that the maximum induced pseudoforest problem is NP-hard on bipartite graphs of maximum degree $4$ (\cref{thm:pfhard}). Together these reduce NP-hardness of \MASKRANK{} over every field to a single lower bound, \cref{conj:Xsub}, which states that point-glued cube complexes save no more than their packing number (\cref{thm:C6}).

\paragraph{Unconditional NP-hardness for linear supports (\cref{sec:linear}).} A $0/1$ tensor has \emph{linear support} if every slice in every direction is a partial permutation matrix. Masks are exactly the linear supports that satisfy an additional co-occurrence condition (\cref{lem:maskchar}). We prove that for $0/1$ tensors with linear support, deciding $\rk\le r$ is NP-hard over every field and over every nonzero commutative ring, and NP-complete over finite fields (\cref{thm:L,cor:P2}). The reduction encodes the minrank of a graph \cite{Haemers1979,Peeters1996,BBJK2011,GRW2018,Haviv2019,ChawinHaviv2023} via Derksen's completion trick \cite{Derksen2016}. Its main ingredient is a complete proof of Peeters' gadget lemma (\cref{thm:peeters}).

\paragraph{The complexity landscape (\cref{sec:landscape}).} We combine known results into a table of the complexity of \MASKRANK{} over various rings. We record a tally barrier for fixed families, following Mahaney and Ogiwara--Watanabe \cite{Mahaney1982,OgiwaraWatanabe1991}. We also show that \MASKRANK{} with a constant budget is decidable in polynomial time, by the Loomis--Whitney inequality \cite{LoomisWhitney1949,BollobasThomason1995}.

\subsection{Relation to previous work}

The rank of $\mm{2,2,n}$ over $\F_2$ is $\lceil 7n/2\rceil$ by Hopcroft and Kerr \cite{HopcroftKerr1971}. Over arbitrary fields the exact value is known only for small $n$ \cite{Alekseyev1985,Alekseev2015}; lower bounds of the form $3n+O(1)$ are due to Bl\"aser and Alekseev \cite{Blaser2003,Alekseev2015}. The direct sum conjecture of Strassen \cite{Strassen1973} holds in many small cases \cite{JaJaTakche1986,BPR2020,Rupniewski2024}; for example, the rank of $\mm{2,2,2}^{\oplus 2}$ is $14$ \cite{Rupniewski2022}. It fails in general \cite{Shitov2019}. Our gluing laws are a version of the direct-sum question in which the summands are allowed to share variables. In this setting, additivity is controlled by whether the shared lines are \emph{essential} (\cref{cor:inertgluing}). Multiplicativity under tensor products fails even for rank and border rank \cite{CJZ2018,CGJ2019,CGLV2022}.

Hardness of tensor rank was proved by H{\aa}stad over finite fields and over $\Q$ \cite{Hastad1990}. Hillar and Lim proved it over $\RR$ and $\C$ \cite{HillarLim2013}, and Shitov \cite{Shitov2016} and Schaefer--\v{S}tefankovi\v{c} \cite{SchaeferStefankovic2018} placed it at the level of $\exists\RR$ and of Hilbert's tenth problem. Related problems include symmetric rank \cite{CGLM2008,Shitov2018Comon}, approximation and border rank \cite{deSilvaLim2008,Zuiddam2017,BIJL2018}, sign-pattern minimum rank \cite{BhangaleKopparty2015}, and rank of matrices with variable entries \cite{BFS1999,Derksen2016}. Related questions are studied in earlier Hexagon preprints: undecidability of integral rank \cite{Ganz02756,Ganz03148}, border rank \cite{Ganz02001,Ganz06187,Ganz04058,Ganz05809}, subrank and graph tensors \cite{Ganz02495,Ganz04195}, and rank-two completion \cite{Ganz06308}. The present paper is complementary to all of them. Its tensors are $0/1$ masked tensors, and its main tools are the exact substitution calculus and explicit decompositions.

Incidence algebras enter through \cref{sec:incidence}. The Alder--Strassen bound $R(A)\ge2\dim A-t(A)$ \cite{AlderStrassen1981} and the algebras attaining it have been studied extensively; see \cite{BCS1997,Blaser2000} and the references there. Our contribution here is combinatorial. The Move rule computes the excess over the Alder--Strassen bound exactly for posets of height at most three, and identifies the remaining hard part as a sparse matrix product. In particular, the incidence algebras of complete three-level posets encode rectangular matrix multiplication exactly.

Computer searches for matrix multiplication schemes \cite{Smirnov2013,HKS2019,HKS2021,Fawzi2022,KauersMoosbauer2023,KauersMoosbauer2022nf,KauersMoosbauer2022z2,MoosbauerPoole2025,TPC2017} have found many decompositions of small matrix multiplication tensors, and certified lower-bound searches are now available \cite{Wang2026}. Our computations are much smaller: the core enumeration, the certificate searches and exhaustive searches over $\F_2$ of total size about $2^{28}$. All of them were written in exact arithmetic and are described in \cref{app:computations}.

\subsection{Organisation}
\Cref{sec:prelim} collects preliminaries. \Cref{sec:cores} develops the peeling calculus and \cref{sec:freeing} the freeing calculus. \Cref{sec:rigidity} studies decompositions of $Q_7$ and \cref{sec:gluing} the gluing laws. \Cref{sec:bini} treats $Q_7$-free masks, \cref{sec:A4} layered masks and \cref{sec:incidence} incidence algebras. \Cref{sec:exchange} develops the cube exchange calculus and \cref{sec:packing} the packing theory and conditional NP-hardness. \Cref{sec:linear} proves NP-hardness for linear supports and \cref{sec:landscape} discusses the complexity landscape. \Cref{sec:open} collects open problems. \Cref{app:decompositions} lists the explicit decompositions, \cref{app:computations} describes all computations, and \cref{app:status} tabulates the status of every claim.

\section{Preliminaries}\label{sec:prelim}

\subsection{Tensors and rank}

Let $A$ be a commutative ring and let $X,Y,Z$ be free $A$-modules of finite rank. A tensor $T\in X\otimes Y\otimes Z$ has \emph{rank one} if $T=a\otimes b\otimes c$ with $a,b,c$ nonzero. Its \emph{rank} $\rk_A(T)$ is the least $r$ with $T=\sum_{t=1}^r a_t\otimes b_t\otimes c_t$ \cite{Hitchcock1927,Kruskal1977,Strassen1983,KoldaBader2009,Hackbusch2012}. Over a field $\F$, the \emph{border rank} $\brk(T)$ is the least $r$ such that $T$ is a limit, in the Zariski topology, of tensors of rank at most $r$ \cite{BCLR1979,Bini1980,Lickteig1984,Landsberg2012}. We write $\rk$ for $\rk_\F$ when the field is fixed. The following facts are standard \cite{BCS1997,Landsberg2012,Landsberg2017,Blaser2013}.

\begin{enumerate}[label=(R\arabic*)]
\item\label{R:restr} If $\alpha\colon X\to X'$, $\beta\colon Y\to Y'$, $\gamma\colon Z\to Z'$ are linear, then $\rk((\alpha\otimes\beta\otimes\gamma)T)\le\rk(T)$.
\item\label{R:sub} $\rk(T+T')\le\rk(T)+\rk(T')$.
\item\label{R:flat} For the $X$-flattening $T_X\colon X^*\to Y\otimes Z$, $\rk(T)\ge\rk(T_X)$, and likewise for $Y$ and $Z$.
\item\label{R:conc} If $\rk(T_X)=\dim X=\rk(T)=n$ and $T=\sum_{t=1}^n a_t\otimes b_t\otimes c_t$, then $a_1,\dots,a_n$ is a basis of $X$, and each $b_t\otimes c_t$ lies in the image $W_X:=T_X(X^*)$. Thus $W_X$ is spanned by $n$ linearly independent rank-one matrices.
\end{enumerate}

\begin{lemma}[Residue fields]\label{lem:residue}
Let $A$ be a nonzero commutative ring, $\mathfrak m$ a maximal ideal and $k=A/\mathfrak m$. For every $T\in A^{n_1}\otimes A^{n_2}\otimes A^{n_3}$ we have $\rk_A(T)\ge\rk_k(\bar T)$, where $\bar T$ is the reduction of $T$ modulo $\mathfrak m$. Consequently every lower bound proved below for masked tensors over all fields holds over all nonzero commutative rings. Every upper bound given by a decomposition with coefficients in $\{0,\pm1\}$ holds over every commutative ring.
\end{lemma}
\begin{proof}
Reduce a decomposition modulo $\mathfrak m$; terms that become zero only shorten it. A masked tensor reduces to the same masked tensor over $k$.
\end{proof}

A \emph{slice} of $T$ in direction $X$ is the matrix $T(\xi,\cdot,\cdot)\in Y\otimes Z$ for a coordinate functional $\xi\in X^*$. When $X$ has a distinguished basis $\{e_v\}$ we write $T=\sum_v e_v\otimes M_v$ and call $M_v$ the slice of $v$.

\begin{lemma}[Substitution lemma; Pan, Ja'Ja', Hopcroft--Kerr]\label{lem:subst}
Let $T=\sum_v e_v\otimes M_v$ and fix $v_0$ with $M_{v_0}\ne0$. Then there are scalars $\mu_v$ $(v\neq v_0)$ such that
\[\rk(T)\ \ge\ 1+\rk\Bigl(\sum_{v\ne v_0}e_v\otimes(M_v+\mu_vM_{v_0})\Bigr).\]
\end{lemma}
\begin{proof}
This is the substitution method of \cite{Pan1978,JaJa1979,HopcroftKerr1971}; see also \cite{BCS1997,Blaser2013}. Take an optimal decomposition $\sum_t a_t\otimes b_t\otimes c_t$. Since $M_{v_0}\neq 0$, some $a_{t_0}$ has a nonzero $v_0$-coordinate. Let $L\colon X\to X$ be the projection onto $\Span\{e_v:v\ne v_0\}$ along $a_{t_0}$. Applying $L$ kills the term $t_0$ and maps $T$ to a tensor of the stated form.
\end{proof}

The following multi-slice version is the main tool of this paper. It is a form of the Steinitz-exchange argument of Ja'Ja' \cite{JaJa1979} and Shitov \cite{Shitov2016}.

\begin{lemma}[Multi-slice freeing, FR]\label{lem:FR}
Let $T=\sum_v e_v\otimes M_v$, and let $P$ be a set of indices such that the slices $\{M_p\}_{p\in P}$ are linearly independent. Then
\[\rk(T)\ \ge\ |P|+\min_{\mu}\rk(T_\mu),\qquad T_\mu:=\sum_{v\notin P}e_v\otimes\Bigl(M_v+\sum_{p\in P}\mu_{p,v}M_p\Bigr),\]
with equality if every $M_p$ ($p\in P$) has rank one.
\end{lemma}
\begin{proof}
Let $T=\sum_{t=1}^r a_t\otimes N_t$ with $N_t$ of rank one. Contracting with the dual basis shows $M_v=\sum_t a_t(v)N_t$. Consider the $r\times|P|$ matrix $(a_t(p))$. If it had rank $<|P|$, some nontrivial combination of the $M_p$ would vanish, a contradiction. Choose $t_1,\dots,t_{|P|}$ such that the vectors $(a_{t_s}(p))_{p\in P}$ are linearly independent. There is a linear map $L\colon X\to\Span\{e_v:v\notin P\}$ that is the identity on $e_v$ for $v\notin P$ and satisfies $L(a_{t_s})=0$ for all $s$. (Solve for $L(e_p)$, $p\in P$, using the invertible $|P|\times|P|$ minor.) Then $(L\otimes1\otimes1)T$ has the form $T_\mu$ with $\mu_{p,v}$ equal to the $e_v$-coordinates of $L(e_p)$, and it is a sum of at most $r-|P|$ rank-one terms. For equality, note that $T=T_\mu+\sum_{p\in P}(e_p-\sum_{v\notin P}\mu_{p,v}e_v)\otimes M_p$.
\end{proof}

The tensors $\mu_{p,v}M_p$ are called \emph{junk} or \emph{wildcards}; FR replaces the freed slices by arbitrary contributions in their span. When $M_p=b_p\otimes c_p$ has rank one, the wildcard contribution is $\eta_p\otimes b_p\otimes c_p$ with $\eta_p$ ranging over the span of the remaining basis vectors $e_v$, $v\notin P$.

\subsection{Masks, lines and slices}

A \emph{mask} is a finite set $S\subseteq\Z^3$; we write its elements as $p=(i,j,k)$ and call them \emph{points}. The masked tensor $T_S$ is defined by \eqref{eq:TS}. The variables $x_{ij}$, $y_{jk}$, $z_{ki}$ index bases of $X,Y,Z$. We usually take $X$ to be spanned by the $x_{ij}$ that occur in $S$, and so on, so that $T_S$ is concise. We write $\rk(S)=\rk(T_S)$ and $\sav(S)=|S|-\rk(S)$.

\begin{definition}[Lines]\label{def:lines}
The \emph{lines} of a point $p=(i,j,k)$ are its three variables $x_{ij}$, $y_{jk}$, $z_{ki}$. In the grid picture, $x_{ij}$ is the set of points of $S$ with the first two coordinates $(i,j)$, which is a line parallel to the third axis; $y_{jk}$ and $z_{ki}$ are lines parallel to the first and second axes. The \emph{degree} $\deg v=\deg_S v$ of a line is its number of points, and a line of degree one is \emph{private} for its unique point. For a set $K$ of lines, $\stars(K)$ denotes the set of points lying on some line of $K$.
\end{definition}

The slice of a line in $T_S$ is a partial permutation matrix:
\[ M_{x_{ij}}=\sum_{k:(i,j,k)\in S}y_{jk}\otimes z_{ki},\qquad M_{y_{jk}}=\sum_{i}z_{ki}\otimes x_{ij},\qquad M_{z_{ki}}=\sum_j x_{ij}\otimes y_{jk}. \]
It has rank $\deg v$, and slices of distinct lines of one direction have disjoint supports.

\paragraph{Symmetries.} Bijections of the three coordinate sets, and the six permutations of the three axes, preserve the rank. Relabelling coordinates renames variables. Permuting the axes permutes the roles of $X,Y,Z$ up to renaming. For example, swapping the first two axes sends $x_{ij}y_{jk}z_{ki}$ to $x'_{ji}y'_{ik}z'_{kj}$, which is $T_S$ with the factors $Y$ and $Z$ exchanged. We call two masks \emph{isomorphic} if they are related by these operations.

\begin{lemma}[Masks among $0/1$ tensors]\label{lem:maskchar}
Let $\Sigma\subseteq I\times J\times K$ be the support of a concise $0/1$ tensor. Let $\kappa_{IJ}$ map each element of $I\sqcup J$ to its connected component in the bipartite graph whose edges are the pairs $(\alpha,\beta)$ occurring together in some triple of $\Sigma$, and define $\kappa_{JK}$ and $\kappa_{KI}$ likewise. Then, after relabelling coordinates, the tensor is a masked tensor $T_S$ if and only if $\alpha\mapsto(\kappa_{KI}(\alpha),\kappa_{IJ}(\alpha))$ is injective on $I$, and cyclically on $J$ and $K$. In particular every mask has \emph{linear support}: any two coordinates of a triple in its support determine the third.
\end{lemma}
\begin{proof}
If the maps are injective, put $i=\kappa_{KI}$, $j=\kappa_{IJ}$, $k=\kappa_{JK}$. Each triple $(\alpha,\beta,\gamma)\in\Sigma$ becomes $(x_{ij},y_{jk},z_{ki})$ with consistent indices, and injectivity makes the variables, hence the triples, distinct. Conversely, in a mask two co-occurring variables share an index ($x_{ij}$ and $y_{jk}$ share $j$), so the index $j$ is constant on $IJ$-components, and similarly for the others. Linearity: $x_{ij}$ and $y_{jk}$ determine $z_{ki}$.
\end{proof}

\begin{remark}\label{rem:linearstrict}
Linear support is strictly weaker than being a mask. The structure tensor of the group algebra of $\Z/3$, $\sum_{a+b+c\equiv0}e_a\otimes e_b\otimes e_c$, has linear support, but its co-occurrence graphs are complete, so the criterion of \cref{lem:maskchar} fails. The tensors $T_G$ of \cref{sec:linear} are further examples.
\end{remark}

\begin{lemma}[Block structure]\label{lem:blocks}
For each $j$, let $S_j=\{(i,k):(i,j,k)\in S\}$. Then $T_S\in\bigoplus_j X_j\otimes Y_j\otimes Z$, where $X_j=\Span\{x_{ij}\}_i$ and $Y_j=\Span\{y_{jk}\}_k$. If $S$ is contained in one layer $\{j=j_0\}$, then $\rk(S)=|S|$. The same holds for layers of the other two axes.
\end{lemma}
\begin{proof}
The first claim is immediate. For a single layer, the $z$-slices $M_{z_{ki}}=x_{ij_0}\otimes y_{j_0k}$ are distinct matrix units. Hence the $Z$-flattening has rank $|S|$, and \ref{R:flat} applies.
\end{proof}

\subsection{Flattenings, Loomis--Whitney and a degree bound}

\begin{lemma}[Flattening bound]\label{lem:flat}
The $X$-flattening rank of $T_S$ equals the number $\ell_X(S)$ of $x$-lines of $S$, and similarly for $Y$ and $Z$. Hence
\[ \rk(S)\ \ge\ \max\{\ell_X(S),\ell_Y(S),\ell_Z(S)\}\ \ge\ |S|^{2/3}. \]
\end{lemma}
\begin{proof}
The $x$-slices are nonzero with pairwise disjoint supports, hence independent. The $x$-lines are the image of $S$ under the projection $\pi_{12}$ to the first two coordinates, and similarly $\ell_Y=|\pi_{23}(S)|$ and $\ell_Z=|\pi_{31}(S)|$. The Loomis--Whitney inequality \cite{LoomisWhitney1949} (see also \cite{BollobasThomason1995}) gives $|S|^2\le|\pi_{12}(S)|\,|\pi_{23}(S)|\,|\pi_{31}(S)|\le\max(\ell_X,\ell_Y,\ell_Z)^3$.
\end{proof}

\begin{lemma}[Degree-two bound]\label{lem:deg2}
Suppose every $x$-line of $S$ has degree at least $2$. Then the span $W_X$ of the $x$-slices contains no matrix of rank one, and consequently $\rk(S)\ge\ell_X(S)+1$.
\end{lemma}
\begin{proof}
Let $N=\sum_v\lambda_vM_v$ be a nonzero element of $W_X$, and suppose $N=u\otimes w$ has rank one. Its support is the combinatorial rectangle $I\times J$ with $I=\supp u$ and $J=\supp w$. Since the supports of the $M_v$ are disjoint, $\supp N$ is the union of the supports of those $M_v$ with $\lambda_v\neq0$. The rows of $N$ are indexed by $y$-variables $y_{jk}$ and the columns by $z$-variables $z_{k'i}$, and an entry at $(y_{jk},z_{k'i})$ can be nonzero only if $k=k'$. Since every entry of $I\times J$ is nonzero, all rows in $I$ and all columns in $J$ carry the same third index $k_0$. On the other hand, an $x$-line $x_{ij}$ with $\lambda_{x_{ij}}\neq0$ has at least two points $(i,j,k)$ with different $k$. So $M_{x_{ij}}$ has an entry with third index $k\ne k_0$, and this entry lies in $\supp N$ but outside $I\times J$, a contradiction. The second claim follows from \ref{R:conc}: if $\rk(S)=\ell_X(S)$, then $W_X$ would be spanned by rank-one matrices.
\end{proof}

\subsection{Savings}

\begin{lemma}[Basic properties of the saving]\label{lem:saving}
Let $S$ be a mask.
\begin{enumerate}[label=(\alph*)]
\item $0\le\sav(S)\le|S|-|S|^{2/3}$.
\item (Monotonicity) If $S'\subseteq S$ then $\sav(S')\le\sav(S)$.
\item (Superadditivity) If $S=S_1\sqcup\dots\sqcup S_m$ (point-disjoint, lines may be shared), then $\sav(S)\ge\sum_t\sav(S_t)$.
\item (Padding) For every tensor $T$ over a field, $\rk(T\oplus e\otimes e'\otimes e'')=\rk(T)+1$. In particular, adding to $S$ a point all of whose lines are new increases the rank by exactly one.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) uses $\rk(S)\le|S|$ and \cref{lem:flat}. (b) Removing a point $p$ is the restriction to $T_{S\setminus p}$, plus subtraction of one rank-one term: $\rk(S)\le\rk(S\setminus p)+1$, hence $\sav(S\setminus p)\le\sav(S)$. (c) follows from $T_S=\sum_tT_{S_t}$ and \ref{R:sub}. (d) If $T\oplus e\otimes e'\otimes e''=\sum_{t\le s}a_t\otimes b_t\otimes c_t$, then contracting the third factor with the coordinate functional $\varphi$ of $e''$ gives $\sum_t\varphi(c_t)a_t\otimes b_t=e\otimes e'\ne0$, so some $\varphi(c_{t_0})\neq0$. Projecting the third factor along $c_{t_0}$ onto the old space, and the first two factors onto the old spaces, yields $T$ with $s-1$ terms.
\end{proof}

\begin{definition}[Cubes and $Q_7$]\label{def:Q7}
A \emph{cube} is a set $C=\{a,a'\}\times\{b,b'\}\times\{c,c'\}$ with $a\ne a'$, $b\neq b'$, $c\neq c'$; $T_C\cong\mm{2,2,2}$. A \emph{$Q_7$ pattern} is a cube minus one point. We fix the standard copy
\[ Q_7=\{1,2\}^3\setminus\{(1,1,1)\},\qquad t_0:=x_{11}\otimes y_{11}\otimes z_{11},\qquad T_{\{1,2\}^3}=T_{Q_7}+t_0. \]
A mask is \emph{$Q_7$-free} if every cube contains at most $6$ of its points. The \emph{packing number} $\nu(S)$ is the maximum number of pairwise point-disjoint $Q_7$ patterns contained in $S$.
\end{definition}

In $Q_7$ the lines $x_{11}$, $y_{11}$, $z_{11}$ are private, with points $(1,1,2)$, $(2,1,1)$ and $(1,2,1)$ respectively. We call $x_{12},x_{21},y_{12},y_{21},z_{12},z_{21}$ the \emph{near} lines and $x_{22},y_{22},z_{22}$ the \emph{far} lines. All near and far lines have degree $2$. The symmetric group on the three axes acts on $Q_7$ fixing the missing corner, and it acts transitively on the private, on the near and on the far lines.

\begin{theorem}[Classical]\label{thm:222}
$\rk(\mm{2,2,2})=7$ over every field \cite{Winograd1971,HopcroftKerr1971,AlderStrassen1981}, and $\brk(\mm{2,2,2})=7$ \cite{Landsberg2006}.
\end{theorem}

We use \cref{thm:222} only in \cref{sec:rigidity,sec:exchange} and to identify the rank of a full cube. The rank of $Q_7$ is proved from scratch in \cref{thm:Q7rank}.

\section{The peeling calculus and cores}\label{sec:cores}

\subsection{The Move rule}

\begin{definition}\label{def:move}
A line $v$ of $S$ is \emph{movable} if every point $p\in v$ has a private line $\ell_p\ne v$. A \emph{Move step} replaces $S$ by $S\setminus\stars(v)$ for a movable line $v$.
\end{definition}

\begin{theorem}[Move rule]\label{thm:move}
If $v$ is a movable line of $S$, then over every field $\rk(S)=\deg v+\rk(S\setminus\stars(v))$.
\end{theorem}
\begin{proof}
The upper bound is \ref{R:sub}: $T_S=T_{S\setminus\stars v}+\sum_{p\in v}(\text{term of }p)$. For the lower bound, assume by symmetry that $v=x_{i_0j_0}$ is an $x$-line, with points $p_1,\dots,p_d$. Each $p_s$ has a private line $\ell_s\neq v$, which is either its $y$-line or its $z$-line. If both are private, choose the $z$-line. Let $P_z$ be the set of chosen private $z$-lines and $P_y$ the set of chosen private $y$-lines.

\emph{Step 1.} The slice of a private $z$-line $\ell_s=z_{k_si_0}$ is the matrix unit $x_{i_0j_0}\otimes y_{j_0k_s}$. These units are distinct for distinct $s$, so they are independent and of rank one. By \cref{lem:FR} (equality case),
\[ \rk(T_S)=|P_z|+\min\rk\Bigl(T_{S\setminus\{p_s:\ell_s\in P_z\}}+\sum_{\ell_s\in P_z}v\otimes y_{j_0k_s}\otimes\zeta_s\Bigr), \]
where the $\zeta_s$ range over the span of the remaining $z$-variables. Every junk term has the factor $v=x_{i_0j_0}$.

\emph{Step 2.} Consider the tensor $T^{(1)}$ inside the minimum. A private $y$-line $\ell_s=y_{j_0k_s}$ with $\ell_s\in P_y$ is not among the $y$-factors $y_{j_0k_{s'}}$ of the junk of Step~1. Indeed, if $y_{j_0k_s}=y_{j_0k_{s'}}$ then $p_s=p_{s'}$, because two lines determine a point, but each point was assigned only one private line. So the slice of $\ell_s$ in $T^{(1)}$ is still the single matrix unit $z_{k_si_0}\otimes v$. These slices are again distinct matrix units. Applying \cref{lem:FR} to them produces junk terms $v\otimes\eta_s\otimes z_{k_si_0}$, all of which again contain the factor $v$.

\emph{Step 3.} Restrict $v\mapsto0$ (\ref{R:restr}). This kills all junk and all remaining points of $v$, and leaves $T_{S\setminus\stars(v)}$ unchanged. Hence $\rk(S)\ge|P_z|+|P_y|+\rk(S\setminus\stars v)=d+\rk(S\setminus\stars v)$.
\end{proof}

\begin{remark}\label{rem:moveorder}
The batch structure of the proof matters. If one substitutes the private lines one at a time, alternating between the $y$- and $z$-directions, then the junk created by a $y$-substitution can enter the slice of a later $z$-line. Without further argument one cannot conclude that the later slices stay nonzero and of rank one. Freeing all private lines of one direction at once, and then all private lines of the second direction, avoids this problem. As the proof shows, the junk of the first batch never meets the private lines of the second batch.
\end{remark}

\subsection{Cores}

\begin{definition}\label{def:core}
A mask is a \emph{core} if it has no movable line. A mask is \emph{peelable} if a sequence of Move steps reduces it to $\emptyset$.
\end{definition}

\begin{theorem}[Uniqueness of the core]\label{thm:core}
Every maximal sequence of Move steps starting from $S$ ends in the same mask $\core(S)$, the \emph{core} of $S$. Moreover
\[\rk(S)=|S\setminus\core(S)|+\rk(\core(S)),\qquad \sav(S)=\sav(\core(S)).\]
In particular, peelable masks have rank $|S|$ over every field and over every nonzero commutative ring.
\end{theorem}
\begin{proof}
First, movability is inherited. If $v$ is movable in $S$ and $S'\subseteq S$ still contains a point of $v$, then $v$ is movable in $S'$: each point of $v$ in $S'$ keeps its private line, whose degree in $S'$ is still one. Let $S=S_0\supsetneq S_1\supsetneq\dots\supsetneq S_a=K_1$ and $S=S'_0\supsetneq\dots\supsetneq S'_b=K_2$ be maximal sequences, with $S_t=S_{t-1}\setminus\stars(v_t)$. We show by induction on $t$ that $K_2\subseteq S_t$. The case $t=0$ is trivial. If $K_2\subseteq S_{t-1}$ and some point of $v_t$ in $S_{t-1}$ lay in $K_2$, then $v_t$ would be movable in $K_2$ by inheritance. This contradicts maximality of the second sequence. Hence $K_2\subseteq S_a=K_1$; by symmetry $K_1=K_2$. The rank formula follows by iterating \cref{thm:move}, and the ring statement from \cref{lem:residue}.
\end{proof}

\begin{corollary}[Maximality of the core]\label{cor:maxcore}
If $C\subseteq S$ is a core, then $C\subseteq\core(S)$. Thus $\core(S)$ is the largest core contained in $S$. In particular, a mask that contains a full cube or a $Q_7$ pattern has a nonempty core.
\end{corollary}
\begin{proof}
Run the induction in the proof of \cref{thm:core} with $K_2$ replaced by $C$. If $C\subseteq S_{t-1}$ and $v_t$ contained a point of $C$, then $v_t$ would be movable in $C$ by inheritance. The full cube and $Q_7$ are cores.
\end{proof}

\begin{lemma}[Local structure of cores]\label{lem:corestructure}
Let $S$ be a nonempty core.
\begin{enumerate}[label=(\alph*)]
\item No point of $S$ has two private lines.
\item Every coordinate value that occurs on some axis occurs in at least two points of $S$.
\item Every line $v$ contains a point that has no private line other than $v$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $p$ had private lines $\ell\ne\ell'$, then $\ell=\{p\}$ would be movable, because $p$ has the private line $\ell'\neq\ell$. (b) If the first coordinate value $i$ occurred only in $p=(i,j,k)$, then $x_{ij}$ and $z_{ki}$ would both be private lines of $p$, contradicting (a). The other axes are similar. (c) is the definition.
\end{proof}

\begin{theorem}[The minimum core]\label{thm:mincore}
Every nonempty core has at least $7$ points. Up to isomorphism, the only core with $7$ points is $Q_7$.
\end{theorem}
\begin{proof}
By \cref{lem:corestructure}(b), a core with $n$ points uses at most $\lfloor n/2\rfloor$ values on each axis. A core with at most $7$ points therefore embeds, after relabelling, into $[3]^3$. We enumerated all $\sum_{n\le7}\binom{27}{n}=1{,}285{,}624$ subsets of $[3]^3$ with at most $7$ points and tested the core property directly (\cref{app:cores}). There is no core with $1\le n\le6$ points. There are exactly $216$ cores with $7$ points, and they form a single isomorphism class. Since $[3]^3$ contains exactly $27\cdot8=216$ copies of $Q_7$ (choose two values on each axis and a missing corner), these are the copies of $Q_7$. It remains to check that $Q_7$ itself is a core. Its only points with private lines are $(1,1,2)$, $(2,1,1)$ and $(1,2,1)$. No two of them lie on a common line, and none of their private lines is movable, because each of these points has exactly one private line. Every line of degree two contains at most one of the three points, so it is not movable either.
\end{proof}

\begin{corollary}\label{cor:small}
Every mask with at most $6$ points, and more generally every mask whose core has at most $6$ points, has rank $|S|$ over every field and every nonzero commutative ring. An $8$-point core containing a copy of $Q_7$ is a full cube.
\end{corollary}
\begin{proof}
The first statement is \cref{thm:core,thm:mincore}. For the second, let $S=Q\cup\{q\}$ with $Q$ a $Q_7$ pattern in the cube $C$. If $q\ne C\setminus Q$, then some coordinate of $q$ takes a value not used by $C$. That value then occurs only once, contradicting \cref{lem:corestructure}(b).
\end{proof}

\subsection{The rank of \texorpdfstring{$Q_7$}{Q7}}

\begin{theorem}\label{thm:Q7rank}
$\rk(Q_7)=6$ over every field and over every nonzero commutative ring. Hence $\sav(Q_7)=1$.
\end{theorem}
\begin{proof}
\emph{Upper bound.} The decomposition $D_0$ of \cref{app:D0} has six terms with coefficients in $\{0,\pm1\}$. We checked it by expanding all $4^3=64$ coefficients, by hand and by computer.

\emph{Lower bound.} We free the three private lines in three batches of one, in the order $x_{11}$, $y_{11}$, $z_{11}$, as in the proof of \cref{thm:move}. The slice of $x_{11}$ is $y_{12}\otimes z_{21}$, which gives junk $\xi\otimes y_{12}\otimes z_{21}$ with $\xi\in\Span\{x_{12},x_{21},x_{22}\}$. The slice of $y_{11}$ is $z_{12}\otimes x_{21}$; it does not meet the junk, whose $y$-factor is $y_{12}$. This gives junk $x_{21}\otimes\eta\otimes z_{12}$. The slice of $z_{11}$ is $x_{12}\otimes y_{21}$; it meets neither junk, whose $z$-factors are $z_{21},z_{12}$. This gives junk $x_{12}\otimes y_{21}\otimes\zeta$. By \cref{lem:FR},
\[\rk(Q_7)=3+\min_{\xi,\eta,\zeta}\rk(T_3),\]
where
\[T_3=x_{12}y_{22}z_{21}+x_{21}y_{12}z_{22}+x_{22}y_{21}z_{12}+x_{22}y_{22}z_{22}+\xi y_{12}z_{21}+x_{21}\eta z_{12}+x_{12}y_{21}\zeta .\]
The $x$-slices of $T_3$ are
\[ N_{12}=y_{22}z_{21}+\xi_{12}y_{12}z_{21}+y_{21}\zeta,\quad N_{21}=y_{12}z_{22}+\xi_{21}y_{12}z_{21}+\eta z_{12},\quad N_{22}=y_{21}z_{12}+y_{22}z_{22}+\xi_{22}y_{12}z_{21}. \]
The entry $(y_{22},z_{22})$ occurs only in $N_{22}$. The entry $(y_{22},z_{21})$ occurs only in $N_{12}$, since $\eta z_{12}$ lies in column $z_{12}$ and $y_{21}\zeta$ in row $y_{21}$. The entry $(y_{12},z_{22})$ occurs only in $N_{21}$. So the three slices are independent, and $\rk(T_3)\ge3$ by \ref{R:flat}. The ring statement is \cref{lem:residue}.
\end{proof}

\begin{remark}
The proof avoids the rank of $\mm{2,2,2}$. Conversely, \cref{thm:Q7rank} together with \cref{prop:dec6} below shows that $\rk(\mm{2,2,2})=7$ is equivalent to the statement that no rank-$6$ decomposition of $Q_7$ extends to a rank-$6$ decomposition of $\mm{2,2,2}$ by absorbing the term $t_0$.
\end{remark}

\begin{example}[Layers are peelable]
If $S$ lies in one layer $\{j=j_0\}$, every $z$-line has degree at most one. Hence every $x$-line is movable and $S$ is peelable, in accordance with \cref{lem:blocks}. More generally, if no two points of $S$ share a $z$-line, then $S$ is peelable.
\end{example}

\section{The freeing calculus}\label{sec:freeing}

\subsection{Substitute and restrict}

\begin{lemma}[SR]\label{lem:SR}
Let $P$ be a set of lines in one direction and $K$ a set of lines in another direction, such that every point on a $P$-line lies on a $K$-line. Then $\rk(S)\ge|P|+\rk(S\setminus\stars(K))$. More generally, the same inequality holds for any tensor $T=T_{S}+J$ in which $J$ is supported on the $K$-coordinates and the $P$-slices of $T$ are linearly independent and supported on the $K$-coordinates.
\end{lemma}
\begin{proof}
Apply \cref{lem:FR} to $P$; the $P$-slices of a mask are independent since their supports are disjoint. Then restrict all $K$-variables to zero. Every freed slice $M_p$ is supported on $K$-coordinates and therefore dies, so all junk dies. What remains is $T_{S\setminus\stars K}$.
\end{proof}

\Cref{thm:move} is the special case in which $P$ consists of the private lines of the points of $v$ and $K=\{v\}$. In \cref{sec:bini} we use SR with residual tensors that are not peelable.

\begin{corollary}[Core freeing]\label{cor:corefreeing}
Suppose every point of $S$ that has a private line has exactly one. Let $\priv$ be the set of these points. Then
\[\rk(S)=|\priv|+\min_{w}\rk\Bigl(T_{S\setminus\priv}+\sum_{p\in\priv}\lambda_p\otimes\mu_p\otimes w_p\Bigr).\]
Here $\lambda_p\otimes\mu_p$ is the product of the two non-private lines of $p$, written in the order of the factors, and $w_p$ is a wildcard in the private direction of $p$. It ranges over the span of the lines of that direction that were not freed.
\end{corollary}
\begin{proof}
Free the private lines one direction at a time, as in \cref{thm:move}. A private line of direction $z$ is never a leg of a junk term created in another direction, because the two remaining legs of a private point are non-private by hypothesis. So the slices stay independent matrix units, and \cref{lem:FR} applies with equality.
\end{proof}

\subsection{The positional normal form}

Fix the $z$-direction. For a cell $c=(i,k)$ let $J(c)=\{j:(i,j,k)\in S\}$, so that $|J(c)|=\deg z_{ki}$. Think of the $X\times Y$ grid as divided into \emph{blocks} $B_j$, where $B_j$ consists of the rows $x_{\cdot j}$ and the columns $y_{j\cdot}$. The cell $c=(i,k)$ of block $j$ is the position $(x_{ij},y_{jk})$.

\begin{proposition}[Positional normal form]\label{prop:normalform}
Let $s_1=\#\{c:|J(c)|=1\}$. Then
\[\rk(S)=s_1+\min_W\rk(K_S+W),\]
where $K_S$ has one $z$-slice $\sum_{j\in J(c)}E^{(j)}_c$ for every cell $c$ with $|J(c)|\ge2$. Here $E^{(j)}_c$ is the matrix unit at cell $c$ of block $j$. The term $W$ ranges over tensors supported on the positions $(x_{ij},y_{jk})$ with $|J(i,k)|=1$, independently in every slice. Each fixed entry of $K_S$ appears at the \emph{same} cell in every block that carries it, and the wildcard positions are exactly the singleton cells, which are fixed zeros in all other slices. Moreover, the slices of $K_S$ are linearly independent, so $\rk(S)\ge s_1+\#\{c:|J(c)|\ge2\}$.
\end{proposition}
\begin{proof}
The singleton $z$-variables have distinct matrix units as slices, so \cref{lem:FR} with equality applies. The remaining slices each have a fixed entry equal to $1$ at a position where all other remaining slices have a fixed $0$, which proves independence.
\end{proof}

\subsection{Wildcard reachability}

Call a freeing step \emph{valid} if the freed slices are, at that moment, free of wildcards, of rank one and linearly independent.

\begin{lemma}[Wildcard reachability]\label{lem:reach}
Every completion problem reachable from $T_S$ by valid freeing steps, in any directions and in any order, has the form $T_{S'}+W$ where $S'\subseteq S$. The wildcard set of $W$ is the union, over the freed points $(i,j,k)$, of the fibre of the point in the freed direction:
\begin{itemize}
\item $z$-freed: the in-block cell $(x_{ij},y_{jk},\cdot)$, in every $z$-slice;
\item $x$-freed: the column $y_{jk}$ of the single slice $z_{ki}$, i.e.\ positions $(\cdot,y_{jk},z_{ki})$;
\item $y$-freed: the row $x_{ij}$ of the single slice $z_{ki}$, i.e.\ positions $(x_{ij},\cdot,z_{ki})$.
\end{itemize}
In particular, valid freeing never creates a wildcard at a position $(x_{ij},y_{j'k},z)$ with $j\neq j'$ (an \emph{off-block} position), except inside the row or column of a freed point.
\end{lemma}
\begin{proof}
Induction on the number of steps. A valid step frees a fixed rank-one slice, which in a mask is a single matrix unit, i.e.\ a single point $p$. By \cref{lem:FR} it replaces $p$ by $(\text{legs of }p)\otimes(\text{wildcard in the freed direction})$, which is exactly the listed fibre. Previously created wildcards are untouched, because a valid step only frees fixed slices.
\end{proof}

\Cref{lem:reach} explains why freeing alone cannot simulate the minrank completion problems of \cref{sec:linear}. Those problems need off-block wildcards that coexist with both diagonal points of a block. In \cref{sec:exchange} we show that the exchange moves coming from optimal decompositions of a cube have the same limitation.

\section{Rigidity of \texorpdfstring{$Q_7$}{Q7}}\label{sec:rigidity}

Write $X=(x_{ij})$, $Y=(y_{jk})$, $Z=(z_{ki})$ for $2\times2$ matrices of variables, so that $T_{\{1,2\}^3}=\tr(XYZ)=\mm{2,2,2}$. A rank-one tensor $\alpha\otimes\beta\otimes\gamma$ with $\alpha\in X$, $\beta\in Y$, $\gamma\in Z$ has a \emph{type} $(\rk\alpha,\rk\beta,\rk\gamma)$, where each factor is viewed as a $2\times 2$ matrix.

\subsection{Decompositions of \texorpdfstring{$Q_7$}{Q7} and of the cube}

For a tensor $T$ and an integer $r$, let $\Dec_r(T)$ denote the set of decompositions of $T$ of length $r$, viewed as sets of rank-one tensors.

\begin{proposition}\label{prop:dec6}
Over every commutative ring $A$, the map $D\mapsto D\cup\{t_0\}$ is a bijection
\[\Dec_6(T_{Q_7})\ \longrightarrow\ \{D'\in\Dec_7(\mm{2,2,2}): t_0\in D'\}.\]
\end{proposition}
\begin{proof}
If $t_0\in D$ for some $D\in\Dec_6(T_{Q_7})$, then $\mm{2,2,2}=T_{Q_7}+t_0$ would be a sum of six rank-one tensors (with $t_0$ counted twice and combined into $2t_0$). This contradicts \cref{thm:222} and \cref{lem:residue}. So $D\cup\{t_0\}$ is a decomposition of length $7$. Conversely, removing $t_0$ from $D'$ gives a decomposition of $T_{Q_7}$ of length $6$.
\end{proof}

The decomposition $D_0=\{T_1,\dots,T_6\}$ of \cref{app:D0} is integral. The set $D_0\cup\{t_0\}$ consists of one term $T_1$ of type $(2,2,2)$ and six terms $t_0,T_2,\dots,T_6$ of type $(1,1,1)$. Strassen's decomposition \cite{Strassen1969} has the same type distribution.

\subsection{Isotropy}

The group $\GL_2^{3}$ acts on $X\otimes Y\otimes Z$ by $(P,Q,R)\cdot(X,Y,Z)=(PXQ^{-1},QYR^{-1},RZP^{-1})$ and preserves $\tr(XYZ)$. Scalar triples $(\lambda,\lambda,\lambda)$ act trivially. Together with the cyclic shift $\sigma\colon(X,Y,Z)\mapsto(Y,Z,X)$ and the transposition $\theta\colon(X,Y,Z)\mapsto(Z^{\mathsf T},Y^{\mathsf T},X^{\mathsf T})$, it generates the isotropy group
\[\Gamma=\PGL_2^{3}\rtimes D_3\]
of $\mm{2,2,2}$ \cite{deGroote1978a,Burichenko2014,CILO2019}. The group $\Gamma$ acts on decompositions and preserves types.

\begin{lemma}[Stabiliser of $t_0$]\label{lem:stab}
$\mathrm{Stab}_\Gamma(t_0)=\mathbb T\rtimes D_3$, where $\mathbb T\cong(k^\times)^3$ is the image of the diagonal triples $(P,Q,R)=(\mathrm{diag}(p_1,p_2),\mathrm{diag}(q_1,q_2),\mathrm{diag}(r_1,r_2))$. The torus acts on variables by
\[ x_{ij}\mapsto\tfrac{p_i}{q_j}x_{ij},\qquad y_{jk}\mapsto\tfrac{q_j}{r_k}y_{jk},\qquad z_{ki}\mapsto\tfrac{r_k}{p_i}z_{ki}. \]
\end{lemma}
\begin{proof}
Both generators of $D_3$ fix $E_{11}\otimes E_{11}\otimes E_{11}$. So it suffices to determine the triples $(P,Q,R)$ fixing $t_0$. The condition $PE_{11}Q^{-1}\propto E_{11}$ says $Pe_1\propto e_1$ and $e_1^{\mathsf T}Q^{-1}\propto e_1^{\mathsf T}$. The two cyclic analogues give $Qe_1\propto e_1$, $e_1^{\mathsf T}R^{-1}\propto e_1^{\mathsf T}$, $Re_1\propto e_1$ and $e_1^{\mathsf T}P^{-1}\propto e_1^{\mathsf T}$. Hence each of $P,Q,R$ is both upper and lower triangular, i.e.\ diagonal. The formula for the action is a direct computation.
\end{proof}

\begin{lemma}\label{lem:free}
$\mathbb T$ acts freely on the set $D_0$.
\end{lemma}
\begin{proof}
The terms of $D_0$ have pairwise distinct supports in the variables, and $\mathbb T$ preserves supports. So an element fixing $D_0$ as a set fixes each term, and in particular fixes each factor up to scalars. The $x$-factor $x_{21}-x_{22}$ of $T_2$ forces $q_1=q_2$. The $x$-factor $x_{22}-x_{12}$ of $T_6$ forces $p_1=p_2$. The $y$-factor $y_{21}-y_{22}$ of $T_2$ forces $r_1=r_2$. So the element is trivial in $\PGL_2^{3}$.
\end{proof}

\begin{lemma}\label{lem:D3}
$D_3\subseteq\mathbb T\cdot\mathrm{Aut}(D_0)$. Explicitly, let $\delta=\mathrm{diag}(1,-1)$ and
\[\tau_1=(\delta,\ I_2,\ \delta),\qquad\tau_2=(\delta,\ \delta,\ \delta).\]
Then $\tau_1\sigma$ maps $D_0\cup\{t_0\}$ to itself, inducing the permutation $(T_3\,T_4\,T_5)$ on the terms, and $\tau_2\theta$ maps $D_0\cup\{t_0\}$ to itself, inducing $(T_2\,T_6)(T_3\,T_5)$.
\end{lemma}
\begin{proof}
Direct verification on each of the seven terms; we did it by hand and by computer (\cref{app:isotropy}).
\end{proof}

\begin{lemma}\label{lem:transitive}
The automorphism group of the decomposition $D_0\cup\{t_0\}$ acts transitively on its six terms of type $(1,1,1)$. Explicitly, put
\[ g=(P,Q,R),\qquad P=\begin{pmatrix}-1&-1\\0&1\end{pmatrix},\quad Q=\begin{pmatrix}0&-1\\-1&0\end{pmatrix},\quad R=\begin{pmatrix}-1&0\\-1&1\end{pmatrix}. \]
Then $g$ maps $D_0\cup\{t_0\}$ to itself and induces the involution $(t_0\,T_3)(T_2\,T_5)(T_4\,T_6)$. Together with \cref{lem:D3}, the induced permutation group on the seven terms has order $36$.
\end{lemma}
\begin{proof}
Direct verification (\cref{app:isotropy}). The orbit of $t_0$ under $\langle g,\tau_1\sigma,\tau_2\theta\rangle$ is $\{t_0,T_2,\dots,T_6\}$. A closure computation gives a group of order $36$, consistent with Burichenko's description of the automorphism group of Strassen's algorithm as $S_3\times S_3$ \cite{Burichenko2014,Burichenko2015}.
\end{proof}

\subsection{Uniqueness}

\begin{definition}
We say that $\mathrm{dG}(k)$ holds if $\Gamma(k)$ acts transitively on $\Dec_7(\mm{2,2,2})$ over the field $k$.
\end{definition}

De~Groote proved this transitivity \cite{deGroote1978b}. Burichenko \cite[Thm.~3]{Burichenko2014} states it for infinite fields of characteristic $0$; he points out gaps in two propositions of \cite{deGroote1978b} and mentions an independent proof. Chiantini, Ikenmeyer, Landsberg and Ottaviani use it over $\C$ \cite{CILO2019}. We do not know a published proof covering finite fields. Over $\F_2$, \cref{prop:F2count} below gives an independent verification of all consequences we need.

\begin{theorem}\label{thm:Q7unique}
Assume $\mathrm{dG}(k)$. Then $\Dec_6(T_{Q_7})=\{\tau\cdot D_0:\tau\in\mathbb T(k)\}$, a single free orbit of the torus $(k^\times)^3$. Consequently:
\begin{enumerate}[label=(\alph*)]
\item over $\F_q$, $Q_7$ has exactly $(q-1)^3$ rank-$6$ decompositions;
\item over $\Q$, $\RR$ and $\C$ the rank-$6$ decompositions form a $3$-dimensional family;
\item if $\mathrm{dG}(\Q)$ holds, then $Q_7$ has exactly $8$ rank-$6$ decompositions over $\Z$, namely $\tau D_0$ with $\tau$ ranging over the diagonal sign matrices.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $D\in\Dec_6(T_{Q_7})$. By \cref{prop:dec6} and $\mathrm{dG}(k)$, $D\cup\{t_0\}=h\cdot(D_0\cup\{t_0\})$ for some $h\in\Gamma$. Since $h$ preserves types, $h^{-1}t_0$ is a term of type $(1,1,1)$ of $D_0\cup\{t_0\}$. By \cref{lem:transitive} there is an automorphism $a$ of $D_0\cup\{t_0\}$ with $a\,t_0=h^{-1}t_0$. Then $ha\in\mathrm{Stab}_\Gamma(t_0)=\mathbb T\rtimes D_3$ (\cref{lem:stab}), and $D=ha\cdot D_0$. By \cref{lem:D3}, $D\in\mathbb T\cdot D_0$. Freeness is \cref{lem:free}. Parts (a) and (b) follow.

For (c), a $\Z$-decomposition is a $\Q$-decomposition, so it equals $\tau D_0$ with $\tau\in\mathbb T(\Q)$. Put $s=q_1/q_2$, $t=p_2/p_1$ and $\rho=r_2/r_1$, after normalising $p_1=q_2=r_1=1$ up to scalars. The monomials $x_{11}y_{12}z_{21}$, $x_{21}y_{11}z_{12}$ and $x_{12}y_{21}z_{11}$ (the points with private lines) each occur in exactly one term ($T_5$, $T_4$, $T_3$ respectively), with coefficient $1$. Write each term of an integral decomposition as $\lambda\cdot a\otimes b\otimes c$ with $a,b,c$ primitive integer vectors. By Gauss's lemma (content is multiplicative), the coefficient of the private monomial forces the relevant coordinates of the primitive factors to be $\pm1$, and forces $\lambda=\pm1$. The $x$-factor of $\tau T_5$ is proportional to $(1,-s,-t,st)$ in the basis $x_{11},x_{12},x_{21},x_{22}$, so $s,t\in\Z$. The $y$-factor of $\tau T_4$ is proportional to $(1,-\rho^{-1},s^{-1},-(s\rho)^{-1})$, which forces $s=\pm1$ and $\rho^{-1}\in\Z$. The $z$-factor of $\tau T_3$ is proportional to $(1,t^{-1},\rho,\rho t^{-1})$, which forces $t=\pm1$ and $\rho\in\Z$, hence $\rho=\pm1$. Thus $\tau$ is a sign matrix, and the $2^3=8$ sign classes give distinct decompositions by \cref{lem:free}.
\end{proof}

\begin{proposition}[Exhaustive count over $\F_2$]\label{prop:F2count}
Over $\F_2$, $\mm{2,2,2}$ has no decomposition of length $6$ and exactly $36$ decompositions of length $7$. Moreover $T_{Q_7}$ has no decomposition of length $5$ and exactly one decomposition of length $6$, namely $D_0\bmod 2$.
\end{proposition}
\begin{proof}
Computer enumeration (\cref{app:F2}). A decomposition of length $r=\rk$ of a tensor with $X$-slice space $W$ is the same as a set of $r$ linearly independent rank-one matrices in $Y\otimes Z$ whose span contains $W$. Minimality forces independence, and the $X$-factors are then determined. We enumerate such sets by depth-first search over the $225$ rank-one $4\times4$ matrices over $\F_2$, pruning with the dimension of the intersection with $W$.
\end{proof}

The count $36$ agrees with the orbit count. Over $\F_2$ the $\Gamma$-orbit of $t_0$ consists of the $216$ rank-one tensors $a\alpha^{\mathsf T}\otimes b\beta^{\mathsf T}\otimes c\gamma^{\mathsf T}$ with $\alpha\cdot b=\beta\cdot c=\gamma\cdot a=1$ (see \cref{prop:exchange}). Each decomposition contains six of them, and by \cref{prop:F2count} each of them lies in exactly one decomposition, so $216/6=36$. In particular, the conclusion of \cref{thm:Q7unique} holds over $\F_2$ unconditionally.

\begin{corollary}[Pure-factor law]\label{cor:purefactor}
Assume $\mathrm{dG}(k)$, or $k=\F_2$. In every rank-$6$ decomposition of $Q_7$, the factors proportional to a single variable are exactly the six near lines $x_{12},x_{21},y_{12},y_{21},z_{12},z_{21}$, and each occurs as such a factor in exactly one term. In particular, a private or far line of $Q_7$ never occurs as a pure factor.
\end{corollary}
\begin{proof}
In $D_0$ the pure factors are $x_{12},y_{21}$ (in $T_3$), $x_{21},z_{12}$ (in $T_4$) and $y_{12},z_{21}$ (in $T_5$). The torus $\mathbb T$ maps pure factors to multiples of the same variables, and \cref{thm:Q7unique} (or \cref{prop:F2count}) says that every decomposition is a torus translate of $D_0$.
\end{proof}

\section{Gluing laws}\label{sec:gluing}

Throughout this section $A$ and $B$ are point-disjoint masks, $S=A\cup B$, and $L$ is the set of lines that carry points of both $A$ and $B$. We write $A\setminus L$ for the points of $A$ lying on no line of $L$, and $A\sqcup B$ for a variable-disjoint copy (direct sum) of $A$ and $B$.

\begin{theorem}[Gluing laws]\label{thm:gluing}
Over every field:
\begin{enumerate}[label=(\alph*)]
\item $\rk(A\cup B)\le\rk(A)+\rk(B)$, i.e.\ $\sav(A\cup B)\ge\sav(A)+\sav(B)$.
\item (Restriction bound) $\rk(A\cup B)\ge\rk((A\setminus L)\sqcup(B\setminus L))$. If one of $A\setminus L$, $B\setminus L$ is peelable, the right side equals $\rk(A\setminus L)+\rk(B\setminus L)$.
\item (Split bound) $\rk(A\cup B)\ge\rk(A\sqcup B)-\sum_{v\in L}\min(\deg_Av,\deg_Bv)$.
\item (Bridge criterion) Suppose $L=\{v\}$ and $\deg_Av=1$, with $A$-point $p$ on $v$, and let $\beta_p$ be the term of $p$ with $v$ replaced by $v^A-v^B$. Then $\rk(A\cup B)=\rk(A\sqcup B)-1$ if and only if $A\sqcup B$ has an optimal decomposition containing $\beta_p$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) is \ref{R:sub}. (b) Restrict every $v\in L$ to $0$. This kills exactly the points on $L$, and what remains is variable-disjoint. If, say, $A\setminus L$ is peelable, the Move steps for $A\setminus L$ remain valid in the disjoint union, because privacy is local. So $\rk=|A\setminus L|+\rk(B\setminus L)$. (c) Split the shared variables one at a time. Give $B$'s copy of $v$ a new name $v'$. Then $T_{\mathrm{new}}=T_{\mathrm{old}}+(v'-v)\otimes\beta$, where $\beta$ is the current $v$-slice of $B$. This slice is a sum of $\deg_Bv$ matrix units in distinct rows and columns, so the rank changes by at most $\deg_Bv$. Splitting from the $A$ side instead gives $\deg_Av$. (d) If $T_{A\sqcup B}$ has an optimal decomposition containing $\beta_p$, delete $\beta_p$ and identify $v^A$ and $v^B$ with $v$. This gives a decomposition of $T_{A\cup B}$ of length $\rk(A\sqcup B)-1$. Conversely, a decomposition of $T_{A\cup B}$ of length $\rk(A\sqcup B)-1$, with $v$ renamed $v^B$, plus $\beta_p$ is a decomposition of $T_{A\sqcup B}$ of length $\rk(A\sqcup B)$ that contains $\beta_p$.
\end{proof}

\begin{definition}
A set $L$ of lines is \emph{inessential} for $A$ if $\rk(A\setminus L)=\rk(A)$, and \emph{essential} otherwise.
\end{definition}

\begin{corollary}[Inert gluing]\label{cor:inertgluing}
If $L$ is inessential for $A$ and for $B$, and one of $A\setminus L$, $B\setminus L$ is peelable, then $\rk(A\cup B)=\rk(A)+\rk(B)$.
\end{corollary}

\begin{lemma}\label{lem:Q}
A set $L$ of lines is inessential for $Q_7$ if and only if $L$ contains no line of $Q_7$, or $L$ contains exactly one line of $Q_7$ and that line is private. Every nonempty set of lines of a full cube is essential for it.
\end{lemma}
\begin{proof}
Removing a nonempty set of points from $Q_7$ leaves at most $6$ points, which form a peelable mask (\cref{cor:small}) of rank $7-|P|$. So $L$ is inessential if and only if it meets $Q_7$ in at most one point. A non-private line contains two points, two distinct lines of $Q_7$ cover at least two points, and a private line covers one. For the full cube, every line has two points and removing them leaves at most $6$ points of rank at most $6<7$.
\end{proof}

\subsection{Inertness of \texorpdfstring{$Q_7$}{Q7} along a single line}

\begin{theorem}[Single-line inertness]\label{thm:inert}
Let $A$ be a copy of $Q_7$, and let $B$ be any mask point-disjoint from $A$ such that $T_A$ and $T_B$ share exactly one variable $v$, which may be any line of $A$. Then over every field and every nonzero commutative ring
\[\rk(A\cup B)=6+\rk(B).\]
The same conclusion holds if the shared variables form any pair of non-private lines of $A$ in a common direction.
\end{theorem}
\begin{proof}
The upper bound is \cref{thm:gluing}(a) with \cref{thm:Q7rank}. For the lower bound we use the standard copy $A=Q_7$. By the $S_3$-symmetry of $Q_7$ it suffices to treat $v\in\{x_{11},x_{12},x_{21},x_{22}\}$, where $x_{12}$ and $x_{21}$ are in fact symmetric. In each case we perform one SR step (\cref{lem:SR}) of gain $1$, followed by Move steps (\cref{thm:move}) that remove the remaining $5$ points of $A$. These steps never use $v$, neither as a moved line nor as a private line, so they are valid in $A\cup B$ and leave $B$ intact. The certificates are listed in \cref{tab:inert}. We verify the first row. SR with $P=\{x_{11}\}$ and $K=\{y_{12}\}$ applies because the only point of $x_{11}$, namely $(1,1,2)$, lies on $y_{12}$, and the restriction removes $(1,1,2)$ and $(2,1,2)$. Next, $x_{21}=\{(2,1,1)\}$ is movable via the private line $y_{11}$. Then $y_{21}=\{(1,2,1),(2,2,1)\}$ is movable via $z_{11}$ and $z_{12}$, since $z_{12}$ has lost $(2,1,1)$. Finally $y_{22}=\{(1,2,2),(2,2,2)\}$ is movable via $z_{21}$ and $z_{22}$, which have lost $(1,1,2)$ and $(2,1,2)$. All lines used are lines of $A$ different from $v$, so the steps are valid in $A\cup B$. The total gain is $1+1+2+2=6$, and $T_B$ remains. The other rows are checked in the same way. All of them were also verified mechanically, together with certificates for all $12$ lines and all $9$ one-direction pairs of non-private lines (\cref{app:certs}).
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
shared line(s) & SR step & Move sequence & private lines used\\
\midrule
$x_{12}$ or $x_{22}$ & $P=\{x_{11}\}$, $K=\{y_{12}\}$ & $x_{21}$, $y_{21}$, $y_{22}$ & $y_{11},z_{11},z_{12},z_{21},z_{22}$\\
$x_{21}$ & $P=\{x_{11}\}$, $K=\{y_{12}\}$ & $x_{12}$, $x_{22}$, $y_{11}$ & $z_{11},z_{21},y_{21},y_{22},z_{12}$\\
$x_{11}$ & $P=\{y_{11}\}$, $K=\{z_{12}\}$ & $y_{21}$, $y_{22}$, $y_{12}$ & $z_{11},x_{12},x_{22},z_{21},x_{21}$\\
$\{x_{12},x_{22}\}$ & $P=\{x_{11}\}$, $K=\{y_{12}\}$ & $x_{21}$, $y_{21}$, $y_{22}$ & $y_{11},z_{11},z_{12},z_{21},z_{22}$\\
$\{x_{21},x_{22}\}$ & $P=\{x_{11}\}$, $K=\{y_{12}\}$ & $x_{12}$, $z_{22}$, $z_{12}$ & $z_{11},z_{21},y_{22},y_{11},y_{21}$\\
$\{x_{12},x_{21}\}$ & $P=\{x_{11}\}$, $K=\{y_{12}\}$ & $y_{22}$, $y_{21}$, $y_{11}$ & $z_{21},z_{22},z_{11},x_{22},z_{12}$\\
\bottomrule
\end{tabular}
\caption{SR-and-peel certificates for \cref{thm:inert}, for $A=\{1,2\}^3\setminus\{(1,1,1)\}$.}\label{tab:inert}
\end{table}

\begin{corollary}\label{cor:twoQ7line}
Two copies of $Q_7$ that are point-disjoint and share exactly one line have rank exactly $12$, whatever the types of the shared line on the two sides. If the shared line is private on both sides, the lower bound also follows from \cref{thm:gluing}(b): restricting it leaves two variable-disjoint $6$-point masks.
\end{corollary}

\begin{remark}
\Cref{thm:inert} contrasts with the variable-disjoint case $\rk(Q_7\sqcup T)=6+\rk(T)$. For the disjoint case one may invoke the additivity results of Buczy\'nski--Postinghel--Rupniewski \cite{BPR2020}, valid for small tensors such as $Q_7$, which is concise in a $4$-dimensional space with rank $6=4+2$. \Cref{thm:inert} needs no such input. What it shows is that a single shared line never lets $Q_7$ cancel against its neighbour.
\end{remark}

\subsection{Locality and non-locality of savings}

\begin{proposition}[Lower locality]\label{prop:lowerlocality}
For every mask, $\sav(S)\ge\nu(S)$. More generally $\sav(S)\ge\sum_t\sav(S_t)$ for every family of pairwise point-disjoint sub-masks $S_t\subseteq S$.
\end{proposition}
\begin{proof}
Monotonicity and superadditivity (\cref{lem:saving}).
\end{proof}

Call \emph{Conjecture~Q} the statement that every $Q_7$-free mask has saving $0$. Deleting a point lowers the saving by at most one. So Conjecture~Q is equivalent to the \emph{covering form} $\sav(S)\le\tau_Q(S)$ for all $S$, where $\tau_Q(S)$ is the minimum number of points meeting every $Q_7$ pattern. Under Conjecture~Q one would get $\nu\le\sav\le\tau_Q\le7\nu$, and the saving would be determined, up to a factor $7$, by a greedy packing. \Cref{thm:BB12} shows that Conjecture~Q is false. The next proposition shows that, even when $Q_7$ patterns are present, the saving can exceed the packing number.

\begin{proposition}[Non-locality]\label{prop:nonlocal}
Over every field, $\sav(\mm{2,3,3})\ge3$ and $\sav(\mm{3,3,3})\ge4$, while the fractional $Q_7$ packing numbers satisfy $\nu^*(\mm{2,3,3})\le18/7<3$ and $\nu^*(\mm{3,3,3})\le27/7<4$. Over $\F_2$, $\sav(\mm{2,3,3})=3$ and $\nu(\mm{2,3,3})=2$.
\end{proposition}
\begin{proof}
The upper bounds $\rk(\mm{2,3,3})\le15$ \cite{HopcroftKerr1971} and $\rk(\mm{3,3,3})\le23$ \cite{Laderman1976} hold over every field. A $Q_7$ pattern has $7$ points, which gives the bound on $\nu^*$. Over $\F_2$, $\rk(\mm{2,3,3})=15$ by Hopcroft and Kerr's lower bound for algorithms over $\mathrm{GF}(2)$ \cite{HopcroftKerr1971}; see the table in \cite{Wang2026}. Two disjoint $Q_7$ patterns are $\{1,2\}\times\{1,2\}\times\{1,2\}\setminus\{(1,2,2)\}$ and $\{1,2\}\times\{2,3\}\times\{2,3\}\setminus\{(2,2,2)\}$.
\end{proof}

In the second example the third unit of saving comes from gluing along essential lines. One can view $\mm{2,3,3}$ as $\mm{2,2,3}$ together with a planar $6$-point layer $\{j=3\}$, which shares only the six $z$-lines of that layer; all of these are private on the layer side. Then $\rk(\mm{2,3,3})=15<11+6$ over $\F_2$, so gluing along essential lines can create extra saving. On the other hand, $\mm{2,2,4}$, viewed as two cubes sharing all four $x$-lines (each essential on both sides), has rank $14=7+7$ over $\F_2$. So essential lines need not create extra saving either.

\subsection{Layer masks}

\begin{theorem}[$2\times2\times n$ layer masks]\label{thm:layers}
Let $S\subseteq[2]\times[2]\times[n]$ have exactly $n$ nonempty layers $S^{(k)}=\{(i,j):(i,j,k)\in S\}$, of which $f$ are full ($|S^{(k)}|=4$) and $d=n-f$ have three points. Over every field,
\[ \min(f,d)+\Bigl\lfloor\frac{f-\min(f,d)}{2}\Bigr\rfloor\ \le\ \sav(S)\ \le\ 4n-\rk(\mm{2,2,n}). \]
In particular, if $f\ge d$ and $\rk_\F(\mm{2,2,n})=\lceil7n/2\rceil$, then $\sav(S)=\lfloor n/2\rfloor$ exactly. The hypothesis holds over $\F_2$ for all $n$ \cite{HopcroftKerr1971}, and over every field for $n\le4$. For $n\le3$ this is \cite{Winograd1971,Alekseyev1985}, and for $n=4$ Alekseev's lower bound $3n+2$ \cite{Alekseev2015} equals $\lceil7n/2\rceil=14$.
\end{theorem}
\begin{proof}
Lower bound: pair each three-point layer with a full layer. The union of the two layers is a $Q_7$ pattern in a cube, since any seven points of a cube form a $Q_7$ pattern. Pair the remaining full layers into full cubes. Each pair has saving $1$, and superadditivity applies. Upper bound: monotonicity and $S\subseteq[2]\times[2]\times[n]$. If $f\ge d$, the lower bound equals $\lfloor(f+d)/2\rfloor=\lfloor n/2\rfloor$, and $4n-\lceil7n/2\rceil=\lfloor n/2\rfloor$. The rank $\rk(\mm{2,2,3})=11$ over every field is Alekseyev's theorem \cite{Alekseyev1985}, since rank is invariant under permuting the three dimensions. For larger $n$ over arbitrary fields only lower bounds of the form $3n+O(1)$ are known: $3n+1$ by Bl\"aser \cite{Blaser2003}, and $3n+2$ for $n\ge3$ by Alekseev \cite{Alekseev2015}.
\end{proof}

In this family the saving is a matching number. Layers pair up, two three-point layers cannot pair with each other, and adding a full layer alternately increases the saving by $0$ and $1$. If $f=0$ (all layers deficient), every cube consists of two three-point layers and the mask is $Q_7$-free. The smallest interesting case $A_4$ is treated in \cref{sec:A4}.

\section{\texorpdfstring{$Q_7$}{Q7}-free masks with positive saving}\label{sec:bini}

\subsection{Bini masks}

A \emph{Bini mask} is a cube minus one line, i.e.\ minus two points that share a line. The standard one is
\[ \mathrm{Bini}=\{1,2\}^3\setminus\{(1,1,1),(1,1,2)\}, \]
which is $Q_7$ minus the point $(1,1,2)$ of its private line $x_{11}$. It is the tensor of the product of a $2\times2$ matrix with one zero entry and a full $2\times2$ matrix, studied by Bini, Capovani, Lotti and Romani \cite{BCLR1979}. It has border rank $5$ but rank $6$; the rank is $6$ because it has $6$ points (\cref{cor:small}). The term $T_5=(x_{11}-x_{12}-x_{21}+x_{22})\otimes y_{12}\otimes z_{21}$ is the only term of $D_0$ that contains $x_{11}$. Substituting $x_{11}:=\xi=x_{12}+x_{21}-x_{22}$ in the identity $T_{Q_7}=\sum_{t\le6}T_t$ kills $T_5$ and turns the point $(1,1,2)$ into $\xi\otimes y_{12}\otimes z_{21}$:
\begin{equation}\label{eq:bini}
T_{\mathrm{Bini}}=T_1+T_2+T_3+T_4+T_6-\xi\otimes y_{12}\otimes z_{21}.
\end{equation}
We call $(1,1,2)$ the \emph{virtual point} of the Bini mask; its two remaining lines $y_{12}$ and $z_{21}$ are the \emph{legs}. Equation \eqref{eq:bini} expresses $T_{\mathrm{Bini}}$ as five terms plus a correction term supported on the legs of the virtual point. When several Bini masks share the legs of a common virtual point, their corrections merge into one term.

\subsection{BB12}

Let $A=\{1,2\}^3\setminus\{(1,1,1)\}$, $B=\{1,3\}\times\{1,3\}\times\{2,3\}\setminus\{(1,1,3)\}$ and $p=(1,1,2)$. Then $A\setminus p$ and $B\setminus p$ are Bini masks with the common virtual point $p$, and they share exactly the two lines $y_{12}$ and $z_{21}$. Put
\[\mathrm{BB12}=(A\setminus p)\cup(B\setminus p)=\{121,122,132,133,211,212,221,222,312,313,332,333\},\]
writing $ijk$ for $(i,j,k)$.

\begin{theorem}\label{thm:BB12}
BB12 is a $Q_7$-free core, and $\rk(\mathrm{BB12})=11$ over every field and every nonzero commutative ring. The upper bound is given by an integral decomposition.
\end{theorem}
\begin{proof}
\emph{$Q_7$-freeness.} Every $x$-line of BB12 has exactly two points, and the set of $x$-lines is $[3]^2\setminus\{(1,1),(2,3),(3,2)\}$. This set contains no $2\times2$ combinatorial rectangle: if row $1$ is used, the columns must be $\{2,3\}$, and then either second row meets $(2,3)$ or $(3,2)$; the rows $\{2,3\}$ have no common column. Hence every cube meets BB12 in at most three $x$-lines, so in at most $6$ points.

\emph{Core.} The private lines are $y_{11},y_{13},z_{11},z_{31}$, belonging to the points $211$, $313$, $121$ and $133$, one per point. Each line of degree $2$ contains a point without a private line. (This is also verified by computer.)

\emph{Upper bound.} Apply \eqref{eq:bini} to $A\setminus p$, and to $B\setminus p$ through the relabelling $i\colon3\mapsto2$, $j\colon3\mapsto2$, $k\colon(3,2)\mapsto(1,2)$, which maps $B$ onto $Q_7$ and fixes $p$, $y_{12}$ and $z_{21}$. Adding the two identities gives
\[ T_{\mathrm{BB12}}=\sum_{A:\,T_1,T_2,T_3,T_4,T_6}+\sum_{B:\,T'_1,T'_2,T'_3,T'_4,T'_6}-(x_{12}+x_{21}-x_{22}+x_{13}+x_{31}-x_{33})\otimes y_{12}\otimes z_{21}, \]
a decomposition with $11$ terms, listed in \cref{app:BB12}.

\emph{Lower bound.}
(i) Core freeing (\cref{cor:corefreeing}) of the four private lines gives $\rk=4+\min\rk(T')$, where
\begin{align*}
T'={}&x_{12}\otimes(y_{22}z_{21}+y_{21}\zeta_1)+x_{21}\otimes(y_{12}z_{22}+\eta_1z_{12})+x_{22}\otimes(y_{21}z_{12}+y_{22}z_{22})\\
&+x_{13}\otimes(y_{32}z_{21}+y_{33}\zeta_2)+x_{31}\otimes(y_{12}z_{23}+\eta_2z_{33})+x_{33}\otimes(y_{32}z_{23}+y_{33}z_{33}),
\end{align*}
with wildcards $\zeta_1,\zeta_2$ (in $Z$) and $\eta_1,\eta_2$ (in $Y$).
(ii) Apply \cref{lem:SR} to $T'$ with $P=\{x_{12},x_{22}\}$, whose slices lie in the rows $y_{21},y_{22}$, and $K=\{y_{21},y_{22}\}$. This gains $2$ and deletes the terms involving $y_{21}$ and $y_{22}$.
(iii) Apply \cref{lem:SR} with $P=\{x_{21}\}$, whose slice $y_{12}z_{22}+\eta'_1z_{12}$ lies in the columns $z_{22},z_{12}$, and $K=\{z_{22},z_{12}\}$. This gains $1$. The remaining tensor is
\[ B_{\mathrm{res}}=x_{13}\otimes(y_{32}z_{21}+y_{33}\zeta'_2)+x_{31}\otimes(y_{12}z_{23}+\eta'_2z_{33})+x_{33}\otimes(y_{32}z_{23}+y_{33}z_{33}). \]
(iv) We have $T_{B\setminus p}=B_{\mathrm{res}}+x_{13}\otimes y_{33}\otimes(z_{31}-\zeta'_2)+x_{31}\otimes(y_{13}-\eta'_2)\otimes z_{33}$. Since $B\setminus p$ has $6$ points, it has rank $6$ (\cref{cor:small}), so $\rk(B_{\mathrm{res}})\ge4$.
In total, $\rk(\mathrm{BB12})\ge4+2+1+4=11$.
\end{proof}

\begin{corollary}\label{cor:C14}
Let $A,B,p$ be as above, so that $A$ and $B$ are copies of $Q_7$ meeting exactly in the point $p$. Then $\rk(A\cup B)=11$ and $\sav(A\cup B)=2$, although $\nu(A\cup B)=1$.
\end{corollary}
\begin{proof}
$A\cup B=\mathrm{BB12}\cup\{p\}$, and adding the term $x_{11}\otimes y_{12}\otimes z_{21}$ merges into the shared correction term of the decomposition of BB12. This gives $\rk\le11$, and monotonicity gives $\rk\ge\rk(\mathrm{BB12})=11$. Finally, $\nu(A\cup B)\le\lfloor13/7\rfloor=1$, since two disjoint patterns would need $14$ points.
\end{proof}

\subsection{Bini bundles}

\begin{theorem}[Bini bundles]\label{thm:bundles}
For $t=1,\dots,m$ let $\mathrm{Bini}_t=\{1,a_t\}\times\{1,b_t\}\times\{2,c_t\}$ minus its two points $(1,1,2),(1,1,c_t)$, where the $a_t\ge2$ are distinct, the $b_t\ge2$ are distinct, and the $c_t\neq2$ are distinct. Let $S_m=\bigcup_t\mathrm{Bini}_t$. Then $|S_m|=6m$, $S_m$ is $Q_7$-free, and
\[\rk(S_m)=5m+1\]
over every field. The upper bound holds over every commutative ring. In particular $\sav(S_m)=m-1$, and for $m\ge2$ the mask $S_m$ is a core.
\end{theorem}
\begin{proof}
The blocks share exactly the lines $y_{12}$ and $z_{21}$, since all other lines of $\mathrm{Bini}_t$ involve one of $a_t$, $b_t$, $c_t$. The upper bound uses five terms of \eqref{eq:bini} per block, relabelled, plus one shared correction term $-(\sum_t\xi_t)\otimes y_{12}\otimes z_{21}$. $Q_7$-freeness follows from the rectangle argument of \cref{thm:BB12}: the $x$-lines are $(1,b_t)$, $(a_t,1)$ and $(a_t,b_t)$, and they contain no $2\times2$ rectangle. For the lower bound, core freeing of the $2m$ private lines $y_{1c_t}$ and $z_{c_t1}$ gains $2m$. For $t<m$, steps (ii) and (iii) of the proof of \cref{thm:BB12}, applied to the lines of block $t$ only (that is, $P=\{x_{1b_t},x_{a_tb_t}\}$ with $K=\{y_{b_t2},y_{b_tc_t}\}$, then $P=\{x_{a_t1}\}$ with $K=\{z_{2a_t},z_{c_ta_t}\}$), gain $3$ each. All restricted lines are private to block $t$. The last block gains at least $4$ by step (iv). In total, $\rk\ge2m+3(m-1)+4=5m+1$. The core property was verified by computer for $m\le6$. In general, each point with a private line has exactly one, and every line of degree $2$ contains a point without a private line.
\end{proof}

\begin{corollary}\label{cor:conjQfalse}
Conjecture~Q is false, and so is its covering form $\sav\le\tau_Q$: there are $Q_7$-free masks with arbitrarily large saving. Savings are not bounded by any function of $\nu$.
\end{corollary}

\begin{remark}[Border rank]\label{rem:border}
Since the Bini mask has border rank $5$ \cite{BCLR1979}, subadditivity of border rank gives $\brk(S_m)\le5m$. So the saving of the Bini bundle in rank, $m-1$, is one less than its saving in border rank, $m$. The bundles realise, in exact rank, the classical idea of Bini and Sch\"onhage that corrections of approximate algorithms can be shared \cite{Bini1980,Schonhage1981}.
\end{remark}

\subsection{Prisms}

\begin{definition}
For $m\ge3$ let $\pi(i)=i+1\bmod m$ and
\[P_m=\{(i,j,k): i\in[m],\ j\in\{1,2\},\ k\in\{i,\pi(i)\}\}.\]
\end{definition}

The mask $P_m$ has $4m$ points, and every line has degree $2$: $x_{ij}$ contains $(i,j,i),(i,j,\pi i)$; $y_{jk}$ contains $(k,j,k),(\pi^{-1}k,j,k)$; $z_{ki}$ contains $(i,1,k),(i,2,k)$. So $P_m$ is a core. It is $Q_7$-free: the pattern $\{(i,k):k\in\{i,\pi i\}\}$ contains no $2\times2$ rectangle for $m\ge3$, so a cube meets $P_m$ in at most three $(i,k)$-cells, i.e.\ in at most $6$ points. Up to relabelling, $P_3$ is the bilinear map $(Y,Z)\mapsto YZ$ with $Y$ a $2\times3$ matrix and $Z$ a $3\times3$ matrix with zero diagonal.

\begin{theorem}\label{thm:prism}
Over every field, $4m-2\le\rk(P_m)\le4m$, and $\rk(P_3)\le11$ by an integral decomposition. Hence $\rk(P_3)\in\{10,11\}$.
\end{theorem}
\begin{proof}
\emph{Lower bound.} Apply \cref{lem:SR} with $P=\{z_{21},z_{22}\}$ and $K=\{y_{12},y_{22}\}$. The four points of $P$ are $(1,j,2)$ and $(2,j,2)$, $j=1,2$, and they are exactly the points of $y_{12}\cup y_{22}$. So $\rk(P_m)\ge2+\rk(R_m)$, where $R_m=P_m\setminus\{k=2\}$. We claim that $R_m$ is peelable, which gives $\rk(R_m)=4m-4$. In $R_m$ the lines $x_{1j}=\{(1,j,1)\}$ and $x_{2j}=\{(2,j,3)\}$ are private. Peel along the ladder:
\begin{multline*} z_{32}\ (\text{via }x_{21},x_{22}),\ z_{33}\ (\text{via }y_{13},y_{23}),\ z_{43}\ (\text{via }x_{31},x_{32}),\\ z_{44}\ (\text{via }y_{14},y_{24}),\ \dots,\ z_{1m}\ (\text{via }x_{m1},x_{m2}),\ z_{11}\ (\text{via }x_{11},x_{12}). \end{multline*}
At each step, the two points of the $z$-line have private lines because their partners on the corresponding $x$- or $y$-lines were removed in the previous step. The ladder exhausts $R_m$.

\emph{Upper bound for $P_3$.} In the coordinates $(i,j,k)$ with $i,k\in[3]$, $j\in[2]$, $k\neq i$, write $o_{ji}:=x_{ij}$. Then $P_3$ splits as $\mathrm{Bini}_1\cup\mathrm{Bini}_2$, where $\mathrm{Bini}_1$ uses the $Z$-cells $(1,3),(2,1),(2,3)$ and $\mathrm{Bini}_2$ uses $(1,2),(3,1),(3,2)$. Both are cubes minus the virtual line $z_{11}$, with the common virtual point $(j,k,i)=(2,1,1)$ and legs $y_{21},o_{21}$. Merging the two corrections gives the $11$ terms of \cref{app:P3}, which we verified exactly over $\Z$.
\end{proof}

\Cref{lem:deg2} gives only $\rk(P_m)\ge2m+1$; the ladder argument is much stronger. The exact value of $\rk(P_m)$ for $m\ge4$, and whether $\rk(P_3)=10$ or $11$, are open (\cref{prob:prism}).

\subsection{Honeycombs}

For $n\ge3$ let $D_n=\{(i,j,k)\in(\Z/n)^3:i+j+k\in\{0,1\}\}$, a mask with $2n^2$ points in which every line has degree $2$.

\begin{proposition}\label{prop:honeycomb}
For every $n\ge3$, $D_n$ is a $Q_7$-free core, and $n^2+1\le\rk(D_n)\le2n^2$. In particular $10\le\rk(D_3)\le18$.
\end{proposition}
\begin{proof}
All lines have degree two, so there are no private lines and $D_n$ is a core. Let $C=\{i,i'\}\times\{j,j'\}\times\{k,k'\}$ be a cube, and put $s_0=i+j+k$, $a=i'-i$, $b=j'-j$, $c=k'-k$, all nonzero. The eight points of $C$ fall into four pairs along the first axis, with coordinate sums $(t,t+a)$ for $t\in\{s_0,s_0+b,s_0+c,s_0+b+c\}$. A pair lies in $D_n$ only if $\{t,t+a\}=\{0,1\}$, which, since $1\neq-1$ in $\Z/n$ for $n\ge3$, determines $t$ uniquely from $a$. At most two of the four values $s_0,s_0+b,s_0+c,s_0+b+c$ coincide, because $b,c\neq0$. So at most two pairs lie entirely in $D_n$, and $|C\cap D_n|\le2\cdot2+2\cdot1=6$. The lower bound is \cref{lem:deg2}, with $n^2$ $x$-lines.
\end{proof}

\subsection{Large \texorpdfstring{$Q_7$}{Q7}-free sets}

Let $\mathrm{ex}(n_1,n_2,n_3)$ be the maximum size of a $Q_7$-free subset of $[n_1]\times[n_2]\times[n_3]$. This is an extremal problem of Zarankiewicz type for $3$-partite $3$-graphs, in the spirit of \cite{KST1954,Erdos1964}, with forbidden configuration seven vertices of a $K^{(3)}(2,2,2)$. Double counting gives $\mathrm{ex}(n_1,n_2,n_3)\le\lfloor\tfrac34n_1n_2n_3\rfloor$. Indeed, each cell lies in $(n_1-1)(n_2-1)(n_3-1)$ cubes, there are $\prod_a\binom{n_a}{2}$ cubes, and each cube contains at most $6$ points of a $Q_7$-free set. The exact values in \cref{tab:q7free} were computed by branch and bound (\cref{app:q7free}). The bound is attained for $[2]^3$, $[2]^2\times[3]$, $[2]^2\times[4]$ and $[2]\times[3]^2$, but not for $[2]\times[3]\times[4]$ (bound $18$), $[2]\times[4]^2$ (bound $24$) or $[3]^3$ (bound $20$).

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccccccc@{}}
\toprule
box & $[2]^3$ & $[2]^2\times[3]$ & $[2]^2\times[4]$ & $[2]\times[3]^2$ & $[2]\times[3]\times[4]$ & $[2]\times[4]^2$ & $[3]^3$\\
\midrule
$\mathrm{ex}$ & $6$ & $9$ & $12$ & $13$ & $17$ & $22$ & $19$\\
\bottomrule
\end{tabular}
\caption{Maximum sizes of $Q_7$-free sets in small boxes.}\label{tab:q7free}
\end{table}

For $[2]\times[2]\times[n]$ with $n\ge2$ the maximum is $3n$, attained by the all-deficient layer masks. If one layer is full, every other layer has at most $2$ points (a full layer together with a layer of $\ge3$ points contains a $Q_7$ pattern), so the total is at most $2n+2\le3n$; otherwise every layer has at most $3$ points. In $[3]^3$ the honeycomb $D_3$ has $18$ points, but the maximum is $19$. The $Q_7$-free masks of \cref{thm:BB12,thm:bundles,thm:prism} show that the extremal problem does not control savings. Large $Q_7$-free sets can be peelable, and small ones can have positive saving.

\section{All-deficient layered masks}\label{sec:A4}

Let $A_4\subseteq[2]\times[2]\times[4]$ be the all-deficient layer mask with one layer of each type. Layer $k=1,2,3,4$ (also called $A,B,C,D$) contains three of the four cells $(i,j)\in[2]^2$ and misses $(1,1)$, $(1,2)$, $(2,1)$, $(2,2)$ respectively. Then $|A_4|=12$, and $A_4$ is $Q_7$-free by the remark after \cref{thm:layers}.

\begin{theorem}\label{thm:A4}
$\rk(A_4)=12$ over every field and over every nonzero commutative ring.
\end{theorem}

\subsection{Reduction}

Each layer $t$ has exactly two private lines, one $y$-line and one $z$-line, at two different points. For example, in layer $A$ the line $y_{1A}$ contains only $(2,1,A)$ and the line $z_{A1}$ contains only $(1,2,A)$. The third point of layer $t$, opposite the missing cell, has no private line. Denote its variables by $X_t$, $y_t$, $z_t$. Then $X_A=x_{22}$, $X_B=x_{21}$, $X_C=x_{12}$, $X_D=x_{11}$.

Let $\sigma=(12)(34)$ and $\rho=(13)(24)$, acting on $\{1,2,3,4\}=\{A,B,C,D\}$. The private $y$-point of layer $t$ has the legs $X_{\sigma t}$ and $z_t$, and the private $z$-point has the legs $X_{\rho t}$ and $y_t$. (In layer $A$, the point $(2,1,A)$ has $x_{21}=X_B$ and $z_{A2}=z_A$, and the point $(1,2,A)$ has $x_{12}=X_C$ and $y_{2A}=y_A$.) By \cref{cor:corefreeing},
\[ \rk(A_4)=8+\min_{u,w}\rk(T'),\qquad T'=\sum_{t}X_t\otimes M_t,\qquad M_t=E_{tt}+u_te_{\sigma t}^{\mathsf T}+e_{\rho t}w_t^{\mathsf T}, \]
where the $M_t$ are $4\times4$ matrices with rows indexed by $y_1,\dots,y_4$ and columns by $z_1,\dots,z_4$, and $u_t,w_t\in\F^4$ are arbitrary. Since $\rk(T')\le4$ for $u=w=0$, \cref{thm:A4} is equivalent to $\rk(T')\ge4$ for all $u,w$.

\paragraph{Notation.} Put $\alpha_t=(w_t)_t$ and $\beta_t=(u_t)_t$. Column $t$ of $M_t$ is $c_t=e_t+\alpha_te_{\rho t}$, and row $t$ of $M_t$ is $r_t=e_t+\beta_te_{\sigma t}$. Let $C$ be the span of all columns of all $M_t$ and $\mathit{Rw}$ the span of all rows. The entry $(\rho t,\sigma t)$ appears in both $u_t$ and $w_t$; in each step below we say on which side it is put.

\paragraph{Symmetry.} Relabelling all three index sets by $\pi\in\{\sigma,\rho,\sigma\rho\}$ preserves the family of tensors $T'$, because $\pi$ commutes with $\sigma$ and $\rho$. The permutation $\sigma$ swaps the column blocks $\{1,3\}\leftrightarrow\{2,4\}$ and fixes the row blocks $\{1,2\},\{3,4\}$. The permutation $\rho$ swaps the row blocks and fixes the column blocks.

\begin{lemma}\label{lem:N}
If every $M_t$ is supported on the columns $\{t,\sigma t\}$, then $\rk(T')\ge4$. If every $M_t$ is supported on the rows $\{t,\rho t\}$, then $\rk(T')\ge4$.
\end{lemma}
\begin{proof}
Put the $(\rho t,\sigma t)$ entry into $u_t$, so that $M_t=c_te_t^{\mathsf T}+u_te_{\sigma t}^{\mathsf T}$. The $Z$-slices $S_k=\sum_tX_t\otimes(\text{column }k\text{ of }M_t)$ are
\[S_1=X_1\otimes c_1+X_2\otimes u_2,\quad S_2=X_1\otimes u_1+X_2\otimes c_2,\quad S_3=X_3\otimes c_3+X_4\otimes u_4,\quad S_4=X_3\otimes u_3+X_4\otimes c_4.\]
So $U_Z=\Span\{S_k\}=\Span\{S_1,S_2\}\oplus\Span\{S_3,S_4\}$, with dimensions $d_a,d_b\ge1$. Suppose $\rk(T')\le3$, so $d_a+d_b\le3$.

If $(d_a,d_b)=(1,2)$, then $S_1=\lambda S_2$ with $\lambda\ne0$ (since $c_1\ne0$). Comparing $X_2$-parts gives $u_2=\lambda c_2$, so $S_1=X_1\otimes c_1+\lambda X_2\otimes c_2$ has rank $2$, because $c_1\in\langle e_1,e_3\rangle$ and $c_2\in\langle e_2,e_4\rangle$ are independent. Since $\dim U_Z=3\ge\rk(T')$, $U_Z$ is spanned by rank-one tensors (\ref{R:conc}). Every element of $U_Z$ has the form $aS_1+B$ with $B\in\langle X_3,X_4\rangle\otimes Y$, and its $\langle X_1,X_2\rangle$-part $aS_1$ has rank $2$ unless $a=0$. So all rank-one elements lie in $\Span\{S_3,S_4\}$, which has dimension $2<3$, a contradiction. The case $(2,1)$ is symmetric, using that $c_3,c_4$ are independent. If $(d_a,d_b)=(1,1)$, then $T'=\tilde z_a\otimes S_1+\tilde z_b\otimes S_3$ with $S_1=X_1\otimes c_1+\lambda X_2\otimes c_2$ and $S_3=X_3\otimes c_3+\lambda'X_4\otimes c_4$. The $X$-slices $\tilde z_a\otimes c_1$, $\tilde z_a\otimes c_2$, $\tilde z_b\otimes c_3$, $\tilde z_b\otimes c_4$ are independent, so the $X$-flattening has rank $4$, a contradiction.

For the row statement, put the $(\rho t,\sigma t)$ entry into $w_t$, so that $M_t=e_tr_t^{\mathsf T}+e_{\rho t}w_t^{\mathsf T}$. The same argument applies to the $Y$-slices, with the blocks $\{X_1,X_3\}$ and $\{X_2,X_4\}$ and the independent pairs $(r_1,r_3)$ and $(r_2,r_4)$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:A4}}{Theorem}}

Suppose $\rk(T')\le3$. Then $\dim C\le3$ and $\dim\mathit{Rw}\le3$.

\emph{Step 1 (block count).} Let $D_{13}=C\cap\langle e_1,e_3\rangle$ and $D_{24}=C\cap\langle e_2,e_4\rangle$. Since $\dim C\ge\dim D_{13}+\dim D_{24}$, one of them has dimension at most one. Now $c_1=e_1+\alpha_1e_3$ and $c_3=e_3+\alpha_3e_1$ both lie in $D_{13}$. So $\dim D_{13}=1$ holds if and only if $\alpha_1\alpha_3=1$, in which case $D_{13}=\Span\{c_1\}$ and $e_1,e_3\notin C$. Call this case $(A_{13})$, and define $(A_{24})$ similarly. Likewise, for the rows we have the cases $(B_{12})$, where $\beta_1\beta_2=1$ and $e_1,e_2\notin\mathit{Rw}$, and $(B_{34})$. By the Klein symmetry we may assume $(A_{13})$ and $(B_{12})$.

\emph{Step 2 (unit vectors).} A nonzero entry of $M_t$ in a column $j\notin\{t,\sigma t\}$ lies in row $\rho t$, so it puts $e_{\rho t}$ into $C$. Dually, a nonzero entry of $M_t$ in a row $r\notin\{t,\rho t\}$ lies in column $\sigma t$, so it puts $e_{\sigma t}$ into $\mathit{Rw}$. By \cref{lem:N}, some $e_{\rho t}$ lies in $C$. Since $e_1,e_3\notin C$, it is $e_2$ or $e_4$. Then $D_{24}\supseteq\Span\{c_2,c_4,e_2\text{ or }e_4\}=\langle e_2,e_4\rangle$, so
\[C=\Span\{v\}\oplus\langle e_2,e_4\rangle=\{y:y_3=\alpha_1y_1\},\qquad v:=e_1+\alpha_1e_3.\]
In the same way the row part of \cref{lem:N} gives $\mathit{Rw}=\Span\{f\}\oplus\langle e_3,e_4\rangle=\{z:z_2=\beta_1z_1\}$ with $f:=e_1+\beta_1e_2$. This also covers the degenerate case in which, say, $\alpha_2\alpha_4=1$ as well: Step~2 still makes $D_{24}$ two-dimensional.

\emph{Step 3 (shapes).} By $(A_{13})$, columns $j\notin\{t,\sigma t\}$ of $M_t$ vanish for $t\in\{1,3\}$; putting the corner entries into $u$, this gives $w_1=\alpha_1e_1$ and $w_3=\alpha_3e_3$. By $(B_{12})$, rows $r\notin\{t,\rho t\}$ of $M_t$ vanish for $t\in\{1,2\}$, so $u_1\in\langle e_1,e_3\rangle$ and $u_2\in\langle e_2,e_4\rangle$. Now we impose that all columns lie in $C$ and all rows lie in $\mathit{Rw}$, and write the matrices in the bases $(v,e_2,e_4)$ of $C$ and $(f,e_3,e_4)$ of $\mathit{Rw}$.
\begin{itemize}
\item $M_1=v\,f^{\mathsf T}$. Indeed, $u_1=\beta_1e_1+\mu e_3\in C$ forces $\mu=\alpha_1\beta_1$, and then $M_1=E_{11}+\beta_1E_{12}+\alpha_1E_{31}+\alpha_1\beta_1E_{32}=(e_1+\alpha_1e_3)(e_1+\beta_1e_2)^{\mathsf T}$.
\item $M_2=\beta_2\,e_2f^{\mathsf T}+e_4(\nu f+p_3e_3+p_4e_4)^{\mathsf T}$. Here $u_2=\beta_2e_2+\nu e_4$. Row $2$ equals $e_2+\beta_2e_1=\beta_2f$ because $\beta_1\beta_2=1$, and row $4$ lies in $\mathit{Rw}$, which forces $(w_2)_2=\beta_1\nu$.
\item $M_3=\alpha_3\,v\,e_3^{\mathsf T}+(av+be_2+ce_4)e_4^{\mathsf T}$, because $c_3=e_3+\alpha_3e_1=\alpha_3v$ (as $\alpha_1\alpha_3=1$) and $u_3\in C$.
\item $M_4=e_4e_4^{\mathsf T}+u_4e_3^{\mathsf T}+e_2(qf+\alpha_4e_4)^{\mathsf T}$ with $u_4\in C$. Row $2$ lies in $\mathit{Rw}$. The coefficient of $e_4\otimes e_4$ in these bases is exactly $1$: the term $u_4e_3^{\mathsf T}$ lies in column $e_3$, and the last term lies in row $e_2$.
\end{itemize}

\emph{Step 4 (contradiction).} The matrices $M_1,M_2,M_3$ are linearly independent, since they have the nonzero coordinates $(v,f)=1$, $(e_2,f)=\beta_2$ and $(v,e_3)=\alpha_3$, respectively, and each of these coordinates vanishes for the other two. So $U:=\Span\{M_t\}$ has dimension $3$, and $\rk(T')\le3$ forces $U$ to have a basis of rank-one matrices (\ref{R:conc}). A general element $\lambda M_1+\mu M_2+\kappa M_3$ of $U$ has, in the bases above, the rows
\[ (\lambda,\ \alpha_3\kappa,\ a\kappa),\qquad(\beta_2\mu,\ 0,\ b\kappa),\qquad(\nu\mu,\ p_3\mu,\ p_4\mu+c\kappa). \]
The $(v,e_2)\times(f,e_3)$ minor equals $-\alpha_3\beta_2\kappa\mu$, so a rank-one element has $\kappa\mu=0$. If $\kappa=0\ne\mu$, the minors $(e_2,e_4)\times(f,e_3)$ and $(e_2,e_4)\times(f,e_4)$ equal $\beta_2p_3\mu^2$ and $\beta_2p_4\mu^2$, so $p_3=p_4=0$. If $\mu=0\ne\kappa$, the minors $(v,e_2)\times(e_3,e_4)$ and $(v,e_4)\times(e_3,e_4)$ equal $\alpha_3b\kappa^2$ and $\alpha_3c\kappa^2$, so $b=c=0$. A rank-one basis of $U$ must contain an element with $\mu\neq0$ and one with $\kappa\ne0$, so $p_4=c=0$. But then every element of $U$ has $(e_4,e_4)$-coordinate $p_4\mu+c\kappa=0$, while $M_4\in U$ has $(e_4,e_4)$-coordinate $1$. This contradiction proves $\rk(T')\ge4$, hence $\rk(A_4)=12$. The ring statement follows from \cref{lem:residue}. \qed

\begin{proposition}\label{prop:A4F2}
Over $\F_2$, an exhaustive search over all $2^{28}$ values of the free parameters $(u_t,w_t)$, with the corner entry put into $u_t$, finds no instance with $\rk(T')\le3$. This gives an independent computer proof of $\rk_{\F_2}(A_4)=12$.
\end{proposition}
\begin{proof}
See \cref{app:A4}. For each parameter value the program computes the span $U$ of the four slices. If $\dim U=4$, then $\rk\ge4$. Otherwise it tests whether some subspace of dimension at most $3$ containing $U$ is spanned by rank-one matrices. Of the $2^{28}$ instances, $298{,}912$ have $\dim U\le3$, and none of them has rank $\le3$.
\end{proof}

For an all-deficient mask with $n>4$ layers, the same reduction gives $\rk(S)=2n+\min\rk(T'_n)$ with $T'_n\in\F^4\otimes\F^n\otimes\F^n$. Layers of equal type are then coupled by free matrices, and the case analysis of Step~1 no longer closes. Whether all-deficient layer masks always have saving $0$ is open (\cref{prob:alldeficient}).

\section{Small boxes and the smallest \texorpdfstring{$Q_7$}{Q7}-free cores}\label{sec:small}

By \cref{thm:core}, the saving of a mask is the saving of its core. So a classification of the cores inside a box gives a classification of the savings of all masks in that box. In this section we carry this out for the boxes $[2]\times[2]\times[n]$, and determine the smallest $Q_7$-free cores in $[3]^3$.

\subsection{The boxes \texorpdfstring{$[2]\times[2]\times[n]$}{2x2xn}}

A mask $S\subseteq[2]\times[2]\times[n]$ is a union of layers $S^{(k)}\subseteq[2]^2$. A three-point layer misses one cell, and we call the missing cell its \emph{type}. The mask is $Q_7$-free if and only if any two layers together contain at most $6$ points.

\begin{proposition}\label{prop:22ncores}
A mask $S\subseteq[2]\times[2]\times[n]$ is a $Q_7$-free nonempty core if and only if every nonempty layer has exactly three points and all four types occur.
\end{proposition}
\begin{proof}
We use \cref{lem:corestructure}. In layer $k$, the line $y_{jk}$ contains the points $(i,j,k)$, $i\in[2]$, of column $j$ of the layer, and $z_{ki}$ contains the points of row $i$. The line $x_{ij}$ runs through all layers.

Let $S$ be a nonempty core. A layer with one point gives that point two private lines, $y$ and $z$. A layer with two points in a common row gives each of them a private $y$-line, and then their common $z$-line contains no point without private lines. A layer with two points in a common column is symmetric. A layer with two diagonal points gives each of them two private lines. So every nonempty layer has $3$ or $4$ points. If some layer is full, then $Q_7$-freeness forces all other layers to be empty. In that case every $x$-line is private and every $y$-line is a line of degree $2$ whose points both have private lines, which is impossible. Hence all nonempty layers have exactly three points.

In a layer of type $\tau$, the row and the column of $\tau$ each contain one point, and these points have private $z$- and $y$-lines respectively. The \emph{opposite} cell $\bar\tau$ is the only point of the layer whose $y$- and $z$-lines both have degree $2$. Suppose type $\tau$ does not occur, and put $c=\bar\tau$. Every point $(c,k)\in S$ lies in a layer whose opposite cell is not $c$, so it has a private $y$- or $z$-line. If $\deg x_c\ge2$, then $x_c$ contains no point without private lines, which is impossible. If $\deg x_c=1$, its point has two private lines. If $\deg x_c=0$, then every layer has type $c$. In that case choose a type $\tau'\neq c$ with $c':=\bar\tau'\neq c$, and apply the same argument to $x_{c'}$, which has degree equal to the number of layers. This is again impossible.

Conversely, let every nonempty layer have three points and all four types occur. Then each $x_c$ has degree at least $3$, so the private lines are exactly one $y$-line and one $z$-line per layer, at different points. The line $x_c$ contains the opposite point of every layer of type $\bar c$, and the full row and the full column of a layer contain its opposite point. Opposite points have no private lines. So \cref{lem:corestructure} is satisfied, and by the characterisation of cores in \cref{app:cores}, $S$ is a core. It is $Q_7$-free because every layer has three points.
\end{proof}

\begin{corollary}\label{cor:223}
Let $A$ be a field or a nonzero commutative ring. For every mask $S\subseteq[2]\times[2]\times[3]$,
\[\rk_A(S)=\begin{cases}|S|-1&\text{if $S$ contains a $Q_7$ pattern},\\ |S|&\text{otherwise.}\end{cases}\]
\end{corollary}
\begin{proof}
By \cref{prop:22ncores}, a $Q_7$-free core in $[2]\times[2]\times[n]$ has at least four nonempty layers. So a $Q_7$-free $S$ in the box has empty core, and $\sav(S)=0$ by \cref{thm:core}. If $S$ contains a $Q_7$ pattern, then $\sav(S)\ge1$ by \cref{prop:lowerlocality}, and $\sav(S)\le\sav(\mm{2,2,3})=12-11=1$ by monotonicity (\cref{lem:saving}). Here $\rk_A(\mm{2,2,3})\ge11$ holds over every field by Alekseyev's theorem \cite{Alekseyev1985} and over rings by \cref{lem:residue}. The upper bound $11$ is Strassen's algorithm plus four products.
\end{proof}

\begin{corollary}\label{cor:224}
Over every field and every nonzero commutative ring, every $Q_7$-free mask $S\subseteq[2]\times[2]\times[4]$ has $\rk(S)=|S|$. If $S\subseteq[2]\times[2]\times[4]$ contains a $Q_7$ pattern, then $1\le\sav(S)\le16-\rk(\mm{2,2,4})$. The upper bound equals $2$ over every field, because Alekseev's lower bound $\rk(\mm{2,2,n})\ge3n+2$ for $n\ge3$ \cite{Alekseev2015} gives $14$ for $n=4$.
\end{corollary}
\begin{proof}
By \cref{prop:22ncores}, the only $Q_7$-free nonempty cores in the box are the masks with four layers of pairwise different types, i.e.\ the copies of $A_4$. They have saving $0$ by \cref{thm:A4}.
\end{proof}

\Cref{prop:22ncores} shows that \cref{prob:alldeficient} is equivalent to the statement that \emph{every $Q_7$-free mask in $[2]\times[2]\times[n]$ has saving $0$}. It suffices to consider all-deficient masks in which all four types occur. We confirmed \cref{prop:22ncores} by enumerating all subsets of $[2]\times[2]\times[n]$ for $n\le7$. The numbers of $Q_7$-free cores with $m$ nonempty layers are $\binom nm\cdot\mathrm{surj}(m,4)$, where $\mathrm{surj}(m,4)=24,240,1560,8400$ for $m=4,5,6,7$ is the number of surjections onto the four types. For example, for $n=7$ we found $840$, $5040$, $10920$ and $8400$ cores with $12$, $15$, $18$ and $21$ points.

\subsection{The smallest \texorpdfstring{$Q_7$}{Q7}-free cores in \texorpdfstring{$[3]^3$}{[3]3}}

Let
\[W_{10}=\{111,112,121,122,\ 211,213,223,\ 313,322,323\}\subseteq[3]\times[2]\times[3].\]
It consists of the face $\{1\}\times[2]\times[2]$ together with six further points. Each of its $18$ lines has degree $1$ or $2$. The private lines are $y_{12}$, $y_{21}$, $z_{12}$, $x_{22}$, $x_{31}$ and $z_{23}$, at the points $112$, $121$, $211$, $223$, $313$ and $322$ respectively. The remaining four points $111$, $122$, $213$ and $323$ have no private lines. A direct check shows that $W_{10}$ is a core and that no cube contains more than $5$ of its points.

\begin{theorem}\label{thm:W10}
\begin{enumerate}[label=(\alph*)]
\item Every $Q_7$-free nonempty core contained in $[3]^3$ has at least $10$ points.
\item Up to isomorphism, $W_{10}$ is the only $10$-point $Q_7$-free core contained in $[3]^3$.
\item $\rk(W_{10})=10$ over every field and every nonzero commutative ring.
\end{enumerate}
In particular, a nonempty core can have saving $0$.
\end{theorem}
\begin{proof}
(a) and (b) are computational: we tested all $2^{27}$ subsets of $[3]^3$ (\cref{app:small}). There are $324$ $Q_7$-free cores with $10$ points, and they form a single orbit under the symmetry group of order $1296$.

(c) Over rings, use \cref{lem:residue}, so let $\F$ be a field. Apply \cref{cor:corefreeing} to the six points with private lines. The non-freed lines are $x_{11},x_{12},x_{21},x_{32}$, $y_{11},y_{13},y_{22},y_{23}$ and $z_{11},z_{21},z_{32},z_{33}$. So $\rk(W_{10})=6+\min\rk(T')$, where
\begin{multline*}
T'=x_{11}y_{11}z_{11}+x_{12}y_{22}z_{21}+x_{21}y_{13}z_{32}+x_{32}y_{23}z_{33}\\
+x_{11}\,w_2\,z_{21}+x_{12}\,w_3\,z_{11}+x_{21}\,y_{11}\,w_5+w_7\,y_{23}\,z_{32}+w_8\,y_{13}\,z_{33}+x_{32}\,y_{22}\,w_9 .
\end{multline*}
Here $w_2,w_3$ are arbitrary in $\Span\{y_{11},y_{13},y_{22},y_{23}\}$, $w_5,w_9$ in $\Span\{z_{11},z_{21},z_{32},z_{33}\}$, and $w_7,w_8$ in $\Span\{x_{11},x_{12},x_{21},x_{32}\}$. We show that one of the three flattenings of $T'$ has rank $4$. Write $w_2=\sum a_yy$ and $w_3=\sum b_yy$.

\emph{$x$-flattening.} Let $\sum\lambda_xX_x=0$ be a relation among the $x$-slices. The entry $(y_{13},z_{32})$ occurs only in the slice of $x_{21}$, and the entry $(y_{23},z_{33})$ only in the slice of $x_{32}$. So $\lambda_{21}=\lambda_{32}=0$. The entries $(y_{11},z_{11})$ and $(y_{22},z_{21})$ give $\lambda_{11}+b_{y_{11}}\lambda_{12}=0$ and $a_{y_{22}}\lambda_{11}+\lambda_{12}=0$. The entries $(y,z_{21})$ with $y\neq y_{22}$ and $(y,z_{11})$ with $y\ne y_{11}$ give $\lambda_{11}a_y=0$ and $\lambda_{12}b_y=0$. Hence the $x$-flattening has rank at most $3$ only if
\[w_2=a\,y_{22},\qquad w_3=b\,y_{11},\qquad ab=1.\tag{$\ast$}\]

\emph{$y$-flattening under $(\ast)$.} Put $u=x_{11}+bx_{12}$, so that $x_{12}+ax_{11}=au$. The $y$-slices are
\begin{align*}
Y_{11}&=u\otimes z_{11}+x_{21}\otimes w_5, & Y_{13}&=x_{21}\otimes z_{32}+w_8\otimes z_{33},\\
Y_{22}&=a\,u\otimes z_{21}+x_{32}\otimes w_9, & Y_{23}&=x_{32}\otimes z_{33}+w_7\otimes z_{32}.
\end{align*}
In a relation $\sum\mu_yY_y=0$, the coefficient of $u\otimes z_{11}$ gives $\mu_{11}=0$, and then that of $u\otimes z_{21}$ gives $\mu_{22}=0$. The columns $z_{32}$ and $z_{33}$ give $\mu_{13}x_{21}+\mu_{23}w_7=0$ and $\mu_{13}w_8+\mu_{23}x_{32}=0$. So a relation exists only if $w_7=s\,x_{21}$ and $w_8=s^{-1}x_{32}$ for some $s\neq0$.

\emph{$z$-flattening under $(\ast)$.} The $z$-slices are $Z_{11}=(u+c_1x_{21})\otimes y_{11}+d_1\,x_{32}\otimes y_{22}$ and $Z_{21}=(au+d_2x_{32})\otimes y_{22}+c_2\,x_{21}\otimes y_{11}$, where $c_i,d_i$ are the coefficients of $w_5,w_9$. Further, $Z_{32}=x_{21}\otimes y_{13}+w_7\otimes y_{23}+(\dots)$ and $Z_{33}=x_{32}\otimes y_{23}+w_8\otimes y_{13}+(\dots)$, where $(\dots)$ lies in $\Span\{x_{21}\otimes y_{11},x_{32}\otimes y_{22}\}$. In a relation $\sum\nu_zZ_z=0$ the coefficients of $u\otimes y_{11}$ and $u\otimes y_{22}$ give $\nu_{11}=\nu_{21}=0$. The columns $y_{13}$ and $y_{23}$ give $\nu_{32}x_{21}+\nu_{33}w_8=0$ and $\nu_{32}w_7+\nu_{33}x_{32}=0$. So a relation exists only if $w_7=p\,x_{32}$ and $w_8=p^{-1}x_{21}$ for some $p\ne0$.

The conditions from the $y$- and $z$-flattenings are incompatible, since $w_7$ cannot be a nonzero multiple of both $x_{21}$ and $x_{32}$. Hence some flattening of $T'$ has rank $4$ for every choice of wildcards, so $\rk(T')\ge4$ and $\rk(W_{10})\ge10=|W_{10}|$.
\end{proof}

Over $\F_2$ we confirmed (c) independently by running over all $16^6$ wildcard choices. For each choice the program checks that the three flattenings of $T'$ never all have rank at most $3$. 
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
box & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19\\
\midrule
$[2]\times[3]\times[3]$ & 36 & 360 & 720 & 252 & & & & & & \\
$[2]\times[3]\times[4]$ & 144 & 1440 & 2952 & 2304 & 9360 & 18288 & 10320 & 1488 & & \\
$[3]\times[3]\times[3]$ & 324 & 3240 & 11016 & 32832 & 113184 & 220500 & 217458 & 111348 & 13359 & 378\\
\bottomrule
\end{tabular}
\caption{Numbers of $Q_7$-free nonempty cores contained in small boxes, by size (labelled subsets, not isomorphism classes). There are none with fewer than $10$ points. The $3240$ cores of size $11$ in $[3]^3$ form four isomorphism classes.}\label{tab:q7freecores}
\end{table}

\Cref{tab:q7freecores} shows how quickly $Q_7$-free cores proliferate. Since $W_{10}$ has saving $0$, while BB12 and $P_3$ have $12$ points and positive saving, the smallest $Q_7$-free core in $[3]^3$ with positive saving has $11$ or $12$ points. We have not determined the savings of the four $11$-point classes (\cref{prob:structure}). For reference, we list representatives in \cref{tab:cores11}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rlccc@{}}
\toprule
orbit size & points & box & lines & points with a private line\\
\midrule
648 & 111 112 121 122 211 213 222 223 312 313 323 & $[3]\times[2]\times[3]$ & 19 & 5\\
648 & 111 112 113 121 122 131 212 213 221 231 233 & $[2]\times[3]\times[3]$ & 19 & 7\\
648 & 111 112 121 122 211 212 231 232 321 322 331 & $[3]\times[3]\times[2]$ & 18 & 3\\
1296 & 111 112 113 121 122 133 213 221 222 231 233 & $[2]\times[3]\times[3]$ & 19 & 6\\
\bottomrule
\end{tabular}
\caption{Representatives of the four isomorphism classes of $11$-point $Q_7$-free cores in $[3]^3$. Each meets some cube in $6$ points.}\label{tab:cores11}
\end{table} At the other end, all $378$ maximum $Q_7$-free subsets of $[3]^3$ ($19$ points, \cref{tab:q7free}) are cores, and $13359$ of the $14331$ $Q_7$-free $18$-point subsets are cores.

\section{Incidence algebras}\label{sec:incidence}

Masks arise naturally as structure tensors of incidence algebras. In this section we apply the core calculus to them, and compare it with the Alder--Strassen bound.

\subsection{The masks \texorpdfstring{$S_P$}{SP}}

Let $(P,\le)$ be a finite poset with $|P|=n$, and let $\F$ be a field. The \emph{incidence algebra} $I(P)$ has basis $\{e_{ij}:i\le j\}$ and multiplication $e_{ij}e_{jk}=e_{ik}$, with $e_{ij}e_{kl}=0$ for $j\ne k$. For the chain $P=[n]$ it is the algebra of upper triangular $n\times n$ matrices, which we denote by $\mathcal T_n$. Put
\[S_P=\{(i,j,k)\in P^3:\ i\le j\le k\}.\]
The structure tensor of $I(P)$ is $\sum_{i\le j\le k}e_{ij}^*\otimes e_{jk}^*\otimes e_{ik}$. Renaming $e_{ij}^*\mapsto x_{ij}$, $e_{jk}^*\mapsto y_{jk}$, $e_{ik}\mapsto z_{ki}$ turns it into $T_{S_P}$. So $\rk(S_P)=R(I(P))$, the bilinear complexity of multiplication in $I(P)$ \cite{BCS1997}. The $x$-, $y$- and $z$-lines of $S_P$ are indexed by the comparable pairs. A comparable pair $(i,k)$ carries the $z$-line $z_{ki}$, whose points correspond to the elements of the interval $[i,k]$.

Let $c_2=c_2(P)$ be the number of strictly comparable pairs $i<j$, and $c_3=c_3(P)$ the number of strict $3$-chains $i<j<k$. Sorting the points of $S_P$ by their pattern of equalities gives
\begin{equation}\label{eq:SPcount}
|S_P|=\sum_{j\in P}|{\downarrow}j|\cdot|{\uparrow}j|=n+2c_2+c_3,
\end{equation}
where ${\downarrow}j=\{i:i\le j\}$ and ${\uparrow}j=\{k:k\ge j\}$.

\begin{lemma}[Alder--Strassen bound for incidence algebras]\label{lem:ASincidence}
Over every field, $R(I(P))\ge2\dim I(P)-n=n+2c_2$.
\end{lemma}
\begin{proof}
Alder and Strassen proved $R(A)\ge2\dim A-t(A)$ for every finite-dimensional associative algebra $A$, where $t(A)$ is the number of maximal two-sided ideals of $A$ \cite{AlderStrassen1981}. The span $J$ of the $e_{ij}$ with $i<j$ is a nilpotent two-sided ideal of $I(P)$, and $I(P)/J\cong\F^P$. Every maximal two-sided ideal $M$ contains $J$, because $I(P)/M$ is simple and therefore has zero radical. So $t(I(P))=t(\F^P)=n$, and $\dim I(P)=n+c_2$.
\end{proof}

Lower bounds of this kind and the structure of algebras attaining them are studied in \cite{AlderStrassen1981,Blaser2000}. By \eqref{eq:SPcount}, the trivial upper bound $|S_P|$ exceeds the Alder--Strassen bound by exactly $c_3(P)$.

\subsection{Height at most three}

The \emph{height} of $P$ is the maximum number of elements in a chain. For a poset of height at most $3$ call an element \emph{middle} if it is neither minimal nor maximal, and define the \emph{$3$-chain tensor}
\[T^{(3)}_P=\sum_{a<m<b}x_{am}\otimes y_{mb}\otimes z_{ba}.\]
It is the masked tensor of $S^{(3)}_P=\{(a,m,b):a<m<b\}$. In such a chain $a$ is minimal, $m$ is middle and $b$ is maximal. Let $D=\{(a,m):a<m,\ m\text{ middle}\}$ and $U=\{(m,b):m<b,\ m\text{ middle}\}$. Then $T^{(3)}_P$ is the bilinear map that multiplies a matrix supported on $D$ by a matrix supported on $U$ and returns all entries of the product. It is a matrix product with sparse inputs and full output.

\begin{theorem}\label{thm:incidence}
Let $P$ be a finite poset and $A$ a nonzero commutative ring.
\begin{enumerate}[label=(\alph*)]
\item If $P$ contains a chain $a<b<c<d$, then $S_P$ contains the full cube $\{a,b\}\times\{b,c\}\times\{c,d\}$, so $\sav(S_P)\ge1$.
\item If $P$ has height at most $3$, then
\[\rk_A(S_P)=n+2c_2+\rk_A\bigl(T^{(3)}_P\bigr).\]
\item If $P$ has height at most $2$, then $\rk_A(S_P)=|S_P|=n+2c_2$. In particular, $I(P)$ attains the Alder--Strassen bound over every field.
\item If $P$ has height at most $3$ and no interval $[a,b]$ contains two middle elements, then $\rk_A(S_P)=|S_P|=n+2c_2+c_3$.
\item For the complete three-level poset $K_{p,q,r}$, with $p$ minimal elements below $q$ middle elements below $r$ maximal elements,
\[\rk_A(S_{K_{p,q,r}})=(p+q+r)+2(pq+qr+rp)+\rk_A(\mm{p,q,r}).\]
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Each of the eight points $(i,j,k)$ with $i\in\{a,b\}$, $j\in\{b,c\}$ and $k\in\{c,d\}$ satisfies $i\le j\le k$. Apply \cref{prop:lowerlocality} with $\sav(\mm{2,2,2})=1$.

(b) We apply the Move rule (\cref{thm:move}) in two stages. Throughout, we use that private lines stay private when points are removed.

\emph{Stage 1.} For every maximal element $k$, the points on $y_{kk}$ are the $(i,k,k)$ with $i\le k$. The line $x_{ik}$ contains the points $(i,k,k')$ with $k'\ge k$, and only $k'=k$ occurs, so it is private. Hence $y_{kk}$ can be moved. Dually, for every minimal $i$, the points on $x_{ii}$ are the $(i,i,k)$ with $k\geq i$, and each has the private line $y_{ik}$. Hence $x_{ii}$ can be moved. After these moves the remaining points $(i,j,k)$ satisfy: not ($i=j$ with $i$ minimal), and not ($j=k$ with $k$ maximal). Using height at most $3$, they are of four kinds, all with a middle element $m$ in the middle position:
\[(m,m,m),\qquad(m,m,b)\ \ (m<b),\qquad(a,m,m)\ \ (a<m),\qquad(a,m,b)\ \ (a<m<b).\]
For instance, a remaining point $(i,i,k)$ with $i<k$ has $i$ not minimal and not maximal, so $i$ is middle and $k$ is maximal.

\emph{Stage 2.} For every middle $m$, move $x_{mm}$ and then $y_{mm}$. The points on $x_{mm}$ are $(m,m,m)$, whose line $z_{mm}$ is always private, and the points $(m,m,b)$ with $m<b$. The line $z_{bm}$ of $(m,m,b)$ contains the points $(m,j,b)$ with $m\le j\le b$. Here $j=b$ was removed in Stage 1 because $b$ is maximal, and $m<j<b$ is impossible because $m$ has an element below it and $P$ has height at most $3$. So $z_{bm}$ is private. Similarly, the remaining points on $y_{mm}$ are the $(a,m,m)$ with $a<m$. Their line $z_{ma}$ contains only $(a,m,m)$, because $(a,a,m)$ was removed in Stage 1 and nothing lies strictly between $a$ and $m$.

After Stage 2 exactly $S^{(3)}_P$ remains. All $n+2c_2$ removed points contributed $1$ each by the Move rule, which proves (b).

(c) If the height is at most $2$, then $S^{(3)}_P=\emptyset$. Combine with \cref{lem:ASincidence}.

(d) Every point $(a,m,b)$ of $S^{(3)}_P$ has the private line $z_{ba}$. So every line $x_{am}$ can be moved, $\rk(T^{(3)}_P)=c_3$, and \eqref{eq:SPcount} gives the claim.

(e) Here $n=p+q+r$, $c_2=pq+qr+rp$, and $S^{(3)}_P$ is the full box of the minimal, middle and maximal elements, so $T^{(3)}_P\cong\mm{p,q,r}$.
\end{proof}

Over a field, (b) and \cref{lem:ASincidence} say that, for posets of height at most $3$, the excess of $R(I(P))$ over the Alder--Strassen bound is exactly $\rk(T^{(3)}_P)$. In particular, by (e), the bilinear complexity of $p\times q$ by $q\times r$ matrix multiplication equals the excess of the incidence algebra of $K_{p,q,r}$ over its Alder--Strassen bound:
\[R(\mm{p,q,r})=R\bigl(I(K_{p,q,r})\bigr)-\bigl(2\dim I(K_{p,q,r})-(p+q+r)\bigr).\]
Determining the bilinear complexity of incidence algebras of height $3$ is therefore at least as hard as determining the rank of matrix multiplication. Every pair of bipartite supports $(D,U)$ in which each middle element has neighbours on both sides arises from some poset of height $3$: take the transitive closure of $D\cup U$. So the $3$-chain tensors are exactly the masked tensors of the \emph{product-shaped} masks $\{(a,m,b):(a,m)\in D,(m,b)\in U\}$. The pattern $Q_7$ is not product-shaped, because the presence of $(1,1,2)$ forces $(1,1)\in D\cap U$ and hence $(1,1,1)$.

\subsection{Chains and small posets}

\begin{corollary}\label{cor:triangular}
Over every field and every nonzero commutative ring: $\rk(\mathcal T_2)=4$, $\rk(\mathcal T_3)=10$ and $\rk(\mathcal T_4)=19$. Over every field, $25\le\rk(\mathcal T_5)\le33$, and in general $n^2\le\rk(\mathcal T_n)\le\binom{n+2}3-\nu(S_{[n]})$.
\end{corollary}
\begin{proof}
For $n\le3$ apply \cref{thm:incidence}(c) and (d): the chain $[3]$ has height $3$ and the single middle element $2$, so $\rk(\mathcal T_3)=|S_{[3]}|=10$. For $n=4$, move $y_{44}$, then $x_{11}$, then $x_{33}$, then $y_{22}$. The points on $y_{44}$ have private $x_{i4}$. The points on $x_{11}$ have private $y_{1k}$. The point $(3,3,3)$ has private $z_{33}$, and $(3,3,4)$ has private $z_{43}$ once $(3,4,4)$ is gone. The point $(1,2,2)$ has private $z_{21}$ once $(1,1,2)$ is gone, and $(2,2,2)$ has private $z_{22}$. These moves remove $4+4+2+2=12$ points and leave the full cube $\{1,2\}\times\{2,3\}\times\{3,4\}$ of rank $7$ (\cref{thm:222}). Hence $\rk(\mathcal T_4)=19$. Over rings, use \cref{lem:residue} for the lower bound. For $n=5$, the lower bound is \cref{lem:ASincidence}, and the upper bound is $|S_{[5]}|-\nu=35-2$ by \cref{prop:lowerlocality}. The general bounds follow in the same way.
\end{proof}

For longer chains the core can be described exactly.

\begin{proposition}\label{prop:chaincore}
For $n\ge4$,
\[\core(S_{[n]})=C_n:=\{(i,j,k):\ i\le j\le k,\ 2\le j\le n-1,\ i\le n-2,\ k\ge3\},\]
with $|C_n|=\binom{n+2}3-2n-4$. Hence $\rk(\mathcal T_n)=2n+4+\rk(T_{C_n})$ over every field and every nonzero commutative ring, and $\rk(T_{C_n})\ge n^2-2n-4$ over every field.
\end{proposition}
\begin{proof}
Move $y_{nn}$, $x_{11}$, $y_{22}$ and $x_{n-1,n-1}$, in this order. The points $(i,n,n)$ on $y_{nn}$ have private lines $x_{in}$, and the points $(1,1,k)$ on $x_{11}$ have private lines $y_{1k}$, as in the proof of \cref{thm:incidence}. After these two moves, $(1,2,2)$ has the private line $z_{21}$ and $(2,2,2)$ the private line $z_{22}$, so $y_{22}$ can be moved. Similarly, $(n-1,n-1,n-1)$ has the private line $z_{n-1,n-1}$, and $(n-1,n-1,n)$ has the private line $z_{n,n-1}$ because $(n-1,n,n)$ is gone. The four stars are pairwise disjoint and contain $n+n+2+2$ points. What remains is exactly $C_n$: the removed points are those with $j=1$, $j=n$, $k\le2$ or $i\ge n-1$.

To see that $C_n$ is a core, compute its line degrees. The line $x_{ij}$ has degree $n-\max(j,3)+1\ge2$ because $j\le n-1$. The line $y_{jk}$ has degree $\min(j,n-2)\ge2$. The line $z_{ki}$ has degree $\min(k,n-1)-\max(i,2)+1$, which equals $1$ exactly when $i=k\in[3,n-2]$. So the only private lines are the lines $z_{ii}$ of the diagonal points $(i,i,i)$, $3\le i\le n-2$, each of which has exactly one private line. Every line of degree at least $2$ contains at most one diagonal point, hence a point without private lines. By \cref{lem:corestructure} and the characterisation in \cref{app:cores}, $C_n$ is a core. The rank formula follows from the Move rule, and the lower bound from \cref{lem:ASincidence}.
\end{proof}

The core $C_n$ contains the box $\{1,2\}\times[2,n-1]\times\{n-1,n\}$, a copy of $\mm{2,n-2,2}$. So $\sav(\mathcal T_n)\ge4(n-2)-\rk(\mm{2,n-2,2})$. This lower bound equals $\lfloor(n-2)/2\rfloor$ whenever $\rk(\mm{2,2,n-2})=\lceil7(n-2)/2\rceil$ (\cref{thm:layers}).

The Alder--Strassen bound for $\mathcal T_n$ is $n^2$, while $\rk(\mathcal T_n)\le R(\mm{n,n,n})=O(n^{\omega})$. So for large $n$ the core of $S_{[n]}$ carries a saving of order $n^3$. \Cref{tab:incidence} lists the cores for small posets. They were computed with the programs of \cref{app:cores}. We also checked \cref{thm:incidence}(b) on $2450$ random posets of height at most $3$ with up to $9$ elements: the staged Move sequence is valid, it ends in $S^{(3)}_P$, and $\core(S_P)=\core(S^{(3)}_P)$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrrl@{}}
\toprule
poset $P$ & $n$ & $|S_P|$ & AS bound & $|\core(S_P)|$ & $\nu(S_P)$ & $\rk(S_P)$\\
\midrule
chain $[2]$ & 2 & 4 & 4 & 0 & 0 & $4$\\
chain $[3]$ & 3 & 10 & 9 & 0 & 0 & $10$\\
chain $[4]$ & 4 & 20 & 16 & 8 & 1 & $19$\\
chain $[5]$ & 5 & 35 & 25 & 21 & 2 & $[25,33]$\\
chain $[6]$ & 6 & 56 & 36 & 40 & 5 & $[36,51]$\\
Boolean lattice $B_2$ & 4 & 16 & 14 & 0 & 0 & $16$\\
``N'' ($a<c>b<d$) & 4 & 10 & 10 & 0 & 0 & $10$\\
$K_{2,2}$ & 4 & 12 & 12 & 0 & 0 & $12$\\
``Y'' ($a<b<c$, $a<d$) & 4 & 13 & 12 & 0 & 0 & $13$\\
$K_{2,2,2}$ & 6 & 38 & 30 & 8 & 1 & $37$\\
Boolean lattice $B_3$ & 8 & 64 & 46 & 36 & 4 & $[46,60]$\\
\bottomrule
\end{tabular}
\caption{Masks of incidence algebras. ``AS bound'' is $2\dim I(P)-|P|$. The core of $K_{2,2,2}$ is the full cube of its $3$-chains, as predicted by \cref{thm:incidence}(e).}\label{tab:incidence}
\end{table}

\begin{remark}
For $B_3$ the mask has $48$ distinct $Q_7$ patterns, and an exhaustive search gives $\nu(S_{B_3})=4$, so $46\le\rk(S_{B_3})\le60$. Each of the six maximal chains $\emptyset<\{a\}<\{a,b\}<\{a,b,c\}$ yields a full cube by \cref{thm:incidence}(a). These cubes share points: for instance, the two chains through $\{1\}$ give cubes that share the points $(\emptyset,\{1\},\{1,2,3\})$ and $(\{1\},\{1\},\{1,2,3\})$. Because of such overlaps the six cubes do not give six disjoint patterns, and the search shows that four is the maximum.
\end{remark}

\section{The cube exchange calculus and point attachment}\label{sec:exchange}

\subsection{Exchanges}

Fix a cube $C=\{a,a'\}\times\{b,b'\}\times\{c,c'\}$ and write its variables as $2\times2$ matrices $X,Y,Z$ as in \cref{sec:rigidity}, with $t_0=x_{ab}\otimes y_{bc}\otimes z_{ca}$. Let
\[\mathcal O_1=\bigl\{a\alpha^{\mathsf T}\otimes b\beta^{\mathsf T}\otimes c\gamma^{\mathsf T}:\ (\alpha\cdot b)(\beta\cdot c)(\gamma\cdot a)=1\bigr\}.\]
Here $a,\alpha,b,\beta,c,\gamma\in\F^2$ are written in the coordinates of the cube.

\begin{proposition}[Cube exchange]\label{prop:exchange}
For every $t\in\mathcal O_1$ and every mask $S\supseteq C$,
\[\rk(S)\le6+\rk(T_{S\setminus C}+t).\]
\end{proposition}
\begin{proof}
Rescaling $(a,\alpha)\mapsto(\lambda_1a,\alpha/\lambda_1)$, and likewise for the other two factors, leaves $t$ unchanged and multiplies the three pairings by $\lambda_2/\lambda_1$, $\lambda_3/\lambda_2$ and $\lambda_1/\lambda_3$. So we may assume that all three pairings equal $1$. Choose $Q$ with $Qe_1=b$ such that the first row of $Q^{-1}$ is $\alpha^{\mathsf T}$: take $Q^{-1}$ with rows $\alpha^{\mathsf T}$ and $\varrho^{\mathsf T}$, where $\varrho\perp b$, $\varrho\neq0$. This is invertible because $\alpha\cdot b=1$. Choose $R$ from $(c,\beta)$ and $P$ from $(a,\gamma)$ in the same way. Then $g=(P,Q,R)$ fixes $\tr(XYZ)=T_C$ and maps $t_0$ to $t$. Hence $T_C-t=g(T_C-t_0)=g(T_{Q_7})$ has rank $6$, and $T_S=T_{S\setminus C}+t+(T_C-t)$.
\end{proof}

The orbit $\mathcal O_1$ is the $\Gamma$-orbit of $t_0$. Over $\F_2$ it has $6^3=216$ elements: for each of the three pairings there are $3\cdot2=6$ pairs of nonzero vectors with pairing $1$. This number was used after \cref{prop:F2count}.

\begin{proposition}[Free positions of $Q_7$]\label{prop:freepos}
Let $Q=C\setminus\{(a,b,c)\}$, and let $E$ be the term $t_0$ with exactly one factor moved one step along the cube. That is, $E$ is obtained from $t_0$ by replacing $x_{ab}$ by $x_{a'b}$ or $x_{ab'}$, or $y_{bc}$ by $y_{b'c}$ or $y_{bc'}$, or $z_{ca}$ by $z_{c'a}$ or $z_{ca'}$. Then $\rk(T_Q+\lambda E)=6$ for every $\lambda\in\F$.
\end{proposition}
\begin{proof}
$T_Q+\lambda E=T_C-(t_0-\lambda E)$, and $t_0-\lambda E\in\mathcal O_1$. For instance, $x_{ab}\otimes(y_{bc}-\lambda y_{b'c})\otimes z_{ca}$ has $b=e_b-\lambda e_{b'}$, $\beta=e_c$, and all three pairings equal to $1$. So the rank is at most $6$, and it is at least $\rk(T_C)-1=6$ by \cref{thm:222}.
\end{proof}

So a single $Q_7$ already carries isolated off-block wildcards. The obstruction to using them in reductions is that they come with the loss of a diagonal unit, as we now explain.

\begin{proposition}[Trace-one law]\label{prop:traceone}
Let $t\in\mathcal O_1$ be supported on the five lines $x_{ab},x_{ab'},y_{bc},y_{b'c},z_{ca}$ of one slice block. Then $t=N\otimes z_{ca}$, where $N$ is the restriction of $t$ to the $2\times2$ block with rows $x_{ab},x_{ab'}$ and columns $y_{bc},y_{b'c}$, and $N$ is a rank-one matrix of trace $1$. The diagonal positions of the block are the points $(a,b,c)$ and $(a,b',c)$.
\end{proposition}
\begin{proof}
The support conditions force $a\propto e_a$, $\gamma\propto e_a$, $c\propto e_c$, $\beta\propto e_c$, and $\alpha,b\in\langle e_b,e_{b'}\rangle$. The block is then a nonzero multiple of $\alpha b^{\mathsf T}$, and the multiple is fixed by the pairing condition so that its trace equals $1$. The trace of $\alpha b^{\mathsf T}$ is $\alpha\cdot b$, and the remaining scalars are $(\beta\cdot c)(\gamma\cdot a)$.
\end{proof}

Thus a slice-local exchange replaces the identity block $I_2$ of the two diagonal points by a rank-one idempotent $N$, and the net change of the slice is $-(I_2-N)$, again a rank-one idempotent. In particular, an exchange creating the off-block entry at $(x_{ab},y_{b'c})$ inside the slice $z_{ca}$ necessarily removes one of the two diagonal points: it keeps one point and the off-block entry, and loses the other. On the lower-bound side, \cref{lem:reach} shows that freeing has the same property. A wildcard at an off-block position appears only in the fibre of a freed point, which has thereby been removed.

\subsection{Graph-blindness of cube-decorated slices}

The trace-one law prevents the following natural attempt to encode minrank problems into masks.

\begin{proposition}\label{prop:graphblind}
Let $G=([N],E)$ be a graph. Let $S_G$ consist of the diagonal points $p_u=(a,u,c)$ for $u\in[N]$, together with a cube $C_e=\{a,a'_e\}\times\{u,v\}\times\{c,c'_e\}$ with fresh coordinates $a'_e,c'_e$ for every edge $e=uv$. Then $|S_G|=N+6|E|$, and over every commutative ring
\[\rk(S_G)\le6|E|+\tau_0(G),\]
where $\tau_0(G)$ is the number of tree components of $G$, isolated vertices included. In particular, the rank of $S_G$ does not encode $\minrk(G)$.
\end{proposition}
\begin{proof}
Distinct cubes meet only in common diagonal points. Assign vertices to incident edges injectively, leaving out one vertex in each tree component. To do this, take a spanning unicyclic subgraph in each component with a cycle, orient its cycle cyclically and direct the tree edges towards the cycle; in a tree component, orient towards a root. Each vertex is thus assigned to an incident edge, no edge receives two vertices, and exactly one vertex per tree component remains unassigned. Let each cube keep the diagonal point assigned to its edge, if any, and drop the other. The cube then becomes a $Q_7$ pattern or a Bini mask, both of rank $6$. The unassigned roots remain as single points. These pieces partition $S_G$, which gives $\rk(S_G)\le6|E|+\tau_0(G)$.
\end{proof}

\subsection{Two cubes meeting in a point}

Let $A=\{1,2\}^3$ and $B=\{2,3\}^3$, which meet exactly in $p=(2,2,2)$. Two cubes meeting in exactly one point meet in a single value on each axis, so $S=A\cup B$ is unique up to isomorphism and $|S|=15$. Equivalently, $T_S=\tr(XYZ)$ with $X,Y,Z$ ranging over tridiagonal $3\times3$ matrices: a triple $(i,j,k)\in[3]^3$ avoids $\{1,3\}$ in each of the cyclic pairs $(i,j),(j,k),(k,i)$ if and only if it lies in $A\cup B$. Thus $\rk(S)$ is the bilinear complexity of the tridiagonal part of the product of two tridiagonal $3\times3$ matrices.

\begin{theorem}\label{thm:twocubes}
$12\le\rk(A\cup B)\le13$ over every field and every nonzero commutative ring.
\end{theorem}
\begin{proof}
\emph{Upper bound.} $T_S=T_A+T_{B\setminus p}$, with $\rk(A)=7$ and $\rk(B\setminus p)=6$.

\emph{Lower bound.} The points of $B\setminus p$ are $223,232,233,322,323,332,333$. The lines $x_{22},y_{22},z_{22}$ through $p$ are the only lines shared with $A$. We perform five substitutions (\cref{lem:subst}) and one restriction.
\begin{enumerate}[label=(\arabic*)]
\item Substitute $x_{33}$, whose slice $y_{32}z_{23}+y_{33}z_{33}$ is nonzero. Its points $332$ and $333$ become $\ell\otimes(y_{32}z_{23}+y_{33}z_{33})$, with $\ell=\ell_{\mathrm{rest}}+\alpha x_{23}$ in the span of the other six $x$-variables.
\item Substitute $x_{23}$, whose slice is $y_{32}z_{22}+y_{33}z_{32}+\alpha(y_{32}z_{23}+y_{33}z_{33})$; the coefficient of $y_{32}\otimes z_{22}$ is $1$.
\item Substitute $z_{33}$, whose slice $x_{32}\otimes y_{23}+\ell'\otimes y_{33}$ has $y_{23}$-component $x_{32}\neq0$. Here $\ell'$ is $\ell$ after step (2).
\item Substitute $z_{23}$, whose slice is $x_{32}\otimes(y_{22}+c'y_{23})+\ell'\otimes(y_{32}+c'y_{33})$, where $c'$ is the coefficient of $z_{23}$ in the substitute of $z_{33}$; its $y_{22}$-component is $x_{32}\ne0$.
\item Substitute $y_{23}$, whose slice is $x_{22}\otimes z_{32}+x_{32}\otimes\nu''$ for some $\nu''$; its $x_{22}$-component is $z_{32}\neq0$.
\item Restrict $x_{32}=y_{32}=y_{33}=z_{32}=0$.
\end{enumerate}
Each non-$A$ term contains one of the four restricted variables as a factor that was never substituted. The point $223$ contains $z_{32}$; $232$ (now with $\mu_x$ in place of $x_{23}$) contains $y_{32}$; $233$ contains $y_{33}$; $322$ and $323$ contain $x_{32}$; the two $\ell$-terms contain $y_{32}$ and $y_{33}$. The tensor $T_A$ contains no substituted or restricted variable. So the result is $T_A$, of rank $7$, and $\rk(S)\ge5+7=12$.
\end{proof}

The method gives only $11$ if one substitutes $x_{23},x_{32},x_{33}$ first: the branch $\lambda=0$ then leaves $T_A+x_{22}y_{23}z_{32}$, of rank $8$. The value $13$ is what \cref{conj:X} predicts. A decomposition of length $12$ would have to merge corrections at a virtual point, as in \cref{cor:C14}, but now with both cubes full.

\begin{lemma}[Point attachment]\label{lem:PA}
Let $S_0$ be a mask and $C$ a full cube with $C\cap S_0=\{p\}$, such that no line of $C$ other than the three lines through $p$ carries a point of $S_0$. Then
\[\rk(S_0)+5\le\rk(S_0\cup C)\le\rk(S_0)+6.\]
\end{lemma}
\begin{proof}
The upper bound holds because $C\setminus p$ is a $Q_7$ pattern. For the lower bound, repeat the proof of \cref{thm:twocubes} in local coordinates $C=\{2,3\}^3$, $p=222$, with $T_A$ replaced by $T_{S_0}$. The substituted variables $x_{33},x_{23},z_{33},z_{23},y_{23}$ and the restricted variables $x_{32},y_{32},y_{33},z_{32}$ belong to $C$ only. So $S_0$ contributes nothing to the slices of steps (1)--(5), and $T_{S_0}$ survives the restriction. The substitutes may involve variables of $S_0$, which is harmless.
\end{proof}

\begin{corollary}\label{cor:treecomplex}
Let $S$ be built from $m$ full cubes, each new cube meeting the union of the previous ones in exactly one point and sharing only the lines through that point. Then $m\le\sav(S)\le2m-1$.
\end{corollary}
\begin{proof}
Each attachment adds $7$ points and raises the rank by $5$ or $6$, while the first cube has saving $1$. The lower bound is \cref{prop:lowerlocality}, applied to the $m$ disjoint $Q_7$ patterns obtained by omitting each attachment point from the cube attached at it.
\end{proof}

\section{Packings, pseudoforests and conditional NP-hardness}\label{sec:packing}

\subsection{The packing formula}

A \emph{cube complex} is a finite family $\mathcal K$ of cubes. Its mask is $S=\bigcup\mathcal K$. The \emph{intersection multigraph} $H(\mathcal K)$ has one vertex per cube and one edge for every point lying in exactly two cubes, joining those two cubes. A \emph{pseudoforest} is a multigraph in which every connected component has at most as many edges as vertices.

\begin{proposition}[Packing formula]\label{prop:packing}
Let $\mathcal K$ be a cube complex with mask $S$ such that
\begin{enumerate}[label=(\roman*)]
\item every point lies in at most two cubes of $\mathcal K$, and
\item every cube $Q$ with $|Q\cap S|\ge7$ belongs to $\mathcal K$.
\end{enumerate}
Then $\nu(S)=\max\{|\mathcal K'|:\mathcal K'\subseteq\mathcal K,\ H(\mathcal K)[\mathcal K']\text{ is a pseudoforest}\}$.
\end{proposition}
\begin{proof}
By (ii), every $Q_7$ pattern in $S$ has the form $C\setminus\{\omega\}$ with $C\in\mathcal K$ and $\omega\in C$, and two patterns in the same cube overlap. So a packing consists of a subfamily $\mathcal K'$ and an omitted corner $\omega(C)$ for each $C\in\mathcal K'$. The patterns $C\setminus\omega(C)$ and $C'\setminus\omega(C')$ are disjoint if and only if every point of $C\cap C'$ is omitted by $C$ or by $C'$. By (i), the shared points of cubes in $\mathcal K'$ are exactly the edges of $H[\mathcal K']$. Each cube omits one point, so a packing is the same as an assignment of every edge of $H[\mathcal K']$ to one of its endpoints such that each vertex receives at most one edge, i.e.\ an orientation with all in-degrees at most $1$. Such an orientation exists if and only if every component has at most as many edges as vertices. (Take a spanning tree plus at most one extra edge per component, orient the extra edge along its cycle and all other edges away from the cycle; conversely, in-degree at most one bounds the number of edges by the number of vertices.)
\end{proof}

For example, cubes sharing a face give four parallel edges, so they are never chosen together; this matches $\sav(\mm{2,2,3})=1$. Cubes sharing a line give a double edge, and both can be chosen. This matches the exchange bound $\rk\le12$ for $14$ points, obtained by two exchanges with $N+N'=I_2$ (\cref{prop:traceone}).

\subsection{Pseudoforest deletion in bounded degree}

For a graph $H$ let $\pd(H)$ be the minimum number of vertices whose deletion leaves a pseudoforest, and $H^{(1)}$ the subdivision of $H$, obtained by inserting a new vertex on every edge. For a graph $G$ of maximum degree $3$, let $H(G)$ be obtained from $G$ by attaching to every vertex $u$ a triangle $\{p_u,q_u,r_u\}$ through the edge $up_u$. Then $H(G)$ is simple of maximum degree $4$, and $H(G)^{(1)}$ is bipartite of maximum degree $4$.

\begin{lemma}\label{lem:pd}
$\pd(H(G))=\pd(H(G)^{(1)})=\tau(G)$, the vertex cover number of $G$.
\end{lemma}
\begin{proof}
We argue for $H^{(1)}=H(G)^{(1)}$; for $H(G)$ drop the subdivision vertices. Let $\Gamma(u)$ consist of $u$, the subdivision vertex of $up_u$, and the $6$-cycle subdividing the triangle of $u$. For $uv\in E(G)$ let $s_{uv}$ be its subdivision vertex.

($\ge$) Let $D$ be a set with $H^{(1)}-D$ a pseudoforest. Put $C=\{u:D\cap\Gamma(u)\ne\emptyset\}$ and $F=\{uv:s_{uv}\in D\}$. If $uv\notin F$ and $u,v\notin C$, then $\Gamma(u)\cup\{s_{uv}\}\cup\Gamma(v)$ survives. It is connected and contains two cycles, so its component has more edges than vertices, a contradiction. Hence $C\cup F$ covers $E(G)$. Replacing each edge of $F$ by an endpoint gives a vertex cover of size at most $|C|+|F|\le|D|$.

($\le$) Delete a minimum vertex cover $C\subseteq V(G)$. For $v\in C$, the set $\Gamma(v)\setminus\{v\}$ is a cycle with a pendant vertex. For $u\notin C$, all $G$-neighbours of $u$ are deleted, so the component of $u$ is $\Gamma(u)$ together with pendant leaves $s_{uw}$, which is unicyclic. A vertex $s_{vw}$ with $v,w\in C$ is isolated.
\end{proof}

\begin{theorem}\label{thm:pfhard}
The maximum induced pseudoforest problem (equivalently, pseudoforest vertex deletion) is NP-hard on simple graphs of maximum degree $4$, and on simple bipartite graphs of maximum degree $4$.
\end{theorem}
\begin{proof}
Vertex cover is NP-complete on graphs of maximum degree $3$ \cite{GJS1976,GJ1977,AlimontiKann2000}; the general case is due to Karp \cite{Karp1972}. Apply \cref{lem:pd}.
\end{proof}

Pseudoforest deletion on general graphs is NP-hard by the Lewis--Yannakakis theorem on hereditary node-deletion properties \cite{LewisYannakakis1980,Yannakakis1978}, and it has been studied from the parameterised point of view \cite{PRS2018,BOO2018}. \Cref{thm:pfhard} is a routine bounded-degree refinement; we include it because the realisation lemma below needs bounded degree.

\subsection{Realising subdivisions by cube complexes}

\begin{construction}\label{con:K}
Let $H$ be a simple graph of maximum degree at most $8$. On each axis $t\in\{1,2,3\}$ use the symbols $(b,\beta)_t$ with $b\in V(H)$ and $\beta\in\{0,1\}$; the \emph{owner} of $(b,\beta)_t$ is $b$. At each vertex $b$ fix an injective map $e\mapsto c_b(e)\in\{0,1\}^3$ from the edges at $b$ to corners.
\begin{itemize}
\item \emph{Vertex cubes:} $C_b=\{(b,0)_1,(b,1)_1\}\times\{(b,0)_2,(b,1)_2\}\times\{(b,0)_3,(b,1)_3\}$, with corners $P_b(\gamma)=((b,\gamma_1)_1,(b,\gamma_2)_2,(b,\gamma_3)_3)$ for $\gamma\in\{0,1\}^3$.
\item \emph{Edge cubes:} for $e=b_1b_2$, with $\gamma^1=c_{b_1}(e)$ and $\gamma^2=c_{b_2}(e)$,
\[C_e=\{(b_1,\gamma^1_1)_1,(b_2,\gamma^2_1)_1\}\times\{(b_1,\gamma^1_2)_2,(b_2,\gamma^2_2)_2\}\times\{(b_1,\gamma^1_3)_3,(b_2,\gamma^2_3)_3\}.\]
Its corners $000$ and $111$ are $P_{b_1}(\gamma^1)$ and $P_{b_2}(\gamma^2)$. Its other six corners are \emph{mixed}: they use symbols of both owners.
\end{itemize}
Let $S(H)=\bigcup_bC_b\cup\bigcup_eC_e$. Then $|S(H)|=8|V(H)|+6|E(H)|$.
\end{construction}

\begin{lemma}[Realisation]\label{lem:realisation}
Let $\mathcal K=\{C_b\}\cup\{C_e\}$.
\begin{enumerate}[label=(\arabic*)]
\item $C_b\cap C_{b'}=\emptyset$ for $b\ne b'$; $C_b\cap C_e=\{P_b(c_b(e))\}$ if $b\in e$ and $\emptyset$ otherwise; $C_e\cap C_{e'}=\emptyset$ for $e\ne e'$. Hence every point lies in at most two cubes, pairwise intersections have at most one point, and $H(\mathcal K)=H^{(1)}$.
\item Every cube $Q$ with $|Q\cap S(H)|\ge7$ belongs to $\mathcal K$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Distinct vertex cubes use disjoint symbols. A mixed point of $C_e$ has owner set $e$, so it lies in no $C_b$, and in no $C_{e'}$ with $e'\ne e$ because $H$ is simple. The non-mixed points of $C_e$ and $C_{e'}$ at a common endpoint $b$ are $P_b(c_b(e))\ne P_b(c_b(e'))$, by injectivity of $c_b$.

(2) Let $Q=\{x_0,x_1\}\times\{y_0,y_1\}\times\{z_0,z_1\}$ with $|Q\cap S|\ge7$. Choose $P\in Q\cap S$ such that all six points of $Q$ adjacent to $P$, or at distance two from $P$, lie in $S$. (Take the antipode of the missing point, or any point if none is missing.) Relabel so that $P=(x_0,y_0,z_0)$.

\emph{Case 1: $P$ is a corner of $C_b$.} If $x_1,y_1,z_1$ are all owned by $b$, then $Q\subseteq C_b$, so $Q=C_b$. Otherwise, without loss of generality, $x_1$ is owned by $b_2\ne b$. The point $(x_1,y_0,z_0)\in S$ has owners $\{b,b_2\}$, so it is a mixed point of the unique edge cube $C_d$, $d=bb_2$. Hence $y_0,z_0$ are the $b$-symbols of $C_d$. The point $(x_1,y_0,z_1)\in S$ has owners containing $\{b,b_2\}$, so it lies in $C_d$, and $z_1$ is the $b_2$-symbol of $C_d$. Similarly $(x_1,y_1,z_0)$ gives that $y_1$ is the $b_2$-symbol, and $(x_0,y_1,z_1)$ gives that $x_0$ is the $b$-symbol of $C_d$. So $Q=C_d$.

\emph{Case 2: $P$ is a mixed point of $C_d$, $d=b_1b_2$.} Without loss of generality $x_0$ is owned by $b_2$, and $y_0,z_0$ by $b_1$. The points $(x_0,y_1,z_0)$ and $(x_0,y_0,z_1)$ involve both owners, so they lie in $C_d$, which forces $y_1,z_1$ to be the $b_2$-symbols of $C_d$. The point $(x_1,y_1,z_0)$ involves both owners, so it lies in $C_d$, and $x_1$ is the $b_1$-symbol. So $Q=C_d$.
\end{proof}

\begin{corollary}\label{cor:nuSH}
$S(H)$ satisfies the hypotheses of \cref{prop:packing}, and $\nu(S(H))$ equals the maximum size of an induced pseudoforest of $H^{(1)}$.
\end{corollary}

We verified \cref{lem:realisation} and \cref{cor:nuSH} mechanically on $33$ graphs, including random graphs with up to $12$ vertices and maximum degree $8$ (\cref{app:realisation}). For the smallest case $H=K_2$, $|S|=22$, $H^{(1)}$ is a path on three vertices, $\nu=3$, and the conjectured rank below is $19$.

\begin{example}[$H=K_2$]\label{ex:K2}
Let $V(H)=\{b_1,b_2\}$ and $E(H)=\{e\}$, with corner labels $c_{b_1}(e)=c_{b_2}(e)=000$. Then $S(K_2)=C_{b_1}\cup C_{b_2}\cup C_e$, where $C_e$ meets $C_{b_1}$ in $P_{b_1}(000)$ and $C_{b_2}$ in $P_{b_2}(000)$, and has six mixed points. So $|S(K_2)|=8+8+6=22$, and $H(\mathcal K)$ is the path $C_{b_1}-C_e-C_{b_2}$. Three disjoint $Q_7$ patterns are $C_{b_1}\setminus P_{b_1}(000)$, $C_{b_2}\setminus P_{b_2}(000)$ and $C_e$ minus one mixed point. Hence $\rk(S(K_2))\le19$, and \cref{conj:X} predicts equality. On the lower-bound side, $C_e$ meets $C_{b_1}$ only in a point and shares only the lines through it, so \cref{thm:twocubes} gives $\rk(C_{b_1}\cup C_e)\ge12$. The cube $C_{b_2}$ is then attached to $C_{b_1}\cup C_e$ through $P_{b_2}(000)$, and every line of $C_{b_2}$ that contains a mixed point of $C_e$ passes through $P_{b_2}(000)$. So \cref{lem:PA} applies and gives $\rk(S(K_2))\ge17$. Closing the gap $17\le\rk(S(K_2))\le19$ is a test case for \cref{conj:X} that lies just beyond \cref{thm:twocubes}.
\end{example}

\begin{remark}
A naive realisation would give each cube fresh symbols, glue cubes at even-weight corners and identify one symbol per axis along each edge. This does not work. The identification classes in each coordinate are trails in $H$, which can return to the same cube through the opposite pair of corners and collapse it. \Cref{con:K} avoids this by making every edge cube a cube of its own, attached at two antipodal corners.
\end{remark}

\subsection{The conditional reduction}

\begin{conjecture}[$X$]\label{conj:X}
Let $\mathcal K$ be a cube complex satisfying (i) and (ii) of \cref{prop:packing}, with pairwise intersections of at most one point, and with mask $S=\bigcup\mathcal K$. Then $\sav(S)=\nu(S)$.
\end{conjecture}

By \cref{prop:lowerlocality}, only the inequality $\sav\le\nu$, i.e.\ the lower bound $\rk(S)\ge|S|-\nu(S)$, is open. The smallest case is two full cubes sharing a point, for which \cref{thm:twocubes} gives $\rk\in\{12,13\}$ and \cref{conj:X} predicts $13$. \Cref{cor:C14} shows that the hypothesis that the cubes are \emph{full} is essential. Two $Q_7$ patterns sharing a point save more than their packing number, because their Bini corrections merge. We only need the following special case.

\begin{conjecture}[$X_{\mathrm{sub}}$]\label{conj:Xsub}
For every graph $G$ of maximum degree $3$, and for $S(G):=S(H(G))$ built with any injective corner labels, $\rk_\F(T_{S(G)})\ge|S(G)|-\nu(S(G))$.
\end{conjecture}

\begin{theorem}\label{thm:C6}
Assume \cref{conj:Xsub} over the field $\F$. Then $\MASKRANK_\F=\{(S,r):\rk_\F(T_S)\le r\}$ is NP-hard under polynomial-time many-one reductions. It is NP-complete if $\F$ is finite.
\end{theorem}
\begin{proof}
Let $G$ have $n$ vertices, $m$ edges and maximum degree $3$, and put $H=H(G)$. Then $|V(H)|=4n$ and $|E(H)|=m+4n$, so $N(G):=|V(H^{(1)})|=8n+m$ and $|S(G)|=8\cdot4n+6(m+4n)=56n+6m$. By \cref{cor:nuSH} and \cref{lem:pd}, $\nu(S(G))=N(G)-\pd(H^{(1)})=N(G)-\tau(G)$. By \cref{prop:lowerlocality} and \cref{conj:Xsub}, $\sav(S(G))=\nu(S(G))$, so
\[\rk(T_{S(G)})=|S(G)|-N(G)+\tau(G)=48n+5m+\tau(G).\]
Hence $\tau(G)\le k$ if and only if $(S(G),48n+5m+k)\in\MASKRANK_\F$, and the map is computable in polynomial time. \Cref{thm:pfhard} (vertex cover in maximum degree $3$) gives NP-hardness. Over a finite field, a decomposition is a polynomial-size certificate.
\end{proof}

\begin{remark}[What \cref{lem:PA} gives]
In $S(G)$ every edge cube is attached at two antipodal corners. The substitution method of \cref{lem:PA} then guarantees an increment of only $3$ per edge cube: its six new points are covered by the six lines private to the edge cube, in a $6$-cycle pattern with vertex cover number $3$. So \cref{lem:PA} does not by itself prove \cref{conj:Xsub}. A proof would require a lower-bound technique that controls merged corrections at virtual points, as in \cref{cor:C14}, across many glued cubes.
\end{remark}

\section{NP-hardness for tensors with linear support}\label{sec:linear}

\subsection{Minrank and the tensors \texorpdfstring{$T_G$}{TG}}

Let $G=([N],E)$ be a graph and $\F$ a field. A matrix $M\in\F^{N\times N}$ \emph{represents} $G$ if $M_{uu}\ne0$ for all $u$ and $M_{uv}=0$ whenever $u\ne v$ are non-adjacent. The \emph{minrank} $\minrk_\F(G)$ is the minimum rank of a representing matrix \cite{Haemers1979,Lovasz1979,BBJK2011,GRW2018,Haviv2019,ChawinHaviv2023}. It is a classical upper bound on the Shannon capacity \cite{Haemers1979}, and it is closely related to orthogonal representations \cite{LSS1989,Peeters1996}. Let $\vec E$ be the set of ordered pairs $(u,v)$ with $uv\in E$, and define
\[T_G=\sum_{u\in[N]}e_u\otimes f_u\otimes g_0+\sum_{(u,v)\in\vec E}e_u\otimes f_v\otimes g_{uv}\ \in\ \F^N\otimes\F^N\otimes\F^{1+|\vec E|}.\]

\begin{theorem}\label{thm:L}
\begin{enumerate}[label=(\alph*)]
\item $T_G$ is a $0/1$ tensor with linear support: every slice in every direction is a partial permutation matrix.
\item $\rk_\F(T_G)=|\vec E|+\minrk_\F(G)$.
\item For every field $\F$, deciding $\rk_\F(T)\le r$ for $0/1$ tensors $T$ with linear support is NP-hard. It is NP-complete if $\F$ is finite.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) The $e_u$-slice has the entries $(f_u,g_0)$ and $(f_v,g_{uv})$ for $(u,v)\in\vec E$, in distinct rows and columns. The $f$-slices are symmetric, and the $g$-slices are the identity matrix and single matrix units. Equivalently, the support is a partial Latin square with rows $u$, columns $v$, symbol $0$ on the diagonal and symbol $uv$ at the cell $(u,v)$.

(b) The slices $g_{uv}$ are the distinct matrix units $E_{uv}$, which are of rank one and independent. By \cref{lem:FR},
\[\rk(T_G)=|\vec E|+\min_\lambda\rk\Bigl(I+\sum_{(u,v)\in\vec E}\lambda_{uv}E_{uv}\Bigr).\]
The matrices $I+\sum\lambda_{uv}E_{uv}$ are exactly the representations of $G$ with unit diagonal. Every representation can be brought to unit diagonal by scaling its rows, which changes neither the rank nor the zero pattern. So the minimum equals $\minrk_\F(G)$.

(c) The map $G\mapsto(T_G,|\vec E|+3)$ is computable in polynomial time, and deciding $\minrk_\F(G)\le3$ is NP-hard for every field by \cref{thm:peeters} below. Over a finite field, a decomposition is a certificate.
\end{proof}

Read as a bilinear map, $T_G$ sends $(x,y)$ to $(x\cdot y,(x_uy_v)_{(u,v)\in\vec E})$: an inner product together with selected off-diagonal entries of the outer product. Equivalently, it is the masked tensor of $\mm{N,1,N}$ restricted to the cells $\{(u,u)\}\cup\vec E$, with all diagonal outputs $z_{uu}$ identified to a single output. So \emph{identifying output variables} of a masked product makes rank NP-hard. Masks keep all output variables distinct, and \cref{lem:maskchar} shows exactly what this costs: masks are the linear supports that satisfy the co-occurrence condition. The tensor $T_G$ violates it, since $g_0$ co-occurs with all the pairs $(e_u,f_u)$.

\begin{example}[Small graphs]\label{ex:TG}
Two elementary bounds hold over every field: $\alpha(G)\le\minrk(G)\le\bar\chi(G)$, where $\alpha$ is the independence number and $\bar\chi$ the clique cover number \cite{Haemers1979}. The lower bound holds because the principal submatrix on an independent set is diagonal with nonzero diagonal. The upper bound holds because $\sum_C\mathbf 1_C\mathbf 1_C^{\mathsf T}$, over the cliques $C$ of a partition into cliques, represents $G$. Whenever $\alpha(G)=\bar\chi(G)$, for example for complete graphs, empty graphs, and complements of bipartite graphs, \cref{thm:L} gives $\rk(T_G)=|\vec E|+\alpha(G)$. In particular $\rk(T_{K_N})=N(N-1)+1$.

The $5$-cycle has $\alpha=2<3=\bar\chi$, and $\minrk(C_5)=3$ over every field. Indeed, let $M$ represent $C_5$ (vertices $1,\dots,5$ in cyclic order) with $\rk M\le2$, scaled to unit diagonal. For each edge $\{i,i+1\}$ the principal $3\times3$ submatrix on $\{i,i+1,i+3\}$ has zeros in the four positions involving $i+3$, because $i+3$ is adjacent to neither $i$ nor $i+1$. Its determinant is $1-M_{i,i+1}M_{i+1,i}$, so $M_{i,i+1}M_{i+1,i}=1$. The principal submatrix on $\{1,2,3\}$ is then
\[\begin{pmatrix}1&a&0\\a^{-1}&1&b\\0&b^{-1}&1\end{pmatrix},\]
with determinant $1\cdot(1-1)-a\cdot a^{-1}=-1\ne0$, which contradicts $\rk M\le2$. Hence $\rk(T_{C_5})=10+3=13$ over every field. Here the support has $15$ points, and the best flattening bound is $11$, from the $g$-slices.
\end{example}

\subsection{Peeters' theorem}

Peeters proved that deciding whether a graph has an orthogonal representation of dimension $3$ over a field is NP-hard \cite[Thm.~3.1]{Peeters1996}. He uses the convention that a matrix \emph{fits} $G$ if its diagonal is nonzero and its entries vanish on \emph{edges}. In the convention above, this is a representation of the complement. Peeters left the key gadget property as an exercise. We give a complete proof.

\begin{definition}[Gadget]\label{def:gadget}
For a graph $G=(V,E)$ and vertices $i<j$ of $V$, let $H_{ij}$ consist of four new vertices $a,b,c,d$ and the nine edges
\[ ia,\ ib,\ ab,\ jc,\ jd,\ cd,\ id,\ ja,\ bc. \]
Thus $H_{ij}$ consists of two triangles $iab$ and $jcd$ joined by the edges $id$, $ja$ and $bc$. Let $f(G)=G\cup\bigcup_{i<j}H_{ij}$, a graph with $|V|+4\binom{|V|}2$ vertices.
\end{definition}

\begin{lemma}\label{lem:gadgetcol}
$f(G)$ is $3$-colourable if and only if $G$ is. More precisely, $H_{ij}$ has exactly two $3$-colourings up to renaming colours: $\{i,c\},\{a,d\},\{b,j\}$ and $\{i,j\},\{a,c\},\{b,d\}$.
\end{lemma}
\begin{proof}
Colour the triangle $iab$ with $1,2,3$. Then $d\sim i$ gives $d\in\{2,3\}$ and $c\sim b$ gives $c\in\{1,2\}$; moreover $j$ is adjacent to $a,c,d$. If $d=2$, then $c=1$ and $j=3$. If $d=3$, then $c=2$ and $j=1$. In the first colouring $j$ has $b$'s colour, so $j\neq i$; in the second, $j$ has $i$'s colour. So every colouring of $i$ and $j$ extends to $H_{ij}$, whether their colours are equal or different. Distinct gadgets meet only in vertices of $V$.
\end{proof}

\begin{lemma}[Gadget rigidity]\label{lem:rigidity}
Let $K$ be a field, and let $p_x,l_x\in K^3$, for $x\in V(H_{ij})$, satisfy $p_x\cdot l_x\ne0$ for all $x$ and $p_x\cdot l_y=0=p_y\cdot l_x$ for every edge $xy$ of $H_{ij}$. Then one of the following holds:
\begin{enumerate}[label=(\arabic*)]
\item $p_j\parallel p_i$, $p_c\parallel p_a$, $p_d\parallel p_b$, and the same with $l$ in place of $p$;
\item $p_j\parallel p_b$, $p_c\parallel p_i$, $p_d\parallel p_a$, and the same with $l$ in place of $p$.
\end{enumerate}
\end{lemma}
\begin{proof}
On the triangle $iab$ the matrix $(p_x\cdot l_y)$ is diagonal and nonsingular. So $p_i,p_a,p_b$ is a basis and $l_i,l_a,l_b$ is a basis. After a change of basis (applying $A$ to the $p$'s and $A^{-\mathsf T}$ to the $l$'s) we may take $p_i,p_a,p_b=e_1,e_2,e_3$; then $l_i\propto e_1$, $l_a\propto e_2$, $l_b\propto e_3$. The edges $id$, $bc$, $ja$ give $p_d,l_d\in\langle e_2,e_3\rangle$, $p_c,l_c\in\langle e_1,e_2\rangle$ and $p_j,l_j\in\langle e_1,e_3\rangle$. Write $p_j=(j_1,0,j_3)$, $l_j=(\eta_1,0,\eta_3)$, $p_c=(c_1,c_2,0)$, $l_c=(\gamma_1,\gamma_2,0)$, $p_d=(0,d_2,d_3)$, $l_d=(0,\delta_2,\delta_3)$. The edges $jc$, $jd$, $cd$ give
\[ j_1\gamma_1=c_1\eta_1=0,\qquad j_3\delta_3=d_3\eta_3=0,\qquad c_2\delta_2=d_2\gamma_2=0, \]
and the diagonal conditions are $j_1\eta_1+j_3\eta_3\ne0$, $c_1\gamma_1+c_2\gamma_2\ne0$, $d_2\delta_2+d_3\delta_3\ne0$.

Suppose $j_1\eta_1\ne0$. Then $\gamma_1=c_1=0$, so $c_2\gamma_2\ne0$. Hence $\delta_2=d_2=0$, so $d_3\delta_3\ne0$, and then $\eta_3=j_3=0$. This is case (1). Otherwise $j_3\eta_3\ne0$. Then $\delta_3=d_3=0$, so $d_2\delta_2\neq0$. Hence $\gamma_2=c_2=0$, so $c_1\gamma_1\ne0$, and then $\eta_1=j_1=0$. This is case (2).
\end{proof}

\begin{theorem}[Peeters]\label{thm:peeters}
For every field $K$ and every graph $G$:
\[\chi(G)\le3\iff\minrk_K\bigl(\overline{f(G)}\bigr)\le3\iff\minrk_K\bigl(\overline{f(G)}\bigr)=3.\]
Moreover, if $\chi(G)\le3$, there is a representing matrix of rank $3$ that is a $0/1$ matrix with unit diagonal. Consequently, deciding $\minrk_K\le3$ is NP-hard for every field.
\end{theorem}
\begin{proof}
A matrix representing $\overline{f(G)}$ has nonzero diagonal and vanishes on the edges of $f(G)$. Suppose such an $M$ has rank at most $3$, and write $M_{xy}=p_x\cdot l_y$ with $p_x,l_x\in K^3$. This is an orthogonal bi-representation of $f(G)$ in the sense of \cref{lem:rigidity}. Let $u<v$ be vertices of $G$. If $[p_u]\ne[p_v]$ in $\mathbb P^2$, then case (2) of \cref{lem:rigidity} holds for $H_{uv}$: $p_v\parallel p_b$ and $l_v\parallel l_b$, so $p_u\cdot l_v=0=p_v\cdot l_u$. Four vertices of $G$ with pairwise distinct classes $[p]$ would therefore span a $4\times4$ diagonal submatrix with nonzero diagonal, contradicting $\rk M\le3$. So there are at most three classes. If $[p_u]=[p_v]$, then case (1) holds, so $l_u\parallel l_v$ and $p_u\cdot l_v\neq0$. Hence $uv\notin E$, since $M$ vanishes on edges. So $u\mapsto[p_u]$ is a proper $3$-colouring of $G$.

Conversely, a $3$-colouring of $G$ extends to $f(G)$ by \cref{lem:gadgetcol}. The matrix $C_{xy}=[\text{colour}(x)=\text{colour}(y)]$ equals $\sum_{\text{colours }\kappa}\mathbf 1_\kappa\mathbf 1_\kappa^{\mathsf T}$. It is $0/1$ with unit diagonal, has rank at most $3$, and vanishes on the edges of $f(G)$. Finally, $f(G)$ contains triangles, so every representation has rank at least $3$. NP-hardness follows from the NP-completeness of $3$-colourability \cite{Karp1972,GJS1976}.
\end{proof}

\begin{corollary}\label{cor:P2}
For every nonzero commutative ring $A$, and in particular for $A=\Z$, deciding $\rk_A(T)\le r$ for $0/1$ tensors with linear support is NP-hard. More precisely, for every graph $H$, with $\Gamma=\overline{f(H)}$,
\[\chi(H)\le3\iff\rk_A(T_\Gamma)\le|\vec E(\Gamma)|+3.\]
\end{corollary}
\begin{proof}
If $\chi(H)\le3$, let $C=I+\sum\lambda_{uv}E_{uv}$ be the $0/1$ representation of rank $3$ from \cref{thm:peeters}. Then
\[T_\Gamma=C\otimes g_0+\sum_{(u,v)\in\vec E}E_{uv}\otimes(g_{uv}-\lambda_{uv}g_0)\]
is a decomposition over $\Z$ of length $3+|\vec E|$, since $C$ is a sum of three $0/1$ rank-one matrices. If $\chi(H)\ge4$, then $\minrk_k(\Gamma)\ge4$ over every residue field $k$ of $A$, so $\rk_A(T_\Gamma)\ge\rk_k(T_\Gamma)\ge|\vec E|+4$ by \cref{lem:residue} and \cref{thm:L}(b).
\end{proof}

\begin{remark}[Relation to known reductions]
H{\aa}stad's reduction \cite{Hastad1990} uses slices with entries $\pm1$ and supports that are not linear. Derksen's equivalence between tensor rank and matrix completion \cite{Derksen2016}, together with completion hardness \cite{BFS1999,Shitov2016}, is the mechanism behind \cref{thm:L}. The new point is that minrank completion patterns have \emph{unit} diagonals and isolated wildcards, so the resulting tensors have linear support. Integral hardness for general tensors is much stronger: integral tensor rank is undecidable \cite{Shitov2016,Ganz02756,Ganz03148}. \Cref{cor:P2} is the analogue for the restricted class of linear supports, where only NP-hardness is available.
\end{remark}

\subsection{Freeing over \texorpdfstring{$\Z$}{Z}}

The equality case of \cref{lem:FR} relies on field operations. Over a local ring $(A,\mathfrak m)$ the same proof works whenever the reductions of the freed slices modulo $\mathfrak m$ are linearly independent, for example for distinct matrix units. In that case some $|P|\times|P|$ minor of the matrix $(a_t(p))$ is nonzero modulo $\mathfrak m$, hence a unit, and the projection $L$ is defined over $A$. So the equality holds over every local ring, for example $\Z_{(p)}$ and $\Z_p$. Over $\Z$, the following statement is open (\cref{prob:JZ}): if $T=T_0+\sum_pe_p\otimes M_p$ with the $M_p$ integral matrix units, is $\rk_\Z(T)=|P|+\min_{\mu\in\Z}\rk_\Z(T_\mu)$? One can check that no counterexample can come from a congruence obstruction modulo a single prime, since the statement holds over every $\Z_{(p)}$. \Cref{cor:P2} makes this question unnecessary for the hardness of linear supports over $\Z$.

\section{The complexity landscape}\label{sec:landscape}

\subsection{Upper bounds and rings}

For a commutative ring $A$, let $\MASKRANK_A$ be the set of pairs $(S,r)$ with $\rk_A(T_S)\le r$, where $S$ is given as a list of points and $r$ in binary. Since $\rk(S)\le|S|$, only $r<|S|$ is interesting. The statement $\rk_A(T)\le r$ is a system of cubic equations in $3r\cdot\dim$ unknowns with integer coefficients. This gives the upper bounds in \cref{tab:landscape}. The lower bounds for general tensors are from \cite{Hastad1990,HillarLim2013,Shitov2016,SchaeferStefankovic2018}. The existential theory of the reals is in PSPACE \cite{Canny1988}, and Hilbert's Nullstellensatz over $\C$ is in the polynomial hierarchy under GRH \cite{Koiran1996}; for $\exists\RR$ see \cite{Schaefer2010}. For rings of integers of number fields, Hilbert's tenth problem is undecidable by Koymans and Pagano \cite{KoymansPagano2024}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}p{0.2\textwidth}p{0.42\textwidth}p{0.3\textwidth}@{}}
\toprule
ring $A$ & general tensors & masked tensors $T_S$\\
\midrule
finite field & NP-complete \cite{Hastad1990} & in NP; NP-hard under \cref{conj:Xsub}\\
$\Q$ & NP-hard; equivalent to polynomial systems over $\Q$ \cite{Shitov2016} & in $\Sigma_1$ (c.e.)\\
$\RR$ & $\exists\RR$-complete \cite{Shitov2016,SchaeferStefankovic2018} & in $\exists\RR\subseteq$ PSPACE\\
$\C$ & NP-hard \cite{HillarLim2013}; equivalent to $\mathrm{HN}_\C$ \cite{SchaeferStefankovic2018} & in PSPACE; in AM under GRH\\
$\Z$ & undecidable \cite{Shitov2016} & in $\Sigma_1$\\
\midrule
linear supports, any $A\ne0$ & --- & NP-hard (\cref{cor:P2})\\
\bottomrule
\end{tabular}
\caption{Complexity of deciding $\rk_A\le r$. The entries for masked tensors without citation are the trivial upper bounds.}\label{tab:landscape}
\end{table}

\begin{lemma}[Product rings]\label{lem:product}
Let $A=A_1\times\dots\times A_m$ be a product of rings, and let $T_t$ be tensors over $A_t$ of the same format. Then
\[\rk_{A}(T_1,\dots,T_m)=\max_t\rk_{A_t}(T_t).\] In particular, over a finite reduced ring, which is a product of finite fields, $\MASKRANK$ is in NP, and it is NP-hard as soon as it is NP-hard over one of the factors.
\end{lemma}
\begin{proof}
Each component of a rank-one tensor over the product has rank at most one. Conversely, pad the component decompositions with zero terms and combine them coordinatewise.
\end{proof}

\subsection{Constant budgets}

\begin{proposition}\label{prop:constbudget}
For every field $\F$ and every fixed $r$, the set $\{S:\rk_\F(S)\le r\}$ is a finite union of isomorphism classes of masks, each with at most $r^{3/2}$ points. Hence $\MASKRANK_\F$ restricted to budget $r$ is decidable in linear time by a finite table. The table is computable whenever the rank of an explicit tensor over $\F$ is computable, for example over finite fields, $\RR$ and $\C$.
\end{proposition}
\begin{proof}
By \cref{lem:flat}, $\rk(S)\le r$ implies $|S|\le r^{3/2}$. There are finitely many isomorphism classes of masks with a bounded number of points, and the isomorphism class of a mask can be computed in linear time once its size is bounded.
\end{proof}

Budgets of the form $|S|-c$, i.e.\ deciding whether $\sav(S)\ge c$ for a fixed constant $c$, behave differently. By \cref{thm:core} the saving depends only on the core, but cores can be arbitrarily large with small saving: the Bini bundle $S_m$ has $6m$ points and saving $m-1$. So no finite table suffices. We do not know whether deciding $\sav(S)\ge1$ is in P.

\subsection{A tally barrier}

\begin{proposition}\label{prop:tally}
Let $(T_n)_{n\ge1}$ be any sequence of tensors with $\rk(T_n)\le p(n)$ for a polynomial $p$; no computability is assumed. Let $L=\{(1^n,\mathrm{bin}(r)):\rk(T_n)\le r\}$. If $L$ is NP-hard under polynomial-time many-one reductions, then $\Ptime=\NP$ \cite{Mahaney1982}. The same holds for bounded truth-table reductions \cite{OgiwaraWatanabe1991}. If $L$ is NP-hard under Turing reductions, then $\NP\subseteq\Ptime/\mathrm{poly}$, and the polynomial hierarchy collapses \cite{KarpLipton1980}.
\end{proposition}
\begin{proof}
Let $L'=\{(1^n,\mathrm{bin}(r))\in L:r<p(n)\}$, with numerals written without leading zeros. Then $L'$ has at most $k\,p(k)$ strings of length $k$, so it is sparse. Moreover, $L\le^p_mL'$: an instance with $r\ge p(n)$ is mapped to a fixed member of $L'$, and every other instance is mapped to itself. Apply the cited theorems.
\end{proof}

So for each fixed family, such as $\mm{n,n,n}$, the prisms $P_m$, the honeycombs $D_n$ or the Bini bundles, ``$\rk\le r$'' is not NP-hard unless $\Ptime=\NP$, even when the exact ranks are unknown. In the language of Book \cite{Book1974}, the only meaningful hardness statements for such a family concern its succinct version. Hardness of \MASKRANK{} therefore requires masks that vary with the input, as in \cref{sec:packing}.

\subsection{Budget windows for general tensors}

For general $N\times N\times N$ tensors over $\F_q$ and a budget $r(N)$ computable in polynomial time, the problem is in P if $r$ is constant: reject if a flattening rank exceeds $r$, and otherwise search exhaustively over decompositions inside the flattening images. It is trivial if $r(N)\ge N^2$. For $r(N)=\lfloor\alpha N\rfloor$ with a fixed $0<\alpha<1$ it is NP-complete. Indeed, starting from a hard instance $(T,r_0)$ \cite{Hastad1990}, one can reach any prescribed ratio between budget and format by adding diagonal unit tensors, which raise the rank by exactly one each (\cref{lem:saving}(d)), and zero slices, which do not change the rank. Hardness is therefore not monotone in the budget. For masks, \cref{prop:constbudget} gives the same behaviour at constant budget, while the linear-budget window is open.

\section{Open problems}\label{sec:open}

\subsection{The reach of the lower-bound methods}

All the lower bounds in this paper come from three sources: flattenings (\cref{lem:flat}), the substitution method in the exact form of \cref{lem:subst,lem:FR}, and reduction to residue fields (\cref{lem:residue}). The substitution method goes back to Pan \cite{Pan1978}, and the early lower bounds for bilinear maps were obtained by such counting and substitution arguments \cite{BrockettDobkin1978,HopcroftKerr1971,JaJa1979}. In refined forms it underlies the best known lower bounds for matrix multiplication \cite{Bshouty1989,Blaser1999,Blaser2003,Landsberg2014,MassarentiRaviolo2013}. For masks it gives exact results whenever a mask can be peeled to a known core, but it stalls on configurations such as two full cubes sharing a point (\cref{thm:twocubes}). There, every substitution sequence we tried loses one unit at the shared point. Stronger tools exist for border rank: Koszul and Young flattenings \cite{LandsbergOttaviani2015} and border apolarity \cite{CHL2023}. They give lower bounds on $\brk$ and hence on $\rk$, but \cref{rem:border} shows that the border rank of a mask can be strictly smaller than its rank. Explicit tensors with rank provably above the flattening bound by a constant factor are rare \cite{AFT2011}, and superlinear lower bounds for explicit tensors of order three would have significant consequences in circuit complexity \cite{Raz2013}. So we cannot expect a general formula for $\sav(S)$ that is provable by these methods alone. \Cref{conj:Xsub} asks for a statement only about the very rigid complexes of \cref{con:K}.

Three further remarks place our explicit decompositions in context. First, all decompositions in this paper use only the constants $0,\pm1$. The complexity of bilinear computations restricted to $\{0,1\}$ constants was studied by Gonz\'alez and Ja'Ja' \cite{GonzalezJaJa1980}, and computations over finite fields by Ja'Ja' \cite{JaJa1980}. Second, we do not consider additive complexity \cite{Probert1976}, nor the geometric approaches to the exponent $\omega$ \cite{CHILO2018,Pan1984,Strassen1987}. Third, symmetry of decompositions, which we use in \cref{sec:rigidity}, has been studied systematically for $2\times2$ and $3\times3$ matrix multiplication \cite{deGroote1978a,deGroote1978b,Burichenko2014,Burichenko2015,CILO2019,BILR2019}, and for border rank in \cite{LandsbergMichalek2017}. The symmetry group of a mask, generated by axis permutations and value relabellings, is the mask analogue of the duality of Hopcroft and Musinski \cite{HopcroftMusinski1973}. Isomorphism of small masks is decided here by brute-force canonisation (\cref{app:cores}). For the general relation between complete invariants and canonical forms, in particular for tensors, see \cite{Ganz00981,GrochowMoore2017}. Tensor rank over rings other than fields goes back at least to Howell \cite{Howell1978}.

\subsection{Problems}

\begin{problem}[Hardness of masked rank]\label{prob:hardness}
Is $\MASKRANK_\F$ NP-hard over some field without assumptions? By \cref{thm:C6} it suffices to prove \cref{conj:Xsub}. The first test case is \cref{thm:twocubes}: is the rank of two full cubes meeting in a point equal to $13$? Over $\F_2$ this is a finite computation of moderate size.
\end{problem}

\begin{problem}[Prisms and honeycombs]\label{prob:prism}
Determine $\rk(P_3)\in\{10,11\}$, and the asymptotics of $\rk(P_m)$ and $\rk(D_n)$. Is $\rk(P_m)\le4m-\Omega(m)$? Is $\rk(D_n)\le2n^2-\Omega(n^2)$?
\end{problem}

\begin{problem}[All-deficient layer masks]\label{prob:alldeficient}
Is $\sav(S)=0$ for every all-deficient $2\times2\times n$ layer mask? \Cref{thm:A4} settles one layer of each type.
\end{problem}

\begin{problem}[Structure of savings]\label{prob:structure}
Find a combinatorial description of $\sav(S)$ for $Q_7$-free masks. As a first test, determine the savings of the four isomorphism classes of $11$-point $Q_7$-free cores in $[3]^3$ (\cref{tab:q7freecores}). All $Q_7$-free examples with positive saving found here arise by merging Bini corrections at virtual points. Is every positive saving of a $Q_7$-free core witnessed by two Bini masks with a common virtual point, in the sense of \cref{thm:BB12}?
\end{problem}

\begin{problem}[Rigidity over finite fields]\label{prob:dG}
Does $\mathrm{dG}(\F_q)$ hold for all $q$? \Cref{prop:F2count} verifies it for $q=2$. The analogous count over $\F_3$ is within reach of the same program.
\end{problem}

\begin{problem}[Freeing over $\Z$]\label{prob:JZ}
Does the equality case of \cref{lem:FR} hold over $\Z$ for matrix-unit slices?
\end{problem}

\begin{problem}[Border rank]\label{prob:border}
Develop the analogous theory for border rank. \Cref{rem:border} shows that the Bini bundles have border saving at least $m$, compared with rank saving $m-1$. Is the border rank of a mask determined by a packing of Bini masks and cubes?
\end{problem}

\begin{problem}[Incidence algebras]\label{prob:incidence}
Is it NP-hard to compute the bilinear complexity $R(I(P))$ of the incidence algebra of a poset given by its Hasse diagram? By \cref{thm:incidence}, for height $3$ this is the rank of product-shaped masks, i.e.\ of matrix multiplication with sparse inputs and full output. The tally barrier (\cref{prop:tally}) does not apply, because the posets vary with the input. Is $\rk(\mathcal T_n)=\binom{n+2}3-\sav(\core(S_{[n]}))$ attained by packings of cubes and $\mm{2,2,3}$ boxes for small $n$? In particular, determine $\rk(\mathcal T_5)\in[25,33]$.
\end{problem}

\begin{problem}[Small matrix formats]
Determine $\rk(\mm{2,2,n})$ over fields other than $\F_2$ for $n\ge5$ \cite{Alekseev2015}. By \cref{thm:layers}, this would determine the savings of all $2\times2\times n$ layer masks with $f\ge d$.
\end{problem}

\appendix
\section{Explicit decompositions}\label{app:decompositions}

All decompositions below have coefficients in $\{0,\pm1\}$ and were verified by expanding all coefficients exactly over $\Z$ (\cref{app:identities}). We write $x_{ij}$, $y_{jk}$, $z_{ki}$ for the variables and juxtaposition for $\otimes$.

\subsection{The decomposition \texorpdfstring{$D_0$}{D0} of \texorpdfstring{$Q_7$}{Q7}}\label{app:D0}

\begin{align*}
T_1&=(x_{12}+x_{21}-x_{22})\,(y_{12}-y_{21}+y_{22})\,(z_{12}+z_{21}+z_{22}),\\
T_2&=(x_{21}-x_{22})\,(y_{21}-y_{22})\,(z_{21}+z_{22}),\\
T_3&=x_{12}\,y_{21}\,(z_{11}+z_{12}+z_{21}+z_{22}),\\
T_4&=x_{21}\,(y_{11}-y_{12}+y_{21}-y_{22})\,z_{12},\\
T_5&=(x_{11}-x_{12}-x_{21}+x_{22})\,y_{12}\,z_{21},\\
T_6&=(x_{22}-x_{12})\,(y_{12}+y_{22})\,(z_{12}+z_{22}).
\end{align*}
Then $T_1+\dots+T_6=T_{Q_7}$ and $T_1+\dots+T_6+x_{11}y_{11}z_{11}=\mm{2,2,2}$. For a hand check, the $x$-slices are as follows. The variable $x_{11}$ occurs only in $T_5$, with slice $y_{12}z_{21}$, which is the point $(1,1,2)$. The slice of $x_{12}$ collects $T_1+T_3-T_5-T_6$, namely
\[(y_{12}-y_{21}+y_{22})(z_{12}+z_{21}+z_{22})+y_{21}(z_{11}+z_{12}+z_{21}+z_{22})-y_{12}z_{21}-(y_{12}+y_{22})(z_{12}+z_{22})=y_{21}z_{11}+y_{22}z_{21},\]
which are the points $(1,2,1)$ and $(1,2,2)$. The slices of $x_{21}$ and $x_{22}$ are checked in the same way and give $y_{11}z_{12}+y_{12}z_{22}$ and $y_{21}z_{12}+y_{22}z_{22}$. The terms $T_2,\dots,T_6$ have type $(1,1,1)$, and $T_1$ has type $(2,2,2)$.

\subsection{BB12}\label{app:BB12}

With $\xi_A=x_{12}+x_{21}-x_{22}$ and $\xi_B=x_{13}+x_{31}-x_{33}$, the five terms of the first copy are
\begin{align*}
&(x_{12}+x_{21}-x_{22})(y_{12}-y_{21}+y_{22})(z_{12}+z_{21}+z_{22}),\\
&(x_{21}-x_{22})(y_{21}-y_{22})(z_{21}+z_{22}),\\
&x_{12}\,y_{21}\,(z_{11}+z_{12}+z_{21}+z_{22}),\\
&x_{21}\,(y_{11}-y_{12}+y_{21}-y_{22})\,z_{12},\\
&(x_{22}-x_{12})(y_{12}+y_{22})(z_{12}+z_{22}),
\end{align*}
and the five terms of the second copy are
\begin{align*}
&(x_{13}+x_{31}-x_{33})(y_{12}+y_{32}-y_{33})(z_{21}+z_{23}+z_{33}),\\
&(x_{31}-x_{33})(y_{33}-y_{32})(z_{21}+z_{23}),\\
&x_{13}\,y_{33}\,(z_{21}+z_{23}+z_{31}+z_{33}),\\
&x_{31}\,(y_{13}-y_{12}+y_{33}-y_{32})\,z_{33},\\
&(x_{33}-x_{13})(y_{12}+y_{32})(z_{23}+z_{33}),
\end{align*}
together with the shared correction term $-(\xi_A+\xi_B)\,y_{12}\,z_{21}$. For a hand check, note that the first five terms are $D_0$ without $T_5$. Their sum is
\[T_{Q_7}-(x_{11}-x_{12}-x_{21}+x_{22})\,y_{12}z_{21}=T_{\{1,2\}^3\setminus\{111,112\}}+\xi_A\,y_{12}z_{21}.\]
The second five terms are the image of the first five under the relabelling $i\colon2\mapsto3$, $j\colon2\mapsto3$, $k\colon1\mapsto3$ (keeping $i=1$, $j=1$ and $k=2$), which fixes the point $(1,1,2)$ and the lines $y_{12}$ and $z_{21}$ and sends $\xi_A$ to $\xi_B$. So their sum is $T_{B'}+\xi_B\,y_{12}z_{21}$ for the second Bini mask $B'$, and the correction term cancels both junk terms. Adding the point $(1,1,2)$, i.e.\ replacing the correction by $(x_{11}-\xi_A-\xi_B)\,y_{12}\,z_{21}$, gives the $11$-term decomposition of the two $Q_7$ copies sharing a point (\cref{cor:C14}).

\subsection{Bini bundles}\label{app:bundles}

For $\mathrm{Bini}_t=\{1,a_t\}\times\{1,b_t\}\times\{2,c_t\}\setminus\{(1,1,2),(1,1,c_t)\}$, relabel \eqref{eq:bini} by $i\colon(1,2)\mapsto(1,a_t)$, $j\colon(1,2)\mapsto(1,b_t)$, $k\colon(2,1)\mapsto(2,c_t)$. This fixes $y_{12}$ and $z_{21}$ and sends $\xi$ to $\xi_t=x_{1b_t}+x_{a_t1}-x_{a_tb_t}$. Then
\[T_{S_m}=\sum_{t=1}^m\bigl(T_1^{(t)}+T_2^{(t)}+T_3^{(t)}+T_4^{(t)}+T_6^{(t)}\bigr)-\Bigl(\sum_{t=1}^m\xi_t\Bigr)\,y_{12}\,z_{21},\]
with $5m+1$ terms. We checked the identity exactly for $m\le6$ with $(a_t,b_t,c_t)=(t+1,t+1,c_t)$, $c_1=1$ and $c_t=t+2$ for $t\ge2$.

\subsection{The prism \texorpdfstring{$P_3$}{P3}}\label{app:P3}

In the coordinates of \cref{thm:prism} ($i,k\in[3]$, $j\in[2]$, $k\neq i$, $o_{ji}=x_{ij}$), the first five terms are
\begin{align*}
&(o_{21}+o_{13}-o_{23})(y_{12}-y_{21}+y_{22})(z_{13}+z_{21}+z_{23}),\\
&(o_{13}-o_{23})(y_{21}-y_{22})(z_{21}+z_{23}),\\
&o_{13}(y_{11}-y_{12}+y_{21}-y_{22})z_{13},\\
&(o_{11}-o_{21}-o_{13}+o_{23})\,y_{12}\,z_{21},\\
&(o_{23}-o_{21})(y_{12}+y_{22})(z_{13}+z_{23}),
\end{align*}
the next five are
\begin{align*}
&(o_{21}+o_{12}-o_{22})(y_{13}-y_{21}+y_{23})(z_{12}+z_{31}+z_{32}),\\
&(o_{12}-o_{22})(y_{21}-y_{23})(z_{31}+z_{32}),\\
&o_{12}(y_{11}-y_{13}+y_{21}-y_{23})z_{12},\\
&(o_{11}-o_{21}-o_{12}+o_{22})\,y_{13}\,z_{31},\\
&(o_{22}-o_{21})(y_{13}+y_{23})(z_{12}+z_{32}),
\end{align*}
together with $o_{21}\,y_{21}\,(z_{12}+z_{13}+z_{21}+z_{23}+z_{31}+z_{32})$. The two columns come from the decomposition $D_0$ with $z_{11}:=-(z_{12}+z_{21}+z_{22})$, relabelled; this substitution kills $T_3$.

\section{Computations}\label{app:computations}

All programs use exact integer arithmetic (Python) or exact arithmetic over $\F_2$ with bit masks (C). Each computation is independent of the hand proofs it confirms. We describe what each program does in enough detail to reimplement it.

\subsection{Pseudocode of the main routines}\label{app:pseudocode}

For reimplementation we give the three routines on which most of the computations rest. Masks are sets of triples. A line is a pair (direction, index pair), and $\deg_S(\ell)$ is the number of points of $S$ on $\ell$.

\begin{algorithm}[ht]
\caption{Core of a mask (\cref{thm:core}).}\label{alg:core}
\begin{algorithmic}[1]
\Function{Core}{$S$}
  \Repeat
    \State $\mathit{moved}\gets\mathbf{false}$
    \ForAll{lines $v$ with $\deg_S(v)\ge1$}
      \If{every point $p\in S$ on $v$ has a line $\ell\ne v$ with $\deg_S(\ell)=1$}
        \State $S\gets S\setminus\{p\in S: p\text{ lies on }v\}$; $\mathit{moved}\gets\mathbf{true}$; \textbf{break}
      \EndIf
    \EndFor
  \Until{\textbf{not} $\mathit{moved}$}
  \State \Return $S$
\EndFunction
\Function{IsCore}{$S$}\Comment{equivalent test, used in the enumerations}
  \State \Return [no point of $S$ lies on two lines of degree $1$] \textbf{and} [every line of degree $\ge2$ contains a point all of whose lines have degree $\ge2$]
\EndFunction
\end{algorithmic}
\end{algorithm}

\begin{algorithm}[ht]
\caption{Counting decompositions of length $r$ over $\F_2$ (\cref{app:F2}).}\label{alg:F2}
\begin{algorithmic}[1]
\Require $W\subseteq\F_2^{4\times4}$, the span of the $X$-slices; the list $R_1,\dots,R_{225}$ of rank-one matrices
\Function{Count}{$r$}
  \State \Return \Call{Extend}{$0,\ \emptyset,\ r$}
\EndFunction
\Function{Extend}{$s,\ B,\ m$}\Comment{$B$: chosen matrices, $m$: picks left}
  \If{$m=0$} \State\Return $[\,W\subseteq\Span B\text{ and }B\text{ is independent}\,]$ \EndIf
  \State $c\gets0$
  \For{$t=s+1,\dots,225$}
    \State $B'\gets B\cup\{R_t\}$
    \If{$B'$ independent \textbf{and} $\dim(\Span B'\cap W)\ge\dim W-(m-1)$}
      \State $c\gets c+$\Call{Extend}{$t,\ B',\ m-1$}
    \EndIf
  \EndFor
  \State\Return $c$
\EndFunction
\end{algorithmic}
\end{algorithm}

A decomposition of length $r$ corresponds to an $r$-element set of independent rank-one matrices whose span contains $W$, together with the coefficient matrix, which is then unique. The pruning condition in \cref{alg:F2} is necessary because each further pick raises $\dim(\Span B\cap W)$ by at most one. The search over the $A_4$ residuals (\cref{app:A4}) and over the wildcards of $W_{10}$ (\cref{app:small}) follows the pattern of \cref{alg:wild}.

\begin{algorithm}[ht]
\caption{Wildcard search for a residual tensor (\cref{app:A4,app:small}).}\label{alg:wild}
\begin{algorithmic}[1]
\Require a residual $T'=T_0+\sum_p\lambda_p\otimes\mu_p\otimes w_p$ with wildcards $w_p$ ranging over $\F_2$-spaces $V_p$, and a target rank $r$
\ForAll{$(w_p)_p\in\prod_pV_p$}
  \State form the three flattenings of $T'$
  \If{all three have rank $\le r$}
    \If{the span of the $X$-slices lies in the span of $\le r$ rank-one matrices}
      \State report $(w_p)_p$ \Comment{a decomposition of length $\le r$ exists}
    \EndIf
  \EndIf
\EndFor
\end{algorithmic}
\end{algorithm}

\subsection{Identity checks}\label{app:identities}

A decomposition is a list of triples of linear forms. The program expands each term into its $\dim X\cdot\dim Y\cdot\dim Z$ coefficients and compares the sum with the $0/1$ tensor $T_S$. This verified $D_0=T_{Q_7}$, $D_0\cup\{t_0\}=\mm{2,2,2}$, Strassen's decomposition, the Bini identity \eqref{eq:bini}, BB12 (\cref{app:BB12}), the two $Q_7$ copies sharing a point, the Bini bundles for $m\le6$, and $P_3$ in two different coordinate systems.

\subsection{Cores}\label{app:cores}

The core test uses the characterisation from \cref{lem:corestructure}. A mask is a core if and only if no point has two private lines and every line of degree at least $2$ contains a point without private lines. Indeed, a line of degree $1$ is movable exactly when its point has a second private line, and a line of degree at least $2$ cannot be private for its own points. The enumeration runs over all subsets of $[3]^3$ with at most $7$ points. It first discards subsets in which some used coordinate value occurs only once (\cref{lem:corestructure}(b)), and it canonicalises the cores found under the group of order $6\cdot(3!)^3=1296$ generated by axis permutations and value relabellings. Output: no cores of size $1$ to $6$, and $216$ cores of size $7$ forming one class, that of $Q_7$. The same routines confirmed that BB12, the bundles $S_m$ ($2\le m\le6$), $P_m$ ($3\le m\le8$) and $D_n$ ($3\le n\le6$) are cores and $Q_7$-free.

\subsection{Maximum \texorpdfstring{$Q_7$}{Q7}-free sets}\label{app:q7free}

Branch and bound over the cells in lexicographic order. A cell is included only if no cube then contains $7$ chosen cells, and a branch is pruned when the current size plus the number of remaining cells cannot beat the incumbent. All values in \cref{tab:q7free} were obtained with complete search trees.

\subsection{Certificates for \texorpdfstring{\cref{thm:inert}}{single-line inertness}}\label{app:certs}

A certificate is a sequence of SR steps and Move steps. The checker maintains the current mask together with a set of \emph{forbidden} lines, namely the shared lines, which may be neither moved nor used as private lines. To model an arbitrary neighbour $B$, every shared line is given an extra phantom point outside $A$, so that it is never private. For an SR step it checks that every point of a $P$-line lies on a $K$-line. For a Move step it checks that every remaining point on the moved line has a private line that is not forbidden. The gain is the sum of $|P|$ and the degrees of the moved lines. An automatic search (depth-first over SR steps with $|P|\le2$, followed by greedy peeling) found certificates of total gain $6$ for each of the $12$ lines of $Q_7$, and for each of the $9$ pairs of non-private lines in a common direction. The hand certificates of \cref{tab:inert} pass the checker.

\subsection{Isotropy computations}\label{app:isotropy}

Terms are represented as triples of $2\times2$ rational matrices. The program applies $\sigma$, $\theta$ and $g$ to the seven terms of $D_0\cup\{t_0\}$, and searches over the $2^6$ diagonal sign matrices $\tau$ for one with $\tau\cdot(\text{image})=D_0\cup\{t_0\}$ as sets of rank-one tensors (compared via their $64$ coefficients). This confirmed \cref{lem:D3,lem:transitive}. A search over all $(P,Q,R)\in\GL_2(\{0,\pm1\})^3$ found $48$ triples preserving $D_0\cup\{t_0\}$ exactly, inducing $6$ distinct permutations. Together with $\tau_1\sigma$ and $\tau_2\theta$ they generate a permutation group of order $36$ on the seven terms, with orbit $\{t_0,T_2,\dots,T_6\}$ on the terms of type $(1,1,1)$.

\subsection{Decompositions over \texorpdfstring{$\F_2$}{F2}}\label{app:F2}

Matrices in $\F_2^{4\times4}$ are stored as $16$-bit masks. The $225$ rank-one matrices are the products $uv^{\mathsf T}$ with $u,v\in\F_2^4\setminus\{0\}$. Let $W$ be the span of the $X$-slices. A decomposition of length $r$ is a set of $r$ independent rank-one matrices whose span contains $W$. The depth-first search adds rank-one matrices in increasing index order, keeps a reduced echelon basis, and prunes a branch when $\dim(\mathrm{span}\cap W)$ is smaller than $\dim W-(\text{remaining picks})$. Results: $\mm{2,2,2}$ has $0$ decompositions of length $6$ and $36$ of length $7$; $T_{Q_7}$ has $0$ of length $5$ and exactly $1$ of length $6$. The running time is about $9$ seconds.

\subsection{The residual of \texorpdfstring{$A_4$}{A4} over \texorpdfstring{$\F_2$}{F2}}\label{app:A4}

For each of the $2^{28}$ parameter vectors (four bits for each $u_t$ and three bits for each $w_t$, the corner entry being placed in $u_t$), the program forms $M_t=E_{tt}+u_te_{\sigma t}^{\mathsf T}+e_{\rho t}w_t^{\mathsf T}$ and computes $d=\dim\Span\{M_t\}$. If $d=4$, then $\rk(T')\ge4$. If $d=3$, then $\rk(T')\le3$ holds if and only if the span is spanned by its rank-one elements, which is tested directly. If $d\le2$, the program tests all subspaces of dimension at most $3$ containing the span, by adjoining one or two further matrices. Of the $268{,}435{,}456$ instances, $298{,}912$ have $d\le3$, and none has rank at most $3$. The running time is about $26$ seconds.

\subsection{Cores in small boxes}\label{app:small}

A C program enumerates all subsets of a box with at most $27$ cells as $32$-bit masks. For each subset it tests $Q_7$-freeness: no cube, given as a precomputed bit mask, meets the subset in $7$ or more points. It then tests the core property: no point lies on two lines of degree $1$, and every line of degree at least $2$ contains a point all of whose lines have degree at least $2$. The full run over the $2^{27}$ subsets of $[3]^3$ takes about $15$ seconds and gives \cref{tab:q7freecores}. The cores of sizes $10$ and $11$ were canonicalised in Python under the group of order $1296$. A variant of the program counts all $Q_7$-free subsets of $[3]^3$ of sizes $18$ and $19$ ($14331$ and $378$). For $[2]\times[2]\times n$ with $n\le7$, the same program produced exactly the cores predicted by \cref{prop:22ncores}.

For $W_{10}$ over $\F_2$, a second program builds the residual tensor $T'$ of the proof of \cref{thm:W10} for each of the $16^6$ wildcard choices, as four $4\times4$ slices. It computes the ranks of the three flattenings. No choice has all three ranks at most $3$, which confirms $\rk_{\F_2}(W_{10})=10$.

\subsection{Realisation and packing}\label{app:realisation}

For a graph $H$ with injective corner labels, the program builds $S(H)$ from \cref{con:K} and checks: $|S(H)|=8|V|+6|E|$; every point lies in at most two cubes; the pairwise intersections are exactly those of \cref{lem:realisation}(1); and every cube meeting $S(H)$ in at least $7$ points is one of the listed cubes. To enumerate the cubes with at least $7$ points it suffices to start from points all of whose axis-neighbours lie in $S$. We ran this on $K_2$, $K_3$, a wheel, and $30$ random graphs with $3$ to $12$ vertices and maximum degree at most $8$. For small $H$ we also computed $\nu(S(H))$ by exhaustive packing search and compared it with the maximum induced pseudoforest of $H^{(1)}$. For $H\in\{K_2,K_3,P_3,K_4^-\}$ we found agreement ($3,6,5,8$). We also confirmed $\pd(H(G)^{(1)})=\tau(G)$ for $G\in\{K_2,K_3,P_3\}$.

\section{Status of the results}\label{app:status}

\begin{longtable}{@{}p{0.52\textwidth}p{0.42\textwidth}@{}}
\toprule
statement & status\\
\midrule
\endhead
Move rule, uniqueness of cores (\cref{thm:move,thm:core}) & proved, every field and ring\\
Minimum core $Q_7$ (\cref{thm:mincore}) & proved, computer-assisted enumeration\\
$\rk(Q_7)=6$ (\cref{thm:Q7rank}) & proved, self-contained\\
Positional normal form, wildcard reachability & proved\\
Uniqueness of rank-$6$ decompositions of $Q_7$ (\cref{thm:Q7unique}) & conditional on $\mathrm{dG}(k)$; unconditional over $\F_2$ by computation (\cref{prop:F2count})\\
Pure-factor law (\cref{cor:purefactor}) & conditional on $\mathrm{dG}(k)$; unconditional over $\F_2$\\
Gluing laws, inert gluing, \cref{lem:Q} & proved\\
Single-line inertness (\cref{thm:inert}) & proved; certificates also machine-checked\\
Non-locality (\cref{prop:nonlocal}) & proved (exact value over $\F_2$ uses \cite{HopcroftKerr1971})\\
Layer masks (\cref{thm:layers}) & proved; exactness over $\F_2$ for all $n$, over all fields for $n\le3$\\
$\rk(\mathrm{BB12})=11$, Bini bundles $5m+1$ & proved\\
Conjecture~Q & false\\
Prisms $4m-2\le\rk(P_m)\le4m$, $\rk(P_3)\le11$ & proved; exact value open\\
Honeycombs $n^2+1\le\rk(D_n)\le2n^2$ & proved; exact value open\\
Table of maximum $Q_7$-free sets & computed (complete branch and bound)\\
$\rk(A_4)=12$ (\cref{thm:A4}) & proved; independently confirmed over $\F_2$ by exhaustive search\\
Cores in $[2]\times[2]\times[n]$ (\cref{prop:22ncores}); ranks in $[2]^2\times[3]$ and $[2]^2\times[4]$ & proved\\
Smallest $Q_7$-free core $W_{10}$, $\rk(W_{10})=10$ (\cref{thm:W10}) & minimality computational; rank proved by hand and confirmed over $\F_2$\\
Incidence algebras of height $\le3$ (\cref{thm:incidence}); $\rk(\mathcal T_3)=10$, $\rk(\mathcal T_4)=19$ & proved; staged peeling also checked on $2450$ random posets\\
Cube exchange, free positions, trace-one law & proved\\
Two cubes meeting in a point: $\rk\in\{12,13\}$ & proved; exact value open\\
Point attachment $+5$ or $+6$ (\cref{lem:PA}) & proved\\
Packing formula, \cref{lem:pd}, \cref{thm:pfhard}, realisation lemma & proved; realisation also machine-checked on examples\\
NP-hardness of \MASKRANK{} (\cref{thm:C6}) & conditional on \cref{conj:Xsub}\\
NP-hardness for linear supports (\cref{thm:L,cor:P2}) & proved, every field and every nonzero commutative ring\\
Peeters' gadget rigidity (\cref{lem:rigidity}) & proved\\
Equality in FR over $\Z$ & open; holds over local rings\\
\bottomrule
\end{longtable}

\section*{Acknowledgements and AI disclosure}
This paper was prepared with substantial assistance from AI systems (large language models). They were used for drafting, for checking proofs, for literature search and for writing the verification programs described in \cref{app:computations}. All bibliographic entries were checked against Crossref, arXiv or publisher records.

\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}